\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[a4paper,top=26mm,bottom=24mm,left=25mm,right=25mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp,mathrsfs}
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\usepackage{setspace}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\seriesname}{The Mathematics of Relational Organisation}
\newcommand{\bookpart}{Volume IV}
\newcommand{\serieslabel}{The Mathematics of Relational Organisation}
\newcommand{\bookauthor}{Serdar Yaman}
\newcommand{\bookdate}{Review edition   /   December 2026}
\newcommand{\bookorcid}{0009-0005-8060-5126}
\newcommand{\bookdoi}{10.5281/zenodo.25220276}
\newcommand{\bookshort}{Records and Prediction}
\newcommand{\bookdisplay}{Records and Prediction}
\newcommand{\booksubtitle}{Accessible tests, complete histories and the act of writing}
\newcommand{\bookfocus}{4}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,tikz,etoolbox}
\usetikzlibrary{calc}
\definecolor{ink}{HTML}{142F46}
\definecolor{accent}{HTML}{00685D}
\definecolor{brick}{HTML}{A04626}
\definecolor{blueink}{HTML}{245D91}
\definecolor{ruleink}{HTML}{98B6B4}
\definecolor{mid}{HTML}{ACD9CD}
\definecolor{light}{HTML}{E9F4F2}
\usetikzlibrary{arrows.meta,calc}
\tikzset{
  disc/.style={circle,draw=accent,fill=white,text=accent,inner sep=0pt,minimum size=10mm,font=\bfseries},
  wire/.style={color=ink,line width=.55pt,>={Stealth[length=2mm]}},
  gridline/.style={color=ruleink,line width=.37pt},
  curve/.style={color=accent,line width=1.25pt,line cap=round,line join=round},
  lead/.style={text=ink,font=\sffamily\bfseries\small},
  platecap/.style={text=accent,font=\sffamily\bfseries\scriptsize},
  note/.style={text=ink,font=\sffamily\small},
  state/.style={fill=white,line width=.8pt,rounded corners=1mm,font=\sffamily\bfseries\small,minimum width=16mm,minimum height=9mm}
}

\renewcommand{\headrule}{\hbox to\headwidth{\color{ruleink}\leaders\hrule height .4pt\hfill}}
\renewcommand{\arraystretch}{1.15}
\allowdisplaybreaks
\AtBeginEnvironment{longtable}{\small}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-17pt plus -2pt minus -1pt}
  {6pt}{\normalfont\Large\sffamily\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-13pt}
  {4pt}{\normalfont\large\sffamily\bfseries\color{accent}}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{0pt}{-11pt}
  {3pt}{\normalfont\normalsize\sffamily\bfseries\color{ink}}}
\let\bookcontents\tableofcontents
\renewcommand{\tableofcontents}{{\normalsize\setlength{\parskip}{0pt}%
  \ifdefstring{\bookpart}{Volume II}{\setstretch{0.93}}{\setstretch{1.15}}%
  \bookcontents}\clearpage}
\makeatother
\newcommand{\roomfor}[1]{\par\penalty0\vskip0pt\relax
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\relax\newpage\fi}
\newcommand{\bookfigure}[2]{\par\addvspace{6pt}\noindent
  \begin{minipage}{\linewidth}
    \centering
    \begin{tikzpicture}[x=1mm,y=1mm]
      \path[use as bounding box] (0,0) rectangle (160,68);
      #1
    \end{tikzpicture}\par
    \vspace{3pt}\raggedright\small\color{ink}#2
    \vspace{5pt}\par{\color{ruleink}\hrule height .4pt}
  \end{minipage}\par\addvspace{6pt}}
\providecommand{\Needspace}[1]{\roomfor{#1}}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={Records and Prediction},
  pdfauthor={Serdar Yaman},
  colorlinks=true,
  linkcolor={accent},
  filecolor={Maroon},
  citecolor={accent},
  urlcolor={accent},
  pdfcreator={LaTeX via pandoc}}

\ifXeTeX

\fi
\ifPDFTeX
\pdftrailerid{}
\pdftrailer{/ID [ <3d5ea2f2094e6117be1a3332c5cc1342> <3d5ea2f2094e6117be1a3332c5cc1342> ]}
\fi
\ifLuaTeX
\pdfvariable trailerid {[ <3d5ea2f2094e6117be1a3332c5cc1342> <3d5ea2f2094e6117be1a3332c5cc1342> ]}
\fi

\author{}
\date{}

\begin{document}

\thispagestyle{empty}
\begin{tikzpicture}[remember picture,overlay]
\begin{scope}[shift={(current page.south west)},x=1mm,y=1mm]
\fill[ink] (0,0) rectangle (210,297);
\fill[mid] (25,264) rectangle (185,264.4);
\fill[white] (25,25) rectangle (185,25.2);
\clip (0,52) rectangle (210,159);
\foreach \k in {0,...,22} {
  \pgfmathsetmacro{\h}{(\k-11)*3.3}
  \draw[line width=.35pt,color=mid!70!ink]
     (-5,101+\h) .. controls (40,102+\h*1.45) and (46,103-\h) .. (85,101-\h*.46)
     .. controls (126,99+\h*.22) and (145,96+\h*1.55) .. (215,104+\h*.47);
}
\foreach \a in {0,...,8}{
  \pgfmathsetmacro{\b}{62+\a*9.9}
  \draw[color=white!52!ink,line width=.35pt] (85,101) -- (155,\b);
  \draw[fill=ink,draw=mid] (155,\b) circle (.9);
}
\draw[mid,line width=.4pt] (85,56) -- (85,146);
\draw[white,line width=.65pt] (85,101) circle (7);
\fill[white] (85,101) circle (1.85);
\fill[orange!75!white] (155,62+\bookfocus*9.9) circle (2);
\end{scope}
\end{tikzpicture}
\vspace*{2mm}
{\color{mid}\sffamily\bfseries\small\serieslabel\hfill\MakeUppercase{\bookpart}\par}
\vspace*{20mm}
{\raggedright\color{white}\fontsize{34}{39}\selectfont\bfseries\bookdisplay\par}
\vspace*{6mm}
{\raggedright\color{mid}\fontsize{17}{22}\selectfont\itshape\booksubtitle\par}
\vfill
{\color{white}\sffamily\large\bfseries\bookauthor\hfill
\normalsize\mdseries\bookdate\par}
\vspace*{1mm}
{\sffamily\footnotesize
\href{https://orcid.org/\bookorcid}{\textcolor{mid}{ORCID \bookorcid}}%
\ifdefempty{\bookdoi}{}{\hfill\href{https://doi.org/\bookdoi}{\textcolor{mid}{DOI \bookdoi}}}\par}
\vspace*{1mm}
{\color{white}\sffamily\footnotesize © 2026 Serdar Yaman. All rights reserved.\par}
\vspace*{7mm}
\clearpage

{
\setcounter{tocdepth}{2}
\tableofcontents
}
\setstretch{1.10}
\roomfor{146pt}
\section{Abstract}\label{abstract}

Two preparations give identical readings at every available test. Which future questions must they answer alike? We identify the exact linear space tested by a fixed protocol and bound the error of predictions outside it. We show how an unobserved part can increase the cost of a state while leaving every record probability unchanged. Closing the branch effects gives a finite test for equality of entire history laws. The last constructions compare a stored bit, a carrier that can be used again and the joint state available to a subsequent act. A write can remove an otherwise certain return.

\roomfor{146pt}
\section{Question and prerequisites}\label{question-and-prerequisites}

A record is sufficient for a question if all admissible cases giving the same report give the same answer. We apply this rule~\textcolor{accent}{\mbox{\cite[Theorem 2.3]{bib-1}}} to finite stages~\textcolor{accent}{\mbox{\cite{bib-2}}} and native acts~\textcolor{accent}{\mbox{\cite{bib-3}}}.

The hypotheses A1 and A2 give a finite unital complex matrix \(^*\)-algebra and a positive normalised state. Each family carries its own trace, one per minimal projection. The supported completion theorem~\textcolor{accent}{\mbox{\cite[Theorem 3.1]{bib-3}}} selects a representative of the states compatible with a report. Attention \cite[Definition 1.15]{bib-3} identifies the least algebra preserving all correlations with a receiver~\textcolor{accent}{\mbox{\cite[Theorem 1.16]{bib-3}}}.

\textbf{The native act.} A fixed instrument uses the same linear branch maps for every input. A native act \cite[Definition 1.24]{bib-3} depends on the current state. For a stage density \(\rho\) on \(\mathcal M\), the family density \(\rho_S\) satisfies \(\operatorname{tr}_S(\rho_S A)=\operatorname{tr}_{\mathcal M}(\rho A)\) for all \(A\in\mathcal A_S\). Write \(\log_{\rm supp}\) for the logarithm on the support, extended by zero on the kernel. The slope and the act at extent \(t\) are

\[
K_S(\rho)=\log_{\rm supp}\rho_S,\qquad
\Phi_{S,t}(\rho)=e^{itK_S(\rho)}\rho\,e^{-itK_S(\rho)}.
\]

Recompute the slope at the input to each act. For a common list of acts the amplitude estimate \cite[Proposition 2.3]{bib-3} holds through changes of support.

For the binary family generated by a non-scalar Hermitian involution \(G\), put \(m=\omega(G)\). The projections \((I\pm G)/2\) are minimal in this family and have weights \((1\pm m)/2\). For \(|m|<1\) the signed logarithmic gap determines the unitary up to a common phase,

\[
\Delta(m)=\log\frac{1+m}{1-m},\qquad
U=\cos\theta\,I+i\sin\theta\,G,\qquad
\theta=t\Delta(m)/2=t\operatorname{atanh}m.
\]

At \(m=0\) the slope is scalar. At \(m=\pm1\) the supported logarithm is zero. In all three cases the state is unchanged.

For renewal, the predictive profile lists the answer after every suffix. On the full word domain it updates from reported letters exactly when the initial report determines the profile and hidden choices under each letter agree on all suffixes. For partial words include feasibility in the report.

\clearpage

\roomfor{146pt}
\setlength{\parskip}{4.85pt plus 1pt minus 1pt}
\section{1. Records, tests and reconstruction}\label{records-tests-and-reconstruction}

A reader can know the expectations of two effects without having performed a test of their product. We begin with the distinction between the span of performed tests and the algebra they generate.

\roomfor{100pt}
\subsection{1.1 From a test to a record}\label{from-a-test-to-a-record}

Two preparations give the same record. Must the next reading agree? The answer depends on which parts of the experiment are held fixed. Compare the following questions before applying a linear test to the observed data.

Throughout, a protocol comparison fixes its acts, included ready registers, reading partitions and feed-forward rules. These are arguments of the theorem, not additional occurrence laws. Native slopes recomputed separately at unknown inputs generally define a nonlinear prescription and must be analysed as such. An exact vector of history probabilities is also different from one observed history and from the conditional state after that history.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2211}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3053}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.4737}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Question
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What stays fixed
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What to compare
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Does the record determine one future law? & A nonempty set of candidate instruments on the fibre & Compare their pulled-back effects on that fibre (Theorems \hyperref[res-1.5]{1.5} and \hyperref[res-1.9]{1.9}). \\
Which data predict every branch? & A list of fixed instruments and admissible words & Close the space of questions under the adjoint branch maps (Theorem \hyperref[res-3.1]{3.1}). \\
Do complete procedures agree? & The policy, available registers and admissible choices & Compare feasibility and conditional laws on reachable records (Theorem \hyperref[res-3.2]{3.2}). \\
How far can two predictions drift? & The same acts and extents, with slopes recomputed on each input & Propagate the local error or compare amplitudes if the supports differ (Theorems \hyperref[res-3.4]{3.4} and \hyperref[res-3.5]{3.5}, \cite[Proposition 2.3]{bib-3}). \\
\end{longtable}
}

The first step in each comparison is to determine exactly what was read.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.1}\textcolor{accent}{\textbf{Theorem 1.1 (Native state weights).}} On a finite-dimensional complex unital \(^*\)-algebra \(\mathcal M\) with its own trace, every positive normalised linear functional has a unique representing density \(\rho\in\mathcal M\), \(\rho\ge0\), \(\operatorname{tr}\rho=1\), with

\[
\omega(A)=\operatorname{tr}(\rho A).
\]

For orthogonal projections \(\{P_i\}\) summing to the unit, the weights \(w_i=\omega(P_i)\) are nonnegative and sum to one. In the own-trace representation, if \(\rho=|\psi\rangle\langle\psi|\) and \(P_i=|i\rangle\langle i|\), then

\[
w_i=|\langle i,\psi\rangle|^2.
\]

Coarsening orthogonal events adds their weights.

\emph{Proof.} Apply the density representation in~\textcolor{accent}{\mbox{\cite[Theorem 1.3]{bib-3}}} to the whole finite algebra with its own trace. Positivity and linearity give nonnegative weights, normalisation and additivity on orthogonal sums. Substituting the two rank-one matrices gives the squared overlap. \(\square\)

This is the trace, or Born, pairing of A2. It supplies the weights used by the record algebras and instruments below; frequency concentration is a separate process question.

Fix a finite family algebra \(\mathcal A_S\), a unital \(^*\)-subalgebra \(\mathcal I\subseteq\mathcal A_S\), and any specified class \(\mathcal X\) of states. Write

\[
R_{\mathcal I}(\omega)=\omega|_{\mathcal I},
\qquad
[\omega]_{\mathcal I}=\{\nu\in\mathcal X:R_{\mathcal I}\nu=R_{\mathcal I}\omega\}.
\]

The class \(\mathcal X\) is the domain of the question, not a selection of the actual state. An exact attribution can be expressed either as the restriction itself or as a representative of its fibre. A finite transcript estimates this restriction and generally contains less information.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.2}\textcolor{accent}{\textbf{Theorem 1.2 (Identification through a boundary).}} Two states agree on every effect in \(\mathcal I\) if and only if their restrictions to \(\mathcal I\) coincide. Consequently every finite-outcome measurement with effects in \(\mathcal I\) has the same distribution on the two states. A quantity \(q:\mathcal X\to Y\) can be recovered exactly from this restriction if and only if it is constant on every restriction fibre. In that case there is a unique function \(\bar q\) on \(R_{\mathcal I}(\mathcal X)\) such that \(q=\bar q\circ R_{\mathcal I}\).

\emph{Proof.} Equality of restrictions implies equality on effects. Conversely, a self-adjoint element is an affine rescaling of an effect, and every element is a complex linear combination of self-adjoint elements; equality on effects therefore determines the functional. A measurement distribution consists of the expectations of its effects. Apply the recovery test with observation \(R_{\mathcal I}\). Every point of its image is represented, so any decoder must have the unique value prescribed there. \(\square\)

There is a quantitative version. For the two interface own densities \(\rho_{\mathcal I},\sigma_{\mathcal I}\),

\[
\max_{0\le A\le I,\ A\in\mathcal I}
 |\omega(A)-\nu(A)|
 =\tfrac12\operatorname{tr}_{\mathcal I}|\rho_{\mathcal I}-\sigma_{\mathcal I}|.
\]

Volume III~\textcolor{accent}{\mbox{\cite[Lemma 1.8]{bib-3}}} supplies this trace-distance criterion on the interface's own trace. The accessible algebra determines which differences can be registered.

\textbf{Why the adjoint matters.} All effects of the upper triangular two-by-two matrices are diagonal. The pure vectors \((1,1)/\sqrt2\) and \((1,-1)/\sqrt2\) agree on those effects but have expectations \(1/2\) and \(-1/2\) on the upper off-diagonal matrix unit. Without closure under adjoints, agreement on the effects need not identify the restriction.

The last maximum is the trace-distance formula behind binary state discrimination~\textcolor{accent}{\mbox{\cite[Theorem 3.4]{bib-11}}}. The construction below realises a finite quantum instrument~\textcolor{accent}{\mbox{\cite[§2.3]{bib-12}}}.

\textbf{Transactions and records.} On finite full matrix source and register factors take a source density \(\sigma\), a unit ready vector \(|0\rangle_R\), a joint unitary \(W\) and an orthogonal partition of register projections \(\{Q_x\}\) summing to identity. Set

\[
\mathcal J_x(\sigma)=
\operatorname{tr}_R\!\left[(I\otimes Q_x)
W(\sigma\otimes|0\rangle\langle0|)W^*
(I\otimes Q_x)\right].
\]

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.3}\textcolor{accent}{\textbf{Proposition 1.3 (Finite measurement account).}} Each \(\mathcal J_x\) is completely positive, \(\sum_x\mathcal J_x\) preserves trace, and

\[
w_x=\operatorname{tr}\mathcal J_x(\sigma)
\]

are nonnegative weights summing to one. For \(w_x>0\), the conditional source density is \(\mathcal J_x(\sigma)/w_x\). Forgetting the register gives \(\sum_x\mathcal J_x(\sigma)\), while retaining the full output gives the unitary state \(W(\sigma\otimes|0\rangle\langle0|)W^*\).

\emph{Proof.} Choose an orthonormal basis \(|x,\alpha\rangle\) of each register sector. The operator blocks \((I\otimes\langle x,\alpha|)W(I\otimes|0\rangle)\) on the source are Kraus operators for \(\mathcal J_x\). Their adjoint products sum to identity by unitarity and completeness of the partition. Positivity, normalisation and both restrictions follow. \(\square\)

Joint retention, unread restriction and conditioning are three different operations. Evaluating a conditional state does not replace the joint state by a selected branch or supply a deterministic branch selector.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.4}\textcolor{accent}{\textbf{Proposition 1.4 (Pinching privacy).}} On finite full matrix factors take orthonormal record vectors \(|i\rangle_E\). Let \(\{P_i\}\) be an orthogonal projection partition of the source identity and let \(V=\sum_iP_i\otimes|i\rangle_E\), acting trivially on a bystander \(B\). Let \(\rho\) be a state on \(S\otimes B\), and put \(\bar\rho=\sum_i(P_i\otimes I_B)\rho(P_i\otimes I_B)\). The outputs \(V\rho V^*\) and \(V\bar\rho V^*\) have identical \(SB\) and \(EB\) marginals. Their full joint distinction is preserved by \(V\).

\emph{Proof.} The identities \(P_iP_j=0\) for \(i\ne j\) and \(\sum_iP_i=I\) give \(V^*V=I\) for any unit record vectors. Tracing \(E\) multiplies each \(i,j\) block by \(\langle j|i\rangle_E\). Orthogonality therefore removes the off-diagonal blocks, giving \(\bar\rho\) in both cases. Tracing \(S\) gives off-diagonal blocks \(\operatorname{tr}_S(P_i\rho P_j)=0\) for \(i\ne j\), by cyclicity. Thus the \(EB\) marginal also depends only on \(\bar\rho\). Isometric invariance gives joint preservation. Since pinching is self-adjoint for the trace pairing, a test has unchanged expectations on every input exactly when pinching fixes that test. \(\square\)

For two identical record vectors, \(V\) simply appends a fixed vector. A coherent superposition on the source then survives discarding the record. Its pinched mixture can still be distinguished on the source alone.

On full matrix source and register factors, for a pure input \(|\psi\rangle=\sum_i c_i|i\rangle\), controlled copying gives \(\sum_i c_i|i\rangle_S|i\rangle_E\). Both marginals have weights \(p_i=|c_i|^2\). The joint state remains pure, its correlation cost is \(2H(p)\), and its summed marginal cost is \(\log(d_Sd_E)-2H(p)\). These local and correlation costs add to the unchanged joint cost. Relative phases remain available to suitable joint tests; they need not appear in either individual marginal.

For rank-one projective pinching \(E(\sigma)=\sum_iP_i\sigma P_i\),~\textcolor{accent}{\mbox{\cite[Theorem 1.10]{bib-3}}} gives

\[
D(\sigma\Vert E\sigma)=H(E\sigma)-H(\sigma)=H(p)-H(\sigma).
\]

For higher-rank projections, \(H(E\sigma)\) includes conditional within-sector entropies. A reading confined to sector values also fills their rooms uniformly and uses the room correction. Neither rank-one formula applies unchanged to an arbitrary coarse record.

\roomfor{100pt}
\subsection{1.2 Which states give the same predictions?}\label{which-states-give-the-same-predictions}

The instrument construction extends to finite protocols with adaptive records. Fix a finite collection \(\Pi\), including its acts, ready states, record tests and feed-forward rules. A complete history \(h\) defines a completely positive trace-nonincreasing map \(\mathcal J_h\) from the initial family. The maps for one complete protocol sum to a trace-preserving map. Their Heisenberg effects and initial-state predictions are

\[
E_h=\mathcal J_h^*(I),\qquad
p_h(\rho)=\operatorname{tr}(\rho E_h).
\]

Thus \(0\le E_h\le I\), with \(\sum_hE_h=I\) in each protocol. For a single Kraus branch, \(E_h=K_h^*K_h\). Composition along the history gives the same formula with the corresponding Kraus sum.

The actual test space and its algebraic closure are

\[
\mathcal V_\Pi=\operatorname{span}_{\mathbb R}\{I,E_h\},
\qquad
\mathcal A_\Pi=\operatorname{alg}^*(I,\{E_h\}).
\]

The complexification of \(\mathcal V_\Pi\) is an operator system. Its algebraic closure contains products that the given protocols need not test.

Apply the operator-system criterion of Heinosaari, Mazzarella and Wolf~\textcolor{accent}{\mbox{\cite{bib-13}}} to complete histories. Multiplying their effects may introduce questions the protocol never asked. We therefore keep the tested span separate from the generated algebra when using the least-cost reconstruction of~\textcolor{accent}{\mbox{\cite{bib-3}}}.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.5}\textcolor{accent}{\textbf{Theorem 1.5 (Prediction equivalence and least cost).}} Two states predict all the same history laws exactly when their difference is trace-orthogonal to \(\mathcal V_\Pi\). A Hermitian observable has the same expectation for every such pair exactly when it belongs to \(\mathcal V_\Pi\). Equality of predictions is equivalent to equality on \(\mathcal A_\Pi\) precisely when \(\mathcal V_\Pi=(\mathcal A_\Pi)_{\rm sa}\).

For an attainable law \(y=(y_h)\), let

\[
\mathscr C_\Pi(y)=
\{\rho\ge0:\operatorname{tr}\rho=1,\
\operatorname{tr}(\rho E_h)=y_h\},
\]

and let \(q_y\) be the join of the supports of its states. This prediction fibre has a unique least-cost density \(\widehat\rho_\Pi(y)\), faithful on \(q_y\), whose supported logarithm satisfies

\[
\log\widehat\rho_\Pi(y)
=\lambda_0q_y+\sum_h\lambda_hq_yE_hq_y.
\]

Every state in the fibre obeys the exact identity

\[
c(\rho)=D(\rho\Vert\widehat\rho_\Pi(y))
+c(\widehat\rho_\Pi(y)).
\]

The capacity in both costs is that of the same initial family.

\emph{Proof.} The record map is precisely the expectation vector of the \(E_h\). Apply~\textcolor{accent}{\mbox{\cite[Theorem 3.1]{bib-3}}} with \(F_i=E_h\), the initial own trace and support join \(q_y\). The all-fibre criterion gives prediction equivalence. Applying it to every Hermitian test of \(\mathcal A_\Pi\) gives the algebraic equivalence since the inclusion \(\mathcal V_\Pi\subseteq(\mathcal A_\Pi)_{\rm sa}\) is automatic. The same application gives the attained minimiser, its supported logarithm and the exact cost identity. \(\square\)

For a complete subalgebra test space, this predictor is exactly the trace-preserving rendering of~\textcolor{accent}{\mbox{\cite[Theorem 1.10]{bib-3}}}. Theorem \hyperref[res-1.5]{1.5} also covers protocols that do not fill a subalgebra. It determines a prediction-equivalent attribution, which need not be an implementable state transformation.

For a continuing example, choose the binary \(X\) or \(Z\) test with equal weights and retain the choice in the record. The four effects are \((I\pm X)/4,(I\pm Z)/4\). These protocols have \(\mathcal V_\Pi=\operatorname{span}_{\mathbb R}\{I,X,Z\}\) but \(\mathcal A_\Pi=M_2(\mathbb C)\). At Bloch coordinates \((x,u,z)\), their probabilities are \((1+x,1-x,1+z,1-z)/4\). With exact expectations \(x,z\), the compatible Bloch vectors are \((x,u,z)\), \(u^2\le1-x^2-z^2\). Entropy is maximal at

\[
\widehat\rho_\Pi(x,z)=\tfrac12(I+xX+zZ).
\]

This erases the untested \(Y\) component in the attribution. The resulting linear map is positive but not completely positive: its Pauli multipliers \((1,0,1)\) violate the CP inequality \(1-\lambda_z\ge|\lambda_x-\lambda_y|\). Neither algebra generation nor canonical inference silently supplies a physical measuring operation.

Reading \(Z\) alone leaves the \(X,Y\) plane unresolved; including \(X\) leaves only \(Y\), and a performed \(Y\)-test removes this last direction. In particular, the faithful states \((I\pm aY)/2\), \(0<a<1\), agree on all four displayed effects despite their generated algebra being \(M_2(\mathbb C)\). The missing direction is an operational limitation; no spatial interpretation has been assigned to it.

\hyperref[fig-IV.1]{Figure IV.1} shows how the same fibre gives a sharp prediction interval. At \(x=3/5,z=0\) the unobserved coordinate ranges from \(-4/5\) to \(4/5\). The effect \(A=(I+Y)/2\) has expectation \((1+u)/2\). Here the least-cost state also gives the minimax answer. Theorem \hyperref[res-1.10]{1.10} treats general targets.

\bookfigure{%
% The disk z=0 has radius 23 mm. At x=3/5 the exact half chord is 18.4 mm.
\node[lead] at (40,64) {States with the same report};
\node[lead] at (113,64) {Possible readings of $A$};
\draw[gridline] (2,59.5)--(158,59.5);
\fill[light] (35,31) circle (23mm);
\draw[wire] (35,31) circle (23mm);
\draw[wire,->] (8,31)--(63,31) node[below right] {$x$};
\draw[wire,->] (35,5)--(35,57) node[left] {$u$};
\node[note,anchor=east] at (31,20) {$z=0$};
\draw[curve] (48.8,12.6)--(48.8,49.4);
\foreach \y in {12.6,31,49.4}{
  \draw[gridline,dashed] (48.8,\y)--(100,\y);
}
\foreach \y in {12.6,49.4}{\fill[accent] (48.8,\y) circle (1mm);}
\node[note,text=accent,above] at (69,49.4) {$u=4/5$};
\node[note,text=accent,below] at (69,12.6) {$u=-4/5$};
\fill[brick] (48.8,31) circle (1.25mm);
\node[note,text=brick,anchor=south east] at (48.9,33) {$\widehat\rho_\Pi$};
\node[note] at (45,5) {$x=3/5$};
\draw[wire] (100,8)--(100,54);
\draw[curve,line width=1.8pt] (100,12.6)--(100,49.4);
\foreach \y/\t in {8/0,54/1}{
  \draw[wire] (98,\y)--(102,\y) node[right] {\small $\t$};
}
\foreach \y/\p in {12.6/{\ell_A(y)=0.1},49.4/{u_A(y)=0.9}}{
  \fill[accent] (100,\y) circle (1.15mm);
  \node[note,anchor=west,text=accent] at (105,\y) {$\p$};
}
\fill[brick] (100,31) circle (1.25mm);
\node[note,text=brick,anchor=west] at (105,31) {Midpoint $0.5$};
\node[note] at (118,4) {$\langle A\rangle=(1+u)/2$};
}{\emph{\phantomsection\label{fig-IV.1}Figure IV.1. The measured coordinates fix the chord. Its midpoint minimises cost. The extreme compatible readings of \(A\) give a worst-case error of \(2/5\) at the midpoint.}}

\roomfor{100pt}
\subsection{1.3 Attention, pooled readings and the choice of a test}\label{attention-pooled-readings-and-the-choice-of-a-test}

Attention already has a native relational definition. For commuting \(S,U\), slices satisfy

\[
\operatorname{tr}_S(s_BA)=\omega(AB),\qquad B\in\mathcal A_U.
\]

Their generated algebra \(\operatorname{Att}(S|U)=\operatorname{alg}(I,\{s_B\})\) is the information about \(S\) implicated by access to \(U\). Call \(U\) \emph{far} from \(S\) when this algebra equals \(B_S=\operatorname{alg}(I,\rho_S)\) \cite[Definition 1.15]{bib-3}.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.6}\textcolor{accent}{\textbf{Theorem 1.6 (Attention and response factoring).}} Rendering onto \(\operatorname{Att}(S|U)\) preserves every correlation \(\omega(AB)\), \(A\in\mathcal A_S,B\in\mathcal A_U\). It is the least subalgebra with that property. Enlarging \(U\) enlarges attention. If \(U\) is far from \(S\), every correlation factors through \(B_S=\operatorname{alg}(I,\rho_S)\).

\emph{Proof.} Apply~\textcolor{accent}{\mbox{\cite[Theorem 1.16]{bib-3}}} to the trace-orthogonal rendering of the slice algebra. Its minimality and monotonicity give the first three claims. The far condition identifies that algebra with \(B_S\), giving the final factorisation. \(\square\)

This exact factoring requires no price policy. Far is not independence. On a correlated diagonal pair with unequal weights \(p,1-p\), each reader may perfectly register the other's spectral value while \(\nu(S|U)=0\). Far means no additional non-spectral information is needed for that relation. It can be directional; in a multi-block family \(B_S\) can be smaller than \(\mathcal B_S\).

For one-block factors the nearness decomposition is

\[
I(S:U)=m(S|U)+\nu(S|U),\qquad
\nu(S|U)=D(\rho_{SU}\Vert(E_0^S\otimes\mathrm{id})\rho_{SU}),
\]

where \(E_0^S\) renders onto the spectral-value algebra. Put \(\widetilde\rho=(E_0^S\otimes\mathrm{id})\rho_{SU}\). Volume III~\textcolor{accent}{\mbox{\cite[Lemma 1.8]{bib-3}}} and trace duality give, for any joint observable \(O\),

\[
|\operatorname{Tr}[(\rho_{SU}-\widetilde\rho)O]|
\le\|O\|\sqrt{2\nu(S|U)}.
\]

Taking \(O=A\otimes B\) bounds the error in replacing a full correlation by its far factorisation by \(\|A\|\|B\|\sqrt{2\nu(S|U)}\). A reader's coarse description thus has an exact equality criterion and quantitative error control.

Let \(\mathcal V\) be the real vector space of self-adjoint traceless perturbations. A finite reading with effects \(Q_1,\ldots,Q_m\) defines

\[
\mathscr L_Q:\mathcal V\longrightarrow\mathbb R^m,\qquad
X\longmapsto(\operatorname{tr}_S(XQ_j))_j.
\]

Its kernel consists of directions that the reading cannot resolve. For two actual states, applying the same map to their difference tests indistinguishability exactly.

D'Alessandro tests observability against the span generated by unitary controls~\textcolor{accent}{\mbox{\cite[Theorem 1]{bib-14}}}. Here the specified readings supply the span directly. A detectable change may still be impossible to quantify if other coordinates can vary too.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.7}\textcolor{accent}{\textbf{Proposition 1.7 (Attention across a schedule).}} For readings \(Q^{(1)},\ldots,Q^{(k)}\),

\[
\ker\mathscr L_{\mathrm{joint}}
=\bigcap_{\ell=1}^k\ker\mathscr L_{Q^{(\ell)}}.
\]

A specified perturbation is detectable against a fixed baseline precisely when it lies outside this intersection. A linear coordinate of an unknown perturbation is identifiable precisely when it vanishes on the intersection.

\emph{Proof.} The pooled map stacks the individual maps, which proves the kernel identity. Two perturbations give the same data exactly when their difference belongs to this kernel. A linear coordinate is constant on each such fibre exactly when it annihilates the kernel. \(\square\)

For example, measuring \((X+Z)/\sqrt2\) detects a change in \(x\) at fixed \(z\). Yet the Bloch vectors \((a,0,0)\) and \((0,0,a)\) give the same law for \(0<a<1\). The reading fixes \(x+z\) and leaves \(x\) undetermined, as Theorem \hyperref[res-1.5]{1.5} predicts. Repeating the same test on independent copies can improve precision without changing the kernel. Successive acts on a single system can expose additional history effects (§\hyperref[closing-the-effects-of-a-fixed-instrument-menu]{3.1}).

Subsets of a finite reading family can be compared by their unresolved kernels, retained divergences or record dimensions. This is internally computable. It does not automatically select a particular subset to occur.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.8}\textcolor{accent}{\textbf{Proposition 1.8 (Identical-port obstruction).}} If an automorphism preserves the state and all available structure while exchanging two distinct candidate ports, no covariant rule based on those data alone selects exactly one of those two ports.

\emph{Proof.} A choice of the first port would be carried to the second by the automorphism, while its input remains unchanged. Uniqueness would require the ports to coincide. \(\square\)

A rule can select both, neither, an invariant mixture, or an equivalence class. Selecting one requires a distinction in the data. A retained asymmetric record can supply that distinction if the selecting response actually reads it.

\roomfor{100pt}
\subsection{1.4 Identifying a continuation across realisations}\label{identifying-a-continuation-across-realisations}

Use the prediction fibre \(\mathscr C_\Pi(y)\) of Theorem \hyperref[res-1.5]{1.5}, its support \(q_y\), and a state \(\sigma_y\) in the fibre faithful on that support. The least-cost representative supplies such a state. Put

\[
\mathcal V_y=\operatorname{span}_{\mathbb R}
\{q_y,q_yE_hq_y\},\qquad
\mathcal N_y=\{B=B^*:\operatorname{tr}(\rho B)=0
\text{ for every }\rho\in\mathscr C_\Pi(y)\}.
\]

Consider a nonempty set of candidate future realisations \(r\), each consisting of a fixed finite protocol admissible on this fibre. For the same labelled terminal tests, its pulled-back effects are \(F_{r,z}\), with \(0\le F_{r,z}\le I\) and \(\sum_zF_{r,z}=I\). Each candidate's maps are held fixed over the input states being compared. They may branch on existing registers.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.9}\textcolor{accent}{\textbf{Theorem 1.9 (Identification of a continuation).}} A common future law \(p_z(y)\) is determined by the available history, independently of its compatible state and candidate realisation, exactly when

\[
F_{r,z}-p_z(y)I\in\mathcal N_y
\quad\text{for every }r,z.
\]

Equivalently, every \(q_yF_{r,z}q_y\) belongs to \(\mathcal V_y\), and the values \(\operatorname{tr}(\sigma_yF_{r,z})\) agree across \(r\). The annihilator is computable as

\[
B\in\mathcal N_y
\iff q_yBq_y\in\mathcal V_y
\ \text{and}\ \operatorname{tr}(\sigma_yB)=0.
\]

If all initial densities are allowed and all candidate maps are fixed, future laws are determined by the history map for every input, independently of candidate, precisely when the candidates share the same effect \(F_z\in\mathcal V_\Pi\) for each \(z\).

\emph{Proof.} For the recovery test take as possibilities the compatible pairs \((r,\rho)\) and as answer the full future law. Volume III~\textcolor{accent}{\mbox{\cite[Theorem 3.1]{bib-3}}} gives the supported span test for constancy at each fixed \(r\). Its value is obtained at \(\sigma_y\), so agreement at that representative is the remaining comparison across realisations. Setting the constant to zero gives the stated annihilator. Positivity and completeness of the effects make the common values a probability distribution.

For the final assertion, Theorem \hyperref[res-1.5]{1.5} gives membership in \(\mathcal V_\Pi\) for dependence only on the record map. Independence of candidate for every density gives \(\operatorname{tr}[\rho(F_{r,z}-F_{s,z})]=0\) for all \(\rho\), which implies equality of the Hermitian effects. The converse follows by linearity. \(\square\)

Agreement of candidate effects on a fibre removes ambiguity between realisations at a given compatible state. It does not alone remove dependence on an unrecorded part of that state. The scalar-class condition in the theorem enforces both requirements. Even when it holds, it identifies the future record law, which can agree for several distinct acts; it need not identify an event order or its implementation.

A qubit separates the two requirements. Suppose the available record gives only \(\operatorname{tr}(\rho Z)=z\), with \(|z|<1\). If every candidate has the same future effect \((I+X)/2\), then they agree with one another on every input. Nevertheless the compatible states

\[
\rho_\pm=\tfrac12(I+zZ\pm aX),\qquad
0<a<\sqrt{1-z^2},
\]

give future weights \((1\pm a)/2\). Candidate agreement has not removed the unrecorded \(X\) direction.

Conversely, take two candidates with pulled-back effects \((I+Z)/2\) and \((I-Z)/2\), as obtained by reading \(Z\) with and without an intervening bit flip. Each individual prediction is constant on this fibre, but their values \((1+z)/2\) and \((1-z)/2\) differ when \(z\ne0\). At \(z=0\) the two effects agree on the fibre although they are different operators. This explains why a single record uses the affine annihilator \(\mathcal N_y\), whereas the criterion over all possible records requires operator equality.

The same criterion covers a fully known current density. Its fibre is a singleton, so hidden-state variation disappears. Candidate continuations can still assign different values to that one density. Increasing the precision of present-state tomography cannot resolve an ambiguity that lies wholly in which continuation occurs. Proposition \hyperref[res-6.3]{6.3} later exhibits exactly this case using intrinsic actions throughout.

The fixed-map qualification matters for intrinsic action. If each candidate generator is recomputed from each unknown current state, then

\[
F_{r,z}(\rho)=U_r(\rho)^*Q_zU_r(\rho)
\]

can depend on that state. The exact criterion is then constancy of \((\rho,r)\mapsto\operatorname{tr}[\rho F_{r,z}(\rho)]\) on the admissible configurations with that history. One cannot replace it by membership of a single fixed effect in a linear span. The native example in Proposition \hyperref[res-6.3]{6.3} holds the entire current state fixed and varies only which family acts, so it avoids this issue.

\textbf{Three levels of access.} A stage \(\mathcal A\simeq\bigoplus_c M_{d_c}(\mathbb C)\) has real Hermitian part of dimension \(\sum_c d_c^2\). For a fixed experiment its readable Hermitian expectations form a \textbf{linear} space \(F\) containing \(I\). On the full state domain this is exact. If \(E\notin F\), choose a Hermitian \(D\) orthogonal to \(F\) with \(\operatorname{tr}DE\ne0\). It is traceless. Adding and subtracting a sufficiently small multiple of \(D\) at a faithful density gives equal records and different \(E\).

If any observable in a chosen subalgebra can be tested, the least such algebra supporting \(F\) is \(\mathcal A_0=C^*(F)\). Products may add information. For fixed Hermiticity-preserving pullbacks \(S_i\), the least algebra that also updates \textbf{every} one of its tests is the stable value of

\[
\mathcal A_{n+1}=C^*\!\left(\mathcal A_n\cup\bigcup_i S_i\mathcal A_n\right).
\]

Minimality follows by induction inside any competing algebra, termination by dimension. When \(F\) is invariant and the \(S_i\) are unital \(*\)-homomorphisms, the first algebra already works. For general channels both enlargements can be strict.

\textbf{How an extra test destroys agreement.} On four classical points set \(e=(0,\tfrac12,1,0)\). A channel \(P\) sends every point to point 2. A second \(Q\) does the same except at point 4, which goes equally to 1 or 3. Their expectation pullbacks send \(e\) to the constant \(1/2\). Thus \(\operatorname{span}(I,e)\) is invariant and common at every horizon. Yet

\[
P^*e^2=\tfrac14 I,\qquad
Q^*e^2=(\tfrac14,\tfrac14,\tfrac14,\tfrac12).
\]

The algebra of \(e\) distinguishes three levels but still identifies points 1 and 4. The last display forces the stable algebra to separate them, hence to be all four-point functions. The three spaces of Hermitian tests have real dimensions \(2,3,4\). A single binary test of effect \(e\) does not give a test of \(e^2\).

Multiplication adds questions that may require new experiments. In~\textcolor{accent}{\mbox{\cite[Theorem 6.10]{bib-3}}}, common Heisenberg images agree as operators, so their products agree as well. Agreement of scalar expectations alone gives a linear space.

\roomfor{100pt}
\subsection{1.5 Sharp errors for exact and noisy readings}\label{sharp-errors-for-exact-and-noisy-readings}

For the following quantitative results restrict to a full matrix stage \(M_d\). Use the effects and prediction classes of Theorem \hyperref[res-1.5]{1.5}, writing

\[
\mathscr C_\Pi(y)=
\{\rho\ge0:\operatorname{Tr}\rho=1,\
\operatorname{Tr}\rho E_h=y_h\}.
\]

As before, \(y\) denotes attainable exact history probabilities for the fixed protocol; a finite sample estimates them.

In scalar optimal recovery~\textcolor{accent}{\mbox{\cite[§2]{bib-15}}} the midpoint of the compatible interval minimises worst-case absolute error. We seek certificates for its endpoints.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.10}\textcolor{accent}{\textbf{Theorem 1.10 (Exact prediction error).}} For a Hermitian target \(A\), the values compatible with \(y\) form the interval

\[
[\ell_A(y),u_A(y)]
=\left[
\min_{\rho\in\mathscr C_\Pi(y)}\operatorname{Tr}\rho A,\
\max_{\rho\in\mathscr C_\Pi(y)}\operatorname{Tr}\rho A
\right].
\]

Its optimal worst-case scalar prediction is the midpoint, with error \(e_A(y)=(u_A(y)-\ell_A(y))/2\). Moreover,

\[
\inf_f\sup_\rho
\left|\operatorname{Tr}\rho A-f(\rho|_{\mathcal V_\Pi})\right|
=\sup_y e_A(y)
=\eta_{\mathcal V_\Pi}(A),
\qquad
\eta_{\mathcal V}(A):=\inf_{B\in\mathcal V}\|A-B\|_\infty,
\]

where the infimum includes every real scalar decoder, linear or nonlinear. If this distance is positive, two states with the same protocol predictions have target separation exactly \(2\eta_{\mathcal V_\Pi}(A)\).

\emph{Proof.} The fibre is compact and convex, so the continuous affine target takes its extrema and every intermediate value. Any scalar prediction has maximum error at least half the interval width, attained by its midpoint. A nearest \(B\in\mathcal V_\Pi\) exists and gives a decoder with error at most \(\|A-B\|_\infty\). This settles the zero-distance case. Otherwise real Hahn--Banach separation and operator-norm/trace-norm duality give a Hermitian \(X\) with

\[
\|X\|_1=1,\qquad
\operatorname{Tr}XB=0\quad(B\in\mathcal V_\Pi),\qquad
\operatorname{Tr}XA=\eta_{\mathcal V_\Pi}(A).
\]

Since the identity belongs to the test space, \(\operatorname{Tr}X=0\), so its positive and negative parts each have trace \(1/2\). The states \(\rho_\pm=2X_\pm\) agree on the entire test space and differ in the target by \(2\eta_{\mathcal V_\Pi}(A)\). Every decoder assigns the same prediction to their common record, forcing at least one absolute error to be at least \(\eta_{\mathcal V_\Pi}(A)\). The fibre midpoint result gives the equality with \(\sup_y e_A(y)\). \(\square\)

Thus exact identification is possible precisely for targets in the recorded span, while every other target has an optimal error and an actual indistinguishable-state witness. The endpoints are finite semidefinite optimisation problems. If \(B_-,B_+\) belong to the test space and \(B_-\le A\le B_+\), the record itself evaluates their expectations and certifies a containing interval.

For example, measure only \(Z\) on a qubit and target \(A=X+aZ\), with fixed real \(a\). Given \(z=\langle Z\rangle\), the Bloch ball gives the exact interval

\[
az-\sqrt{1-z^2}\ \le\langle A\rangle\le\
az+\sqrt{1-z^2}.
\]

The predictor \(az\) has error \(\sqrt{1-z^2}\). The global error is one, attained at the blank record \(z=0\), but the pure records \(z=\pm1\) identify the target exactly. A global limitation and an informative individual record can therefore coexist.

Successively pooled exact protocols give nested compact fibres. Their target intervals decrease to the interval of their intersection: choose extremising states, extract a convergent subsequence, and note that its limit lies in every earlier closed fibre. In one \(M_d\), the pooled effect span has at most \(d^2-1\) strict dimension increases beyond the identity. This bounds independent constraints, not the protocol index when they arrive or the number of samples needed to estimate them.

The least-cost representative supplies a second, sometimes sharper certificate. Let \(\widehat\rho_y\) be the representative of Theorem \hyperref[res-1.5]{1.5}, and let \(q_y\) be the join of all fibre supports. On that corner define

\[
\mathcal V_y=\operatorname{span}_{\mathbb R}
\{q_y,q_yE_hq_y\},\qquad
\eta_y(A)=\operatorname{dist}_\infty(q_yAq_y,\mathcal V_y).
\]

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.11}\textcolor{accent}{\textbf{Theorem 1.11 (Residual-cost and noisy-record certificates).}} Every \(\rho\in\mathscr C_\Pi(y)\) satisfies

\[
\begin{aligned}
|\operatorname{Tr}(\rho-\widehat\rho_y)A|
&\le\eta_y(A)\min\{2,\sqrt{2D(\rho\|\widehat\rho_y)}\}\\
&\le\eta_y(A)\min\{2,\sqrt{2H(\widehat\rho_y)}\}.
\end{aligned}
\]

The divergence is exactly \(H(\widehat\rho_y)-H(\rho)
=c(\rho)-c(\widehat\rho_y)\), with both costs on the same stage. For approximate records, define

\[
d_{\mathcal V}(\rho,\sigma)=
\sup_{B\in\mathcal V,\ \|B\|_\infty\le1}
|\operatorname{Tr}(\rho-\sigma)B|.
\]

If \(d_{\mathcal V}(\rho,\sigma)\le\epsilon\), then

\[
|\operatorname{Tr}(\rho-\sigma)A|
\le\inf_{B\in\mathcal V}
\{2\|A-B\|_\infty+\epsilon\|B\|_\infty\}.
\]

\emph{Proof.} Theorem \hyperref[res-1.5]{1.5} gives a representative faithful on \(q_y\), with its supported logarithm in \(\mathcal V_y\), and the stated divergence identity. The state difference annihilates \(\mathcal V_y\). Subtract any \(B\) in that space from \(q_yAq_y\), apply trace/operator norm duality and minimise. The trace norm is at most two and at most \(\sqrt{2D(\rho\|\widehat\rho_y)}\). The second bound is the finite Pinsker inequality of~\textcolor{accent}{\mbox{\cite[Lemma 1.8]{bib-3}}}. Finally \(H(\rho)\ge0\) bounds the residual divergence by \(H(\widehat\rho_y)\). For noisy records, split \(A=(A-B)+B\), bound the first term by \(2\|A-B\|_\infty\), and use the definition of \(d_{\mathcal V}\) on the second. \(\square\)

The final entropy bound is computable from the observation map and exact record. It does not postulate an inaccessible maintenance budget. A nearly pure representative certifies accurate omitted-observable predictions after multiplication by the target's distance from the measured span. If the representative is pure, the fibre is a singleton.

Probability-estimation error must still be translated through the actual effects. For \(B=b_0I+\sum_hb_hE_h\), effect errors \(\epsilon_h\) imply a \(B\)-error at most \(\sum_h|b_h|\epsilon_h\). Those coefficient norms cannot be discarded when the observation map is poorly conditioned. Nor can repeated sampling resolve exact fibre ambiguity. If two one-run distributions \(P,Q\) have total variation \(v\) and target separation \(g\), any estimator from \(N\) independent repetitions has maximum expected absolute error at least

\[
\frac g2\bigl(1-\operatorname{TV}(P^{\otimes N},Q^{\otimes N})\bigr)
\ge\frac g2\max(0,1-Nv).
\]

Indeed, integrate the sum of its two errors against the pointwise minimum of the distributions; the integrand is at least \(g\), and the common mass is \(1-\operatorname{TV}\). Tensor-product telescoping gives the last inequality. Independence describes this comparison protocol, rather than a universal outcome law.

When the record consists of both complete one-body marginals, the representative is \(\rho_A\otimes\rho_B\), and the residual divergence is \(I(A:B)_\rho\). For the local test space \(\mathcal V=\{B_A\otimes I+I\otimes B_B\}\),

\[
|\operatorname{Tr}(\rho-\rho_A\otimes\rho_B)G|
\le\eta_{\mathcal V}(G)\sqrt{2I(A:B)_\rho}
\le2\eta_{\mathcal V}(G)
\sqrt{\min\{H(\rho_A),H(\rho_B)\}}.
\]

The last inequality follows from \(H(AB)\ge|H(A)-H(B)|\), itself obtained by purifying \(AB\) and applying subadditivity. A pure observed marginal therefore certifies that its hidden correlations vanish. For largest eigenvalue \(1-\delta\) in dimension \(d\ge2\), entropy concavity gives \(H\le H_{\mathrm{bin}}(\delta)+\delta\log(d-1)\), making the near-pure bound explicit.

\textbf{Prediction from successively tighter constraints.} Theorems \hyperref[res-1.10]{1.10} and \hyperref[res-1.11]{1.11} treat a specified observation. Suppose instead that a later observation can rule out some of the states still possible today. How tight can the bounds on an old reading become?

For fixed tensor embeddings \(\mathcal A_n\subset\mathcal A_{n+1}\), let \(\mathcal K_n\) be nonempty compact sets of allowed states, with every restriction from \(\mathcal K_{n+1}\) belonging to \(\mathcal K_n\). Fix a Hermitian target \(A\in\mathcal A_m\). For \(n\ge m\), define

\[
\ell_n=\min_{\rho\in\mathcal K_n}\rho(A),\qquad
u_n=\max_{\rho\in\mathcal K_n}\rho(A).
\]

Each state at level \(n+1\) restricts to an allowed state at level \(n\). Hence \(\ell_n\le\ell_{n+1}\le u_{n+1}\le u_n\). Both sequences converge. The interval encloses the possible readings. For example, two allowed states with readings zero and one give the entire interval \([0,1]\) as bounds while neither gives the midpoint.

Each limiting endpoint occurs in a compatible family. Choose a minimiser at each level and restrict it to every earlier level. Compactness gives a convergent subsequence at the first level, then a further subsequence at the second, and so on. The diagonal subsequence converges at each fixed level. Continuity of restriction makes the limits consistent, closedness keeps them admissible and evaluation on \(A\) gives \(\lim_n\ell_n\). Maximising gives the other endpoint. The two endpoints coincide exactly when all compatible families agree on \(A\).

There is no universal rate. Keep both alternatives through any chosen level, extending each by blank factors, then exclude one at the next level. An arbitrarily long period of constant bounds can precede a decisive observation.

For a scalar quantity with bounded attainable set the minimax answer is its midrange, with worst error half its diameter. This uses just the triangle inequality. For a finite probability vector the corresponding problem is the radius of the feasible laws in a specified metric. Coordinatewise midpoints need not form a distribution.

Theorem \hyperref[res-1.10]{1.10} proves a global operator-distance identity for exact readings. The following version closes the gap between an upper certificate from noisy readings and a worst-case optimum for a specified error model.

The noisy recovery formula in~\textcolor{accent}{\mbox{\cite[Theorem 4]{bib-15}}} uses a symmetric model. Here symmetry enters through half-differences of states. These fill the traceless Hermitian trace-norm unit ball, on which scalar shifts of the target disappear. Positive error allowances rescale the readings. Zero allowances impose equalities.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.12}\textcolor{accent}{\textbf{Proposition 1.12 (Box uncertainty).}} Allow all densities on a finite algebra. Observe \(y_j=\rho(E_j)+e_j\) with arbitrary simultaneous errors \(|e_j|\le\epsilon_j\). For a fixed Hermitian \(Q\) the global minimax absolute error over all decoders is

\[
\begin{aligned}
r&=\min_{c_0,c}\left(
\left\|Q-c_0I-\sum_j c_jE_j\right\|_\infty
+\sum_j\epsilon_j|c_j|\right)\\
&=\max_D\left\{\operatorname{tr}(DQ):
\operatorname{tr}D=0,\ \|D\|_1\le1,\
|\operatorname{tr}(DE_j)|\le\epsilon_j\right\}.
\end{aligned}
\]

Here \(D\) is Hermitian. An affine decoder attains the global optimum even among nonlinear ones.

\emph{Proof.} The first expression is an upper bound by using \(c_0+\sum c_j y_j\). For equality take the distance of \((Q,0)\) from the subspace of pairs \((c_0I+\sum c_jE_j,(\epsilon_jc_j)_j)\) in the norm \(\|(B,z)\|=\|B\|_\infty+\|z\|_1\). A nearest point exists in finite dimension. The dual unit ball is \(\|D\|_1\le1,\ \|v\|_\infty\le1\). Annihilation of the subspace requires \(\operatorname{tr}D=0\) and \(\operatorname{tr}(DE_j)+\epsilon_j v_j=0\). Distance duality gives the second formula, including zero tolerances.

For any feasible \(D=D_+-D_-\) the two states \(2D_\pm+(1-\|D\|_1)\tau\) with a common filler density \(\tau\) have intersecting observation boxes. Their midpoint report is possible for both, yet the target separation is \(2|\operatorname{tr}DQ|\). This gives the reverse bound. \(\square\)

The box is a model of uncertainty. Sampling error with correlations, a restricted preparation family, and state-dependent generators each require their own attainable set. A confidence region must be justified separately.

\roomfor{100pt}
\subsection{1.6 Common calibrations and the geometry of a record}\label{common-calibrations-and-the-geometry-of-a-record}

The central unresolved step is \textbf{joint prediction across independently specified experiments}. A fitted law within each device can still fail when the device, source preparation or resolution is unreported. The following test locates precisely where this happens for linear readings.

Let \(\lambda\) range over allowed realizations. It can index different finite stages. In each, admit all density matrices and form observed vectors \(y_j=\rho(E_{\lambda j})\) and a target \(z=\rho(Q_\lambda)\). Write \(Y_\lambda\) for the attainable observation set. The report does not include \(\lambda\).

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.13}\textcolor{accent}{\textbf{Proposition 1.13 (Compatibility of calibrations).}} There is a single decoder on \(\bigcup_\lambda Y_\lambda\) iff

\begin{enumerate}
\tightlist
\item
  \(Q_\lambda\) lies in the real span of \(I,E_{\lambda j}\) for every realization.
\item
  The induced affine predictions agree on every overlap \(Y_\lambda\cap Y_\mu\).
\end{enumerate}

If all \(Y_\lambda\) have the same affine hull \(H\) and the graph joining pairs whose overlap spans \(H\) is connected, a common decoder exists iff a \textbf{single coefficient vector} satisfies

\[
Q_\lambda=c_0 I_\lambda+\sum_j c_j E_{\lambda j}
\quad\text{for every }\lambda .
\]

\emph{Proof.} A decoder on the union restricts to each component. The full-domain separation argument of Theorem \hyperref[res-1.5]{1.5} gives the span criterion. Each representation evaluates to a well-defined affine prediction on its attainable set. Pairwise agreement is necessary and lets us define a decoder on the union without choosing a preferred realization. Two affine functions agreeing on an affinely spanning overlap agree on \(H\). Propagate along paths. Extend the resulting affine function to the ambient observation space. Separation by all states gives each operator equality. The converse is evaluation. \(\square\)

Neither overlap nor full preparation access can be omitted silently. Three devices with singleton reports \(0,1,2\) and respective targets \(0,0,1\) have a common decoder but no common affine coefficients. For restricted preparations use the actual joint fibres of Theorem \hyperref[res-1.9]{1.9}. A noisy version for a proposed common affine law is obtained by bounding each operator residual and adding the weighted reading errors in the box model. The best common affine bound need not be the best nonlinear one.

This supplies a practical test for the phrase ``the same law.'' Within each realization compute the unread directions. Between realizations compare the answers at overlapping reports. Failure of either step gives a specific pair of indistinguishable inputs to resolve.

Use one complete protocol from the preceding construction, with nonzero effects \(E_h\), probabilities \(p_h(\rho)\), and actual test space \(\mathcal V_\Pi\). A collection of protocols can be made one record by a specified choice distribution whose label is retained. The geometry below concerns the resulting probability vector, with its instrument fixed throughout.

Compare the restricted distinguishability norm~\textcolor{accent}{\mbox{\cite[Lemma 2]{bib-16}}}. Here a single record may leave distinct states indistinguishable.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.14}\textcolor{accent}{\textbf{Theorem 1.14 (Protocol geometry and readable work).}} The quantity

\[
d_\Pi(\rho,\sigma)=\tfrac12\sum_h|p_h(\rho)-p_h(\sigma)|
\]

is a metric on prediction-equivalence classes. It equals the largest probability difference obtainable by classical two-outcome postprocessing of this record. At a faithful reference \(\rho\), the full classical record-cost Hessian pulls back to

\[
g^{\mathrm{rec}}_{\Pi,\rho}(X,Y)
=\sum_h\frac{\operatorname{tr}(XE_h)\operatorname{tr}(YE_h)}{p_h(\rho)}
\]

for trace-zero Hermitian variations. Its null space is exactly the annihilator of \(\mathcal V_\Pi\); the local prediction dimension is \(\dim_{\mathbb R}\mathcal V_\Pi-1\). Stochastic postprocessing contracts both rulers, while \(n\) independent repetitions multiply the local Hessian by \(n\).

There is also a unique minimum-BKM lift of a prediction tangent. Choose a basis \(F_1,\ldots,F_d\) of \(\mathcal V_\Pi\) modulo the identity, put \(dy_a=\operatorname{tr}(XF_a)\), and define

\[
\widetilde F_a=F_a-\operatorname{tr}(\rho F_a)I,\qquad
\mathcal O_\rho(A)=\int_0^1\rho^sA\rho^{1-s}\,ds,
\]

\[
C_{ab}=\operatorname{tr}\bigl[\widetilde F_a\mathcal O_\rho(\widetilde F_b)\bigr].
\]

For \(d>0\), \(C\) is positive definite, and the minimising variation and its norm are

\[
X_* =\mathcal O_\rho\left(\sum_a(C^{-1}dy)_a\widetilde F_a\right),
\qquad g^{\mathrm{in}}_{\Pi,\rho}(dy,dy)=dy^TC^{-1}dy.
\]

Every lift \(X\) satisfies the exact orthogonal decomposition

\[
g_{\mathrm{BKM},\rho}(X,X)
=g^{\mathrm{in}}_{\Pi,\rho}(dy,dy)
+g_{\mathrm{BKM},\rho}(X-X_*,X-X_*).
\]

The trivial prediction space has minimum lift zero. Finally, the actual first-order work \(\operatorname{tr}(XK_S)\) is determined by \(dy\) for all such variations if and only if \(K_S\in \mathcal V_\Pi\). This condition holds at a faithful least-cost representative \(\widehat\rho_\Pi(y)\).

\emph{Proof.} Total variation is a pseudometric on states, with zero precisely at equal prediction vectors. The difference of two probability vectors has sum zero; summing its positive components realises half its \(\ell^1\) norm and maximises all postprocessed event differences. Thus it is a metric on the quotient. The differential of the probability map is \(X\mapsto(\operatorname{tr}XE_h)_h\), with rank \(\dim \mathcal V_\Pi-1\) on trace-zero variations. Faithfulness gives an open neighbourhood in the trace-one affine space, so this is the local dimension.

Differentiating \(\log m+\sum_hp_h\log p_h\), the reference cost on the actual \(m\)-outcome record algebra, gives the displayed Hessian. Equivalently,

\[
D_{\mathrm{cl}}(p(\rho+\epsilon X)\|p(\rho))
=\tfrac12\epsilon^2g^{\mathrm{rec}}_{\Pi,\rho}(X,X)+O(\epsilon^3).
\]

Every nonzero effect has positive probability at a faithful state, so the Hessian vanishes exactly when every tested derivative vanishes. For a column-stochastic postprocessing \(T\), the \(\ell^1\) triangle inequality proves total-variation contraction. After omitting zero output rows, weighted Cauchy--Schwarz gives

\[
\frac{(\sum_hT_{zh}dp_h)^2}{\sum_hT_{zh}p_h}
\le\sum_hT_{zh}\frac{dp_h^2}{p_h};
\]

summing proves Hessian contraction. For independent repetitions, the joint log-score is a sum of independent individual scores with mean zero. Its variance, which is the Hessian, is therefore multiplied by \(n\).

The map \(\mathcal O_\rho\) is strictly positive and self-adjoint for the Hilbert--Schmidt inner product, and hence invertible. It is the inverse of the logarithmic derivative in \cite[Proposition 1.6]{bib-3}. Its diagonal-basis coefficients are the positive logarithmic means of eigenvalues. Consequently \(v^TCv=\operatorname{tr}[A\mathcal O_\rho(A)]>0\) for nonzero \(A=\sum_av_a\widetilde F_a\); independence modulo the identity proves definiteness. Also \(\operatorname{tr}\mathcal O_\rho(A)=\operatorname{tr}(\rho A)\). Thus \(X_*\) is trace zero and has the required derivatives \(C C^{-1}dy=dy\). For any other lift, \(Y=X-X_*\) annihilates every \(F_a\), so

\[
g_{\mathrm{BKM},\rho}(Y,X_*)
=\operatorname{tr}\left[Y\sum_a(C^{-1}dy)_a\widetilde F_a\right]=0.
\]

Orthogonal expansion proves the norm identity and uniqueness.

The expectation-separation clause of Theorem \hyperref[res-1.5]{1.5}, applied to the slope \(K_S\), proves that all tested derivatives determine its pairing exactly when \(K_S\in \mathcal V_\Pi\). If \(K_S=bI+\sum_a\lambda_aF_a\), the value is \(\sum_a\lambda_a dy_a\); faithfulness ensures that every sufficiently small trace-zero variation is admissible. At the least-cost representative, Theorem \hyperref[res-1.5]{1.5} gives \(\log\widehat\rho_\Pi=\sum_a\lambda_aF_a-\log Z\), proving the last assertion. \(\square\)

\textbf{Two metrics for the same experiment.} At the qubit blank the binary test \(E_\pm=(I\pm\eta Z)/2\), \(0<\eta\le1\), registers a change along \(\rho=(I+zZ)/2\). The registered metric is \(g^{\mathrm{rec}}=\eta^2dz^2\), while the minimum input cost is \(g^{\mathrm{in}}=dz^2\).

For the Braunstein--Caves bound~\textcolor{accent}{\mbox{\cite{bib-17}}} and the logarithmic mean, see \cite[Theorem 1.1 and Example 3]{bib-18}.

At a faithful density \(\rho\) on \(S\), the symmetric logarithmic derivative of a traceless Hermitian tangent \(f\) is the unique Hermitian \(L_f\) satisfying \(f=(\rho L_f+L_f\rho)/2\). Define \(g_{\mathrm{SLD},\rho}(f,f)=\operatorname{tr}_S(\rho L_f^2)\). In an eigenbasis of \(\rho\), the entry \((L_f)_{ij}=2f_{ij}/(p_i+p_j)\) is well defined because all \(p_i>0\). For every lift \(X\),

\[
g^{\mathrm{rec}}_{\Pi,\rho}(X,X)
\le g_{\mathrm{SLD},\rho}(X,X)
\le g_{\mathrm{BKM},\rho}(X,X).
\]

Indeed \(dp_h=\operatorname{Re}\operatorname{tr}_S(\rho L_XE_h)\), so Cauchy--Schwarz bounds \((dp_h)^2/p_h\) by \(\operatorname{tr}_S(\rho L_X E_h L_X)\). Sum over \(h\). The second inequality follows because the logarithmic mean is at most the arithmetic mean. Taking the minimum over lifts bounds the registered metric by \(g^{\mathrm{in}}\).

For the continuing \(X,Z\) example of Theorem \hyperref[res-1.5]{1.5}, the blank-state registered metric is \((dx^2+dz^2)/2\), with invisible \(Y\)-direction. The prediction space is two-dimensional although the effects generate the full qubit algebra. Adding the missing test increases the tested span and changes the dimension of this prediction space, without assigning it a spatial interpretation.

These rulers are invariant under simultaneous unitary relabelling of all protocol data. Matched rescaling \(K\mapsto\kappa K\), \(t\mapsto t/\kappa\) also leaves every realised act and prediction probability unchanged. A change in cost units multiplies its numerical Hessian by the corresponding factor; it does not change which directions are visible. Neither invariance selects the actual protocol or its faithful reference state.

The geometry concerns prediction classes. Its readable-work condition can hold for the least-cost attribution and fail for the actual state. Spatial force or mass interpretations additionally require the realised state, tests, motion and clock relation.

\clearpage

\roomfor{146pt}
\setlength{\parskip}{5pt plus 1pt minus 1pt}
\section{2. Which differences can a receiver detect?}\label{which-differences-can-a-receiver-detect}

A test may be mathematically defined on the whole stage and inaccessible to a given receiver. To decide which differences can reach that receiver, hold the protocol fixed and pull the actual reading back through its acts.

\roomfor{100pt}
\subsection{2.1 Which transactions can affect a reader?}\label{which-transactions-can-affect-a-reader}

A transaction sequence specifies acts. A causal order records which acts can influence a given reading. The receiver may know a record without knowing that order.

In Construction \hyperref[res-6.4]{6.4} the act of writing changes the state on which the following slope is evaluated. A physical write must therefore be included among the transactions whose influence is being tested.

Fix a tensor decomposition of a finite stage and a finite list of unitaries \(W_1,\ldots,W_m\). Each \(W_j\) acts in the algebra of a specified set \(S_j\) of factors. The initial state and this list define every intermediate state and every joint outcome statistic of included record tests. We consider all such finite configurations; no preferred interaction graph is added to the foundation.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-2.1}\textcolor{accent}{\textbf{Definition 2.1 (Transaction dependency).}} Put \(j\prec_0 k\) when \(j<k\) and \(S_j\cap S_k\ne\varnothing\). The transitive closure is the \emph{transaction dependency order}. For a final test on factors \(R\), its backward support is obtained by starting from \(R\) and inspecting transactions in reverse: if \(S_j\) intersects the current support, adjoin \(S_j\); otherwise leave the support unchanged.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-2.2}\textcolor{accent}{\textbf{Proposition 2.2 (Finite causal cone).}} The initial expectation of a final test depends only on the initial restriction to its backward support. Swapping adjacent transactions with disjoint supports leaves the final state unchanged. Any two linear extensions of the dependency order therefore give the same final state.

\emph{Proof.} In the Heisenberg picture, the test becomes \(W_1^*\cdots W_m^*AW_m\cdots W_1\). Conjugation by \(W_j\) does nothing when its support is disjoint from the current test support; otherwise the new support lies in their union. Induction gives the backward-support claim. Disjoint tensor algebras commute, so their unitaries can be exchanged. Linear extensions of a finite partial order are connected by adjacent exchanges of incomparable elements, which here have disjoint supports. \(\square\)

The support cone is an upper bound on influence. An identity act, a cancellation, or a state-dependent equality can make an allowed dependence vanish. Actual registration is stronger: two specified alternatives must give different probabilities on one fixed receiving boundary. This supplies a finite causal test without assuming a spatial metric, a signal speed or a global clock.

\textbf{Actual influence.} A support path says that an encounter can couple a source to a receiver. The actual pulled-back tests determine whether it does. Fix a source factor \(A\), the other input factors in a specified state \(\eta\), a realised transaction word \(W=W_m\cdots W_1\), and a receiver POVM \(\{F_h\}\) on \(B\). Its reduced channel and initial source effects are

\[
\Gamma_{B\leftarrow A}(\rho_A)
=\operatorname{Tr}_{\overline B}[W(\rho_A\otimes\eta)W^*],
\qquad G_h=\Gamma_{B\leftarrow A}^*(F_h).
\]

The comparison keeps this actual word, preparation of the other factors, and receiver protocol fixed. If the word came from intrinsic slopes at a reference state, the formula does not claim that recomputing the native slopes regenerates the same word for every counterfactual source preparation.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-2.3}\textcolor{accent}{\textbf{Theorem 2.3 (Actual influence).}} Some pair of source states produces different receiving record laws if and only if at least one \(G_h\) is non-scalar. Equivalently, \(\operatorname{span}_{\mathbb R}\{I,G_h\}\) has dimension greater than one. A trace-zero source variation \(X\) changes the record by exactly \((\operatorname{tr}XG_h)_h\). For fixed source alternatives, the largest postprocessed receiving probability difference is

\[
\tfrac12\sum_h|\operatorname{tr}[(\rho_A-\sigma_A)G_h]|
\le\tfrac12\|\rho_A-\sigma_A\|_1.
\]

\emph{Proof.} The receiving probabilities are \(\operatorname{tr}(\rho_AG_h)\). Theorem \hyperref[res-1.5]{1.5} applied to this pulled-back effect space says they distinguish some source states exactly when the space contains a non-scalar observable; the same linear map gives the variation formula. The \(G_h\) form a POVM because \(\Gamma^*\) is positive and unital. Theorem \hyperref[res-1.14]{1.14} gives its optimal postprocessing difference, and~\textcolor{accent}{\mbox{\cite[Lemma 1.8]{bib-3}}} bounds every resulting effect by the source trace distance. \(\square\)

The backward support cone of Proposition \hyperref[res-2.2]{2.2} is a sufficient zero test: if the source lies outside the backward support of all receiving effects, every \(G_h\) is scalar. The converse must use the actual operators. Two successive SWAPs have genuine two-factor supports and permit a temporal path, but their product is the identity. With the receiver initially fixed, its final law is source-independent. An intermediate reading could nevertheless detect the transferred state.

The same criterion quantifies how much of the source is accessible. The exact receiving prediction vector determines every source density if and only if \(\operatorname{span}_{\mathbb R}\{I,G_h\}\) is the whole Hermitian source space. The all-state separation criterion of Theorem \hyperref[res-1.5]{1.5} gives faithful indistinguishable states when the span is proper and complete identification when it is full. This is identifiability from the probability law, not recovery of an unknown state from a single observed outcome. A SWAP followed by complete receiving tomography meets the criterion; a transmitted population bit alone does not.

Actual influence can also be directional. A CNOT with control \(A\) and target \(B\), with \(B\) ready in \(|0\rangle\), transmits the alternatives \(|0\rangle_A,|1\rangle_A\) perfectly to the test \(|1\rangle\langle1|_B\). Fixing \(A\) in \(|0\rangle\) instead, and varying \(B\), changes no reading on \(A\). Both comparisons use the same unitary support. Thus the operational contrast can quantify realised transfer without supplying a spatial metric: it need not be symmetric, and perfect transfer between distinct factors has zero distinguishability loss. A physical speed law additionally needs the selected schedule, localisation readings and calibrated clocks.

For a source of capacity at least two, define the transfer coefficient by

\[
\sup_{\rho\ne\sigma}
\frac{d_{\Pi,B}(\Gamma\rho,\Gamma\sigma)}{\tfrac12\|\rho-\sigma\|_1}.
\]

For a scalar source, define the coefficient to be zero. With this convention it lies in \([0,1]\) and is positive exactly under Theorem \hyperref[res-2.3]{2.3}'s influence condition. Its value one certifies a perfectly transferred distinction, not every distinction. In the CNOT example the source alternatives \(|+\rangle\) and \(|-\rangle\) both give the blank receiver state, although the computational alternatives transfer perfectly. The coefficient therefore measures the strongest available contrast; the full pulled-back effect space records what is lost as well as what is carried.

\roomfor{100pt}
\subsection{2.2 Hidden distinctions and shared records}\label{hidden-distinctions-and-shared-records}

Let \(\mathcal F\) be a specified finite unital \(^*\)-algebra of accessible tests, with all its effects available. Let \(\mathcal C\subseteq\mathcal F\) be a unital \(^*\)-subalgebra whose complete restriction is reported in a census. Here retention means access to the indicated tests during the comparison. No relaxation or fixed-point law is assumed. A distinction is hidden from the census when two retained states differ but agree on every element of \(\mathcal C\).

\roomfor{62pt}

\leavevmode\phantomsection\label{res-2.4}\textcolor{accent}{\textbf{Proposition 2.4 (Hidden distinctions and delegation).}} If two states on \(\mathcal F\) agree on \(\mathcal C\) but differ on \(X\in\mathcal F\), then \(\mathcal C\subsetneq\mathcal F\) and \(X\notin\mathcal C\). Conversely every proper inclusion of unital \(^*\)-algebras admits faithful states with equal census restriction and different retained expectations. A response uses hidden distinctions precisely when a tested component fails to factor through \(\mathcal C\).

\emph{Proof.} Different expectations exclude \(X\in\mathcal C\). For a proper inclusion \(\mathcal C_{\rm sa}\subsetneq\mathcal F_{\rm sa}\), choose a nonzero \(Y\in\mathcal F_{\rm sa}\) orthogonal to \(\mathcal C_{\rm sa}\) in the own trace pairing. Then \(\operatorname{tr}_{\mathcal F}Y=0\) since \(I\in\mathcal C\). For sufficiently small \(\epsilon>0\) the densities

\[
\rho_\pm=\frac{I}{\operatorname{tr}_{\mathcal F}I}\pm\epsilon Y
\]

are faithful. They agree on all of \(\mathcal C\) because its self-adjoint elements span it over \(\mathbb C\). Their expectations of \(Y\) differ by \(2\epsilon\operatorname{tr}_{\mathcal F}(Y^2)>0\). Theorem \hyperref[res-1.5]{1.5} gives the response criterion since the effects of \(\mathcal C\) span \(\mathcal C_{\rm sa}\) over \(\mathbb R\). \(\square\)

Closure under adjoints matters here. In the upper triangular example of §\hyperref[from-a-test-to-a-record]{1.1} the complete restriction gives both diagonal weights and \(\omega(E_{12})\). Since \(\omega(E_{21})=\overline{\omega(E_{12})}\), these data already determine the whole state even though the triangular algebra is proper.

Proper inclusion permits hidden control; it does not force the response to use it. A history-written state also need not be isolated from every possible twin. Classical states can be copied, and state space permits arbitrarily close states. Individual history and a positive isolation radius are distinct properties.

For self-adjoint scores \(X_j\in\mathcal F_{\mathrm{sa}}\), the reading algebra is \(\mathfrak R=\operatorname{alg}(I,\{X_j\})\), the least factoring algebra. Include the blank explicitly in the faithful tilted family \(\{\beta_{\mathcal F}\}\cup\{\sigma_j=e^{X_j}/Z_j\}\), where \(Z_j=\operatorname{tr}_{\mathcal F}e^{X_j}\) and \(n_{\mathcal F}=\operatorname{tr}_{\mathcal F}I\). Its finite relative-modular cocycles against the blank are

\[
\sigma_j^{it}\beta_{\mathcal F}^{-it}
=e^{it(X_j-\log Z_j+\log n_{\mathcal F})}.
\]

They lie in \(\mathfrak R\). Differentiating at \(t=0\) recovers each \(X_j\) modulo a scalar, so their generated unital algebra is exactly \(\mathfrak R\). This direct characterisation uses the included blank and does not create the response's scores.

The domain's interface calculus prices coarse access:

\[
c_{\mathcal F}(\sigma)-c_{\mathcal C}(\sigma)
=\delta_{\mathcal F}(\mathcal C;\sigma)+r_{\mathcal F|\mathcal C}(\sigma),\qquad
\delta_{\mathcal F}(\mathcal C;\sigma)
=D_{\mathcal F}(\sigma\Vert E_{\mathcal C}^{\mathcal F}\sigma)\ge0.
\]

The divergence measures archive information behind the interface. The cost difference includes the signed room discrepancy. Equal-room towers recover additive retention; general towers obey the corrected Bratteli chain rule (\textcolor{accent}{\mbox{\cite[Theorem 1.10]{bib-3}}} and~\textcolor{accent}{\mbox{\cite[Theorem 1.11]{bib-3}}}). Coarsening is non-strictly monotone in the appropriate same-trace account: already-rendered states give equality.

A census \(\operatorname{span}\{P_i\}\) differs from the pinching algebra \(\bigoplus_iP_i\mathcal A_SP_i\). The latter retains within-sector matrices; the former retains only sector values and fills each room uniformly. Their difference is the within-level information, distinct from coherence between sectors.

For a prescribed census density, the parent state of least cost is the lift in~\textcolor{accent}{\mbox{\cite[Theorem 1.10]{bib-3}}}. It fills each unobserved room uniformly. In a nested census the renderings compose and the divergences telescope when they use one parent trace (\cite[Proposition 1.12]{bib-3}). With a separate trace at each level the room terms in~\textcolor{accent}{\mbox{\cite[Theorem 1.11]{bib-3}}} must also be counted. What can a lower bound on cost tell us about the size of the parent?

\roomfor{62pt}

\leavevmode\phantomsection\label{res-2.5}\textcolor{accent}{\textbf{Proposition 2.5 (Support floor and finite descent).}} A density on \(M_D\) of rank at most \(d<D\) obeys

\[
c_D(\rho)\ge\log(D/d).
\]

Equality holds exactly for the uniform state on a rank-\(d\) support. A strictly descending chain of unital subalgebras inside a fixed finite algebra contains at most \(\dim_{\mathbb C}\mathcal A_S-1\) strict inclusions. Neither conclusion supplies an upper bound on the dimension or cost of an arbitrary extension compatible with a fixed child restriction.

\emph{Proof.} The support bound and its equality case follow from~\textcolor{accent}{\mbox{\cite[Theorem 1.3]{bib-3}}}, with ambient capacity \(D\). Every strict inclusion lowers complex vector-space dimension by at least one, and a unital subalgebra contains the one-dimensional scalar algebra. For the final assertion, append to any extension an unobserved pure factor of dimension \(k\). The old restriction is unchanged, while its full-matrix dimension is multiplied by \(k\) and its cost increases by \(\log k\). \(\square\)

The floor applies for as long as the support constraint holds. Converting it to a maintenance rate requires a process and a cost for the steps of that process. Observing the smaller algebra alone gives no upper budget for its surroundings.

\textbf{Privacy of a transaction.} An isometry preserves a distinction jointly, without placing it in either marginal. A controlled flip with a ready record sends \(|\pm\rangle|0\rangle\) to \((|00\rangle\pm|11\rangle)/\sqrt2\). Both marginals are \(I/2\), while the joint states remain orthogonal.

Proposition \hyperref[res-1.4]{1.4} gives the general copying calculation: retaining the whole encoded state preserves the distinction, while both source and record marginals can lose its phase. The same result covers a bystander correlated with the input. Its record-cost account and rank-one limitations are established in Proposition \hyperref[res-1.4]{1.4}.

Discarding differs: a swap can carry a discarded factor into an exterior partner. An arbitrary channel may instead place its distinction in correlations. Local loss alone does not specify an exported marginal record.

The common-ancilla no-cloning calculation~\textcolor{accent}{\mbox{\cite{bib-19}}} makes a complementary boundary exact. Suppose one unitary with the same ready ancillas maps every pure input \(|\psi\rangle\) in a family to two sharp copies. Purity of each output marginal forces the joint output to factor as \(|\psi\rangle|\psi\rangle|\eta_\psi\rangle\). For two inputs with overlap \(z\), unitarity gives \(z=z^2\langle\eta_\varphi|\eta_\psi\rangle\). Taking magnitudes yields \(|z|\le|z|^2\), hence \(|z|=0\) or \(1\). Distinct nonorthogonal pure contents cannot be copied by the same process.

For mixed states the corresponding criterion is broadcasting. A single CPTP map \(M_n\to M_n\otimes M_n\) reproduces every density in a given family in both output marginals precisely when those densities commute pairwise~\textcolor{accent}{\mbox{\cite{bib-4}}}. Barnum and colleagues prove the noncommuting-pair obstruction; it applies to every pair in the family. Conversely, simultaneous diagonalisation of a commuting family supplies one channel that copies the common eigenvalue label. Its marginals reproduce the input density but may be correlated; this is not independent cloning. A preserved noncommutative algebra, a classical label, and a jointly held correlation thus have different duplication properties.

\textbf{Overlapping records.} A direct imprint is a difference an interaction leaves readable at its interface. A constructed classical store adds a later operation reading a committed label and re-encoding it. The second has an additional custody step. If its coding response reads hidden retained information, it can depend on token history. Archive changes invisible to every tested response leave that response identity unchanged.

These mechanisms do not exhaust quantum memory. A swap transfers a coherent state into a memory factor without first turning it into a classical label. Preservation of coherence is tested by the storage channel's action on off-diagonal operators. This keeps the direct-imprint/constructed-store distinction without imposing a classical front end on every store.

Shared records are combined by their joint algebra. For cell-aligned classical records on sets \(A,B\), let \(O=A\cap B\) and use the local cost \(c_A=\log d_A-H_A\).

\roomfor{62pt}

\leavevmode\phantomsection\label{res-2.6}\textcolor{accent}{\textbf{Proposition 2.6 (Record covering).}}

\[
c_A+c_B-c_{A\cup B}
=c_O-I(A\setminus O:B\setminus O\mid O).
\]

\emph{Proof.} Apply~\textcolor{accent}{\mbox{\cite[Theorem 3.11]{bib-3}}} to the two overlapping records. Use \(d_Ad_B=d_{A\cup B}d_O\). The remaining entropy difference is \(H_A+H_B-H_O-H_{A\cup B}\), the displayed conditional mutual information. \(\square\)

Overlap and correlation therefore pull in opposite directions. A copied label can increase summed holdings without adding a source alternative. If the joint record is downstream of an actual source channel, data processing bounds its source information by that of the upstream input. It is not bounded by a single instantaneous pinching loss: a diagonal source can have zero such loss while transmitting a classical label.

\roomfor{100pt}
\subsection{2.3 The capacity and cost of a register}\label{the-capacity-and-cost-of-a-register}

Suppose a protocol writes \(m\) classical outcomes with alphabet sizes \(d_1,\ldots,d_m\). The record alphabet has size at most \(\prod_jd_j\), even with correlated outcomes.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-2.7}\textcolor{accent}{\textbf{Theorem 2.7 (Finite resolution ceiling).}} For a classical source variable \(X\) and record \(R\),

\[
I(X:R)\le H(R)\le\sum_{j=1}^m\log d_j.
\]

For a quantum factor \(Q\) of dimension \(d\) delivered to an existing receiver \(R_0\),

\[
I(X:R_0Q)-I(X:R_0)=I(X:Q\mid R_0)\le2\log d.
\]

\emph{Proof.} The first is the entropy bound on a finite alphabet. For the second write conditional mutual information as \(H(Q|R_0)-H(Q|XR_0)\). Each conditional entropy lies between \(-\log d\) and \(\log d\), by subadditivity and Araki--Lieb. \(\square\)

The increment form matters because the receiver can have prior information. Classical encoding into a \(d\)-level carrier without preshared entanglement has accessible information at most \(\log d\) by Holevo's theorem~\textcolor{accent}{\mbox{\cite[Theorem 5.49]{bib-11}}}; different resources require their own account. A per-tick rate requires a protocol specifying the uses per registered tick. Dimension alone supplies neither calibrated time nor geometric area.

If \(H(X)>H(R)\), lossless reconstruction from \(R\) is impossible. Two states agreeing on the interface are occluded for that reading; an enlarged interface may separate them. Occlusion is a restriction property, not deletion from the common stage.

Resetting also uses the same ledger. Fix a complete matrix-factor cut \(\mathcal A_S\otimes\mathcal A_Z\), with every additional factor acted on by the transaction included in \(Z\). Suppose a unitary on this product resets the entire source \(S\), whose initial entropy is \(H_{\mathrm{rec}}\), to a pure state. Then \(\Delta c_S=H_{\mathrm{rec}}\), and~\textcolor{accent}{\mbox{\cite[Theorem 1.23]{bib-3}}} gives

\[
\Delta H_Z-\Delta I(S:Z)=H_{\mathrm{rec}}.
\]

The pure final source is uncorrelated with its partner, by~\textcolor{accent}{\mbox{\cite[Lemma 1.4]{bib-3}}}, so \(\Delta I(S:Z)=-I_{\mathrm{initial}}(S:Z)\). For an initially uncorrelated source the partner entropy rises by exactly \(H_{\mathrm{rec}}\); initial correlations reduce that rise by their initial mutual information. Known or redundant bits need not each have entropy \(\log2\). For the initially independent thermal case and the extra step to heat, see Reeb and Wolf \cite[Lemma 2 and Theorem 3]{bib-20}. This entropy identity requires no temperature.

A sharp record at a coarse interface \(\mathcal I\subseteq\mathcal A_S\) need not make the complete source pure. Information can remain in its unresolved rooms. In that case \cite[Proposition 3.10]{bib-3} gives the full boundary account

\[
\Delta H_Z-\Delta I(S:Z)
=\Delta c_{\mathcal I}+\Delta\delta_S(\mathcal I)+\Delta r_{S|\mathcal I}.
\]

The source--partner mutual information here belongs to the complete cut. Resetting only the interface cannot justify dropping the retention and room changes.

\roomfor{100pt}
\subsection{2.4 State geometry and the cost of a change}\label{state-geometry-and-the-cost-of-a-change}

Theorem \hyperref[res-1.5]{1.5} applies~\textcolor{accent}{\mbox{\cite[Theorem 3.1]{bib-3}}} to obtain the unique least-cost attribution for a structured interface or a specified expectation fibre. On a faithful domain, independent constraints give smooth natural and expectation coordinates; on a support face the compressed constraints can become dependent. The actual state may differ from this attribution. Theorem \hyperref[res-1.14]{1.14} then compares its prediction geometry with the minimum BKM cost of a compatible state variation.

On a faithful density, the full BKM Hessian is

\[
g_{\mathrm{BKM},\rho}(X,X)
=\sum_{i,j}\frac{\log p_i-\log p_j}{p_i-p_j}|X_{ij}|^2,
\]

with coefficient \(1/p_i\) whenever \(p_i=p_j\). It is the full relative-entropy Hessian, twice the quadratic Taylor coefficient. The SLD metric uses \(2/(p_i+p_j)\). They agree on commuting tangents and at the blank; the logarithmic coefficient is strictly larger at unequal eigenvalues. With these normalisations the Bures squared line element is \(ds_{\mathrm{Bures}}^2=\tfrac14 ds_{\mathrm{SLD}}^2\).

For \(\rho=(I+r\,\mathbf n\cdot\boldsymbol\sigma)/2\), \(0\le r<1\),

\[
ds_{\mathrm{BKM}}^2=\frac{dr^2}{1-r^2}
+r\,\operatorname{atanh}(r)\,d\Omega^2,\qquad
ds_{\mathrm{SLD}}^2=\frac{dr^2}{1-r^2}+r^2d\Omega^2.
\]

Here \(d\Omega^2\) is the angular expression on the Bloch sphere. Setting \(u=\operatorname{atanh}r\) gives radial term \(\operatorname{sech}^2u\,du^2\). These are state-space rulers; a Bloch angle has not yet become a physical direction.

For the following dimension formula see Grabowski, Kuś and Marmo~\textcolor{accent}{\mbox{\cite[Theorem 3]{bib-21}}}.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-2.8}\textcolor{accent}{\textbf{Theorem 2.8 (Constant-rank dimension).}} For integers \(1\le r\le n\), rank-\(r\) states on \(M_n(\mathbb C)\) form a smooth real manifold of dimension

\[
D(n,r)=2r(n-r)+(r^2-1)=r(2n-r)-1.
\]

\emph{Proof.} Choose an \(r\)-dimensional support in the complex Grassmannian, of real dimension \(2r(n-r)\), then a positive trace-one Hermitian density on it, of dimension \(r^2-1\). \(\square\)

The faithful full-state dimensions are \(0,3,8,15,\ldots\); the pure qubit stratum has dimension two. An expectation family can have fewer coordinates: one nonconstant qubit expectation gives a one-dimensional family. Neither the full Bloch ball nor the full-state menu therefore determines physical spatial dimension.

A schedule can carry a route length. For a piecewise smooth faithful attribution path, define

\[
\mathcal L[\rho]=\int
\sqrt{g_{\mathrm{BKM},\rho(s)}(\dot\rho(s),\dot\rho(s))}\,ds.
\]

It is additive under concatenation and invariant under increasing reparameterisation. Repeated traversal can give arbitrarily large length while endpoints stay in a bounded state space. The endpoint Bures angle \(\arccos\sqrt{F(\rho_0,\rho_1)}\), in contrast, is at most \(\pi/2\). A route and an endpoint answer different questions.

For discrete readings, \(\sum_jD(\rho_{j+1}\Vert\rho_j)\) is another nonnegative accumulated displacement, with a dependence on the chosen grain. It is infinite if any step places positive mass outside its preceding density's support, by~\textcolor{accent}{\mbox{\cite[Theorem 3.5]{bib-3}}}. It is not automatically a metric: relative entropy is asymmetric, and subdivision changes the sum. On a piecewise smooth faithful path the slope-work integral differs again, since \(\int\operatorname{tr}(\dot\rho\log\rho)\,ds=\Delta c\), vanishing on closed cost cycles.

For this protocol the rank fixes the dimension of the state manifold. The effects determine which of those directions are visible, and the chosen sequence of readings determines the accumulated displacement. A joint test can reveal a direction missed by every local reading.

\roomfor{100pt}
\subsection{2.5 Hidden correlations and wider access}\label{hidden-correlations-and-wider-access}

Theorem \hyperref[res-1.10]{1.10} assigns each specified Hermitian target its exact compatible interval and optimal worst-case prediction error; Theorem \hyperref[res-1.11]{1.11} bounds the error of least-cost attribution by residual cost and controls approximate records. Their test space contains only effects realised by the protocol. Knowing separate local readings does not make their products available without a joint test. For fixed instrument menus, Theorem \hyperref[res-3.1]{3.1} identifies the branch-effect space needed for all finite history laws; closing only the unread response can miss their temporal correlations.

For a complete record of both one-body marginals, the least-cost representative is their product. The residual cost is their mutual information. The near-purity certificate of Theorem \hyperref[res-1.11]{1.11} can then bound an omitted joint reading, while a pure marginal rules out correlation with its complement. The following examples show what remains unresolved when that certificate is not small.

Consider two binary sites with Pauli tests \(X,Y,Z\). The states

\[
\Omega_c=\tfrac14(I+cZ\otimes Z),\qquad -1\le c\le1,
\]

share every one-body reading, but have \(\langle Z\otimes Z\rangle=c\). The one-body marginals are both \(I/2\). Even the faithful states at \(c=0\) and \(c=1/2\) agree locally. A joint test separates them.

Even all proper-subsystem readings can leave a global target unresolved. For \(N\ge2\), the states

\[
|\Gamma_\pm\rangle=(|0^N\rangle\pm|1^N\rangle)/\sqrt2
\]

have identical reductions on every proper subsystem: tracing out any site kills their off-diagonal matrix units. Yet their \(X^{\otimes N}\) expectations are \(+1\) and \(-1\). The optimum global-target error from the union of those subsystem records is therefore one. The incoherent equal mixture of the two strings shares the same proper reductions and has global entropy \(\log2\), while the two pure states have entropy zero. The records determine some correlations and omit others; counting every recorded local distinction is insufficient to reconstruct the global census.

The least-cost lift in §\hyperref[hidden-distinctions-and-shared-records]{2.2} represents a fibre. It need not be the actual state. Enlarging access from \(\mathcal I\) to \(\mathcal J\) refines the fibres because restriction to \(\mathcal I\) recovers the old report. Each new fibre lies inside an old one. Theorem \hyperref[res-1.2]{1.2} gives agreement on all tests of an identified common algebra whenever the restrictions agree. A common unit factor also cancels from ratios with nonzero denominator.

To compare observers, identify the settings, effects and conditions of the readings. Agreement of exact probabilities leaves room for differences in finite samples. For a finite transcript apply the recovery test to the possibilities consistent with that transcript.

For example, in the pure two-cell family

\[
|\Psi_p\rangle=\sqrt p\,|00\rangle+\sqrt{1-p}\,|11\rangle,
\qquad 0<p<1,
\]

the first-cell reading of \(|0\rangle\langle0|\) gives \(p\). The second cell's nonzero spectrum is also determined. Changing the relative phase of the two terms leaves both local densities unchanged. A local observer identifies the former parameter and fails to identify the latter. The example uses the specified family. A single noisy estimate of the first reading would leave a range of values for \(p\).

For a fixed supported pair comparison, write \(M_{S|U}\) for the round trip through the receiver \(U\), \(\eta\) for its correlation measure and \(\mathcal F_{S|U}\) for the space fixed by the round trip. In the common KMS inner product of Volume III, the order in~\textcolor{accent}{\mbox{\cite[Theorem 1.20]{bib-3}}} gives, for \(\mathcal A_U\subseteq\mathcal A_{U'}\subseteq\mathcal A_S'\),

\[
0\le M_{S|U}\le M_{S|U'},
\qquad \eta(S:U)\le\eta(S:U').
\]

Hence \(\mathcal F_{S|U}\subseteq\mathcal F_{S|U'}\). Indeed, if \(M_{S|U}A=A\), then \(0\le I-M_{S|U'}\le I-M_{S|U}\) gives \(\langle A,(I-M_{S|U'})A\rangle=0\). Taking the positive square root gives \(M_{S|U'}A=A\). Enlarging the receiver preserves every question already transferred faithfully.

\clearpage

\roomfor{146pt}
\section{3. From one outcome to a complete law}\label{from-one-outcome-to-a-complete-law}

Agreement at one step need not survive a continuation. For a fixed menu the entire family of future questions can be generated by a finite recursion. We then compare candidate procedures on histories they can actually reach.

\roomfor{100pt}
\subsection{3.1 Closing the effects of a fixed instrument menu}\label{closing-the-effects-of-a-fixed-instrument-menu}

\textbf{From one test to all continuations.} A later reader can first choose an instrument, inspect its outcome and then choose again. To know which questions the present state must answer, work backwards from the final effect along each possible branch. Each step is linear as long as the instrument on that branch is fixed.

A record may suffice for each immediate reading and still miss a correlation between successive readings. The relevant objects are therefore the effects of whole histories, including the changes made by their recorded branches. For a fixed finite menu of instruments, all these effects occupy one finite-dimensional space. That space can be constructed without selecting which instrument will next be used.

Wang, Liu and Ying give the length bounds \(n^2-1\) for one quantum Mealy machine and \(n_1^2+n_2^2-1\) for two \cite[Theorems 3.1 and 3.3]{bib-5}. Count each unitary input or scheduled measurement as one instrument. For a single instrument the word laws are those of a hidden quantum Markov model~\textcolor{accent}{\mbox{\cite[§4.2]{bib-22}}}. With identity output, Grigoletto and Ticozzi's observable space~\textcolor{accent}{\mbox{\cite[Eq. (5)]{bib-23}}} is exactly the span of its word effects. The same dimension argument gives finite witnesses for weighted automata~\textcolor{accent}{\mbox{\cite[Theorem 2.3]{bib-24}}}.

In Theorem \hyperref[res-3.1]{3.1} each adaptive leaf is a word in fixed completely positive branches on finite direct sums. We use this closure argument for reconstruction (Theorem \hyperref[res-1.5]{1.5}), supported fibres (Theorem \hyperref[res-1.9]{1.9}) and precision bounds. It gives no finite closure for state-recomputed procedures.

\textbf{The common linear construction.} For endomorphisms \(U_i\) of a finite-dimensional vector space and a subspace \(L\), write

\[
G_0=L,\qquad G_{n+1}=G_n+\sum_i U_iG_n,\qquad
G(U,L)=\bigcup_n G_n .
\]

Prepending one letter shows inductively that \(G_n\) spans all word images of \(L\) through length \(n\). Thus \(G(U,L)\) is the least invariant subspace containing \(L\). The first equality stops the recurrence, and each prior inclusion costs one dimension or more. The depth bound is \(\dim V-\dim L\) in an ambient space \(V\).

There are two uses of the same construction. For linear state steps \(S_i\) on \(V\) and requested linear tests spanning \(L\subseteq V^*\), form \(F=G(S^*,L)\). For an observation \(O\) and step labels \(a(i)\), put

\[
N_0=\operatorname{span}\{x-y:O(x)=O(y)\}
       +\sum_{a(i)=a(j)}\operatorname{im}(S_i-S_j),\qquad N=G(S,N_0).
\]

With all states and words allowed, common prediction under reported letters holds exactly when

\[
N_0\subseteq F^\perp\quad\Longleftrightarrow\quad
N\subseteq F^\perp\quad\Longleftrightarrow\quad L\subseteq N^\perp .
\]

Indeed the two sets of generators express the two tests for renewal after pairing with every suffix. Pullback invariance of \(F\) gives forward invariance of its annihilator. Conversely, forward invariance of \(N\) propagates annihilation by \(L\) through all pullbacks. Thus \(V/N\) discards precisely the differences every compatible linear description must discard. For the specified task, \(V/F^\perp\) is the smallest linear description by dimension, since a predictive linear statistic can identify only states agreeing on \(F\). A failing suffix has length at most \(\dim V-\dim L\).

For a restricted launch set take its reachable linear span as state space, the actual equal-report launch pairs in the first term and the images on the reachable span in the second. Necessity there follows by prefixing the alternative steps with the same reachable word and extending by linearity. Sufficiency follows by changing one letter at a time. The depth bound concerns the suffix after a discrepancy. A prefix may be needed to reach it.

Let \(V_{\mathrm r}\) be the reachable span. The minimum dimension can be determined without choosing state coordinates. Form a table with columns indexed by reachable preparations \(S_u x\) and rows indexed by future probes \((w,\ell)\). Its entry is \(\ell(S_wS_u x)\). Its rank is \(\dim F\) with the rows restricted to \(V_{\mathrm{r}}\), because the columns span \(V_{\mathrm{r}}\). Every linear realization factors the table through its state space. This is a bound on linear coordinates. Whole roles, alphabet size and physically accessible observables are different resources.

Let \(\mathcal A=\bigoplus_cM_{d_c}(\mathbb C)\), with its own trace, and let \(d_{\rm sa}=\sum_cd_c^2\). Fix finitely many actions \(a\), each with a finite instrument \(\{\mathcal J_{a,x}\}_x\). The branch maps are completely positive and trace nonincreasing, and their sum preserves trace. Their observable adjoints \(T_{a,x}\) satisfy

\[
T_{a,x}(I)\le I,\qquad \sum_xT_{a,x}(I)=I.
\]

The maps include their specified preparations and registers and remain fixed across the input states and uses being compared. Iteration is a condition of this construction, not a conclusion that unlimited ready resources are available. Write \(b=(a,x)\). For a chronological history \(h=b_1\cdots b_n\), its effect is

\[
E_h=T_{b_1}\cdots T_{b_n}(I),\qquad E_\varnothing=I.
\]

A finite adaptive protocol chooses its next action from earlier recorded outcomes. Each complete branch still has this form. Its leaf effects sum to identity by successive summation over the last outcomes. No probability distribution over the choice of protocol is needed.

\Needspace{8\baselineskip}

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.1}\textcolor{accent}{\textbf{Theorem 3.1 (Finite branch-effect closure).}} Define real spaces

\[
V_0=\mathbb R I,\qquad
V_{k+1}=V_k+\sum_bT_b(V_k).
\]

Then \(V_k\) is the span of all history effects of length at most \(k\). For some \(k_*\le d_{\rm sa}-1\),

\[
V_{k_*}=V_{k_*+1}=V_\infty
=\operatorname{span}_{\mathbb R}\{E_h:h\text{ finite}\}.
\]

This is the least real self-adjoint space containing \(I\) and invariant under every branch map. Two initial states give the same laws for every finite adaptive protocol from the menu exactly when their difference annihilates \(V_\infty\). A finite collection of protocols of depth at most \(d_{\rm sa}-1\) supplies a spanning set, so its least-cost representative from Theorem \hyperref[res-1.5]{1.5} predicts all these history laws.

There is also a finite comparison between two fixed menus with matched action and outcome labels. On their Hermitian direct sum, form the same closure from \((I_A,I_B)\) using

\[
S_b(X,Y)=(T_b^AX,T_b^BY).
\]

The resulting space \(U_\infty\) stabilises at depth at most \(d_{{\rm sa},A}+d_{{\rm sa},B}-1\). For specified initial densities \(\rho,\sigma\), the processes agree on every matched finite adaptive protocol exactly when

\[
\operatorname{tr}(\rho X)=\operatorname{tr}(\sigma Y)
\quad\text{for every }(X,Y)\text{ in a basis of }U_\infty.
\]

On a common algebra, agreement for every common initial state is equivalent to \(X=Y\) throughout \(U_\infty\).

\emph{Proof.} Take the branch adjoints for \(U_i\) in the construction above, and \(L=\mathbb R I\). Its word images are precisely the history effects because prepending a branch acts on the left. The least-space assertion and depth bound follow immediately.

The probability of a branch is its effect's trace pairing. Equal laws thus give equality on the span, while equality there gives all branch and postprocessed probabilities. Choose a basis from \(I\) and at most \(\dim V_\infty-1\) word effects of the stated depth. The complete protocols containing those branches have no effects outside \(V_\infty\), and supply the same span. Theorem \hyperref[res-1.5]{1.5} therefore gives the asserted reconstruction without a new optimisation argument.

Apply the same induction and dimension argument to the paired maps. The resulting span consists of the paired effects \((E_h^A,E_h^B)\). The displayed functional is their probability difference, so vanishing on a basis is equivalent to equality on every history. Equality for every common input state is equivalent to equality of the paired Hermitian effects, because states separate Hermitian elements. \(\square\)

The depth bound is attained on the classical algebra \(\mathbb C^D\). Let an instrument report 1 at state zero and 0 otherwise, then move \(j>0\) to \(j-1\) while fixing zero. Its branch adjoints are \(T_1f(j)=\mathbf1_{j=0}f(0)\) and \(T_0f(j)=\mathbf1_{j>0}f(j-1)\). If \(e_j\) are the coordinate indicators, then \(V_k=\operatorname{span}\{I,e_0,\ldots,e_{k-1}\}\) up to \(k=D-1\): \(T_1(I)=e_0\) and \(T_0(e_j)=e_{j+1}\) generate exactly one new direction at each stage. Thus stabilisation can require the full \(D-1\) depth even without a noncommutative algebra.

The closure is an operator system after complexification; it need not be an algebra. If specified terminal tests span an initial real operator system \(W_0\), use \(V_0=W_0\) instead. The same proof gives closure of all history/terminal-test effects, with at most \(d_{\rm sa}-\dim W_0\) strict increases. Closing under products would introduce further tests that need not have been performed.

The state and process criteria remain distinct. Knowing a sufficient initial restriction predicts every specified protocol; it does not make different protocols agree. To compare alternative policies, their feed-forward and action choices must be included in the candidate processes. Comparison under one common action sequence alone does not identify an unknown schedule.

For a particular earlier-record fibre, the test can be weaker than global operator equality. Use \(q_y,\sigma_y,V_y\) from Theorem \hyperref[res-1.9]{1.9}. For two candidate menus on the same algebra, every future history law is determined by that earlier record, independently of compatible state and candidate, precisely when every \((A,B)\) in a basis of \(U_\infty\) satisfies

\[
q_yAq_y,q_yBq_y\in V_y,
\qquad \operatorname{tr}(\sigma_yA)=\operatorname{tr}(\sigma_yB).
\]

Indeed, Theorem \hyperref[res-1.9]{1.9} makes the compression conditions exactly constancy on the fibre and the trace condition exactly agreement of the two constants. These are linear conditions, so testing a basis tests the whole paired span. For example, projective \(Z\)-measurement and \(Z\)-measurement followed by reset to \(|0\rangle\) both record zeros forever from \(|0\rangle\). From \(|1\rangle\), their two-step records are respectively \texttt{11} and \texttt{10}. Agreement on one supported state is not agreement on every input.

The need for branch closure already appears on one qubit. Let \(H=(X+Z)/\sqrt2\), \(0<\eta<1\), \(c=\sqrt{1-\eta^2}\), and take Kraus operators

\[
K_0=H\sqrt{(I+\eta Z)/2},\qquad
K_1=HZ\sqrt{(I-\eta Z)/2}.
\]

Their adjoint products sum to identity. Writing \(T_x(A)=K_x^*AK_x\), direct multiplication gives

\[
\begin{array}{lll}
T_0(I)=(I+\eta Z)/2,&T_0(X)=(Z+\eta I)/2,&T_0(Z)=cX/2,\\
T_1(I)=(I-\eta Z)/2,&T_1(X)=(Z-\eta I)/2,&T_1(Z)=-cX/2.
\end{array}
\]

Thus the unread map preserves the span of \(I,Z\), but the branch closure is \(\operatorname{span}\{I,X,Z\}\). The states \(\rho_\pm=(I\pm aX)/2\), \(0<a<1\), have uniform one-time outcome marginals at every use; both unread states become \(I/2\) after the first use. Nevertheless,

\[
E_{00}=\tfrac14(I+\eta Z+\eta cX),\qquad
p_{00}(\rho_\pm)=\tfrac14(1\pm a\eta c).
\]

Their two-step correlations therefore differ. With \(\eta=3/5\) and \(a=1/2\), the four weights are \((.31,.19,.19,.31)\) and \((.19,.31,.31,.19)\). Differences confined to \(Y\), by contrast, remain invisible to every finite history because the displayed three-dimensional span is invariant. Its generated algebra is the full qubit algebra, without making \(Y\) an actual test. At \(\eta=0\) the branch closure is scalar; at \(\eta=1\) it has only the \(I,Z\) directions.

\bookfigure{%
\node[lead] at (12,63) {Start};
\node[lead] at (44,63) {First bit};
\node[lead] at (88,63) {History};
\node[lead,text=accent] at (116,63) {$\rho_+$};
\node[lead,text=brick] at (144,63) {$\rho_-$};
\draw[gridline] (2,58)--(157,58);
\foreach \y in {6,45}{\fill[light,rounded corners=1mm] (77,\y) rectangle (156,\y+10);}
\draw[wire,->] (15,30.5)--(39,43.5);
\draw[wire,->] (15,30.5)--(39,17.5);
\node[disc,minimum size=7mm] at (12,30.5) {$\rho$};
\foreach \y/\bit in {43.5/0,17.5/1}{
  \node[disc,minimum size=8mm] at (44,\y) {$\bit$};
  \draw[wire,->] (48,\y)--(78,\y+6.5);
  \draw[wire,->] (48,\y)--(78,\y-6.5);
}
\node[note] at (26,41) {$1/2$};
\node[note] at (26,20) {$1/2$};
\foreach \y/\bits/\p/\q in {50/00/0.31/0.19,37/01/0.19/0.31,24/10/0.19/0.31,11/11/0.31/0.19}{
  \node at (88,\y) {$\bits$};
  \node[text=accent] at (116,\y) {$\p$};
  \node[text=brick] at (144,\y) {$\q$};
}
}{\emph{\phantomsection\label{fig-IV.2}Figure IV.2. Follow a path from left to right. Each terminal entry is a joint probability. Both single-register laws are uniform, yet the bits agree with probability \(0.62\) on \(\rho_+\) and \(0.38\) on \(\rho_-\).}}

Even identical one-step POVMs and unread channels do not identify the process. Give two candidates a common projective \(Z\)-reading action. Let another action have branches \(I/\sqrt2,X/\sqrt2\) in the first candidate, with the two outcome labels reversed in the second. Both one-step effects are \(I/2\), and both unread channels are \((\rho+X\rho X)/2\). From \(|0\rangle\), applying that action and then reading \(Z\) gives equal recorded bits in the first process and opposite bits in the second. Each allowed pair has weight \(1/2\). The joint laws have total variation one although their one-register marginals agree. The labels and reader are fixed in the comparison.

Exact closure also requires a precision account. Choose spanning effects \(B_i\) so that \(I,B_1,\ldots,B_s\) are independent. If two compatible states differ on these effects by at most \(\epsilon_i\), then an expansion \(E_h=a_0I+\sum_i a_iB_i\) gives

\[
|p_h(\rho)-p_h(\sigma)|\le\sum_i|a_i|\epsilon_i.
\]

An approximate expansion \(B=a_0I+\sum_i a_iB_i\) gives instead

\[
|p_h(\rho)-p_h(\sigma)|
\le2\|E_h-B\|_\infty+\sum_i|a_i|\epsilon_i.
\]

Both follow by the trace pairing, \(\operatorname{tr}(\rho-\sigma)=0\) and \(\|\rho-\sigma\|_1\le2\); they are the actual-effect form of Theorem \hyperref[res-1.11]{1.11}. Summing the first bound over the leaves of a complete protocol and dividing by two bounds its total-variation error. In the qubit example,

\[
X=\frac{4E_{00}-2E_0}{\eta\sqrt{1-\eta^2}},
\]

so recovery becomes ill-conditioned near either endpoint, where the exact span loses dimension. The finite depth bound does not bound the samples needed to estimate its spanning probabilities.

Conditioning on a rare recorded prefix can further amplify error. If two prefix probabilities are at least \(r>0\), their difference is at most \(\epsilon_H\), and their joint prefix/continuation probabilities differ by at most \(\epsilon_F\), subtraction of the conditional ratios gives an error at most \((\epsilon_F+\epsilon_H)/r\). A branch of zero probability has no normalised conditional state at that input; its effect need not vanish. A finite transcript is not itself an exact vector of protocol probabilities; any statistical error guarantee still needs the correlation or conditional-forecast control of the represented repeated process.

Finally, this finite linear construction applies to fixed instruments. Recomputing each native slope from each unknown current state generally makes the pulled-back test depend on that state. The appropriate equivalence then concerns functions on the full configuration space, whose dimension need not be finite; the present stabilisation bound does not transfer. Nor can a finite past certify that the supplied candidate menus exhaust all admissible continuations. Where the finite comparison does identify a common law, it identifies that law under the stated conditions, without selecting a particular act or an individual positive-weight outcome.

\roomfor{100pt}
\subsection{3.2 When do two procedures give the same histories?}\label{when-do-two-procedures-give-the-same-histories}

A single next expectation, the law of one outcome, the joint law of several records, and one realised outcome are different objects. We address the complete finite record law. Equality of its single-time marginals is insufficient.

Fix a finite horizon \(N\) and finite labelled outcome sets \(Z_1,\ldots ,Z_N\). Let \(C\) be a nonempty family of complete candidate realisations consistent with the stated initial data. A candidate includes its preparation, all represented controllers and auxiliaries, the acts actually used in that candidate, its instruments and ready states, and any shared parameters or constraints across branches. Each complete candidate \(c\) gives a normalised law \(P_c\) on \(Z_1\times \ldots \times Z_N\).

A history law must correspond to one consistent record procedure within the candidate. Retained commuting record registers give such a law when later acts preserve their recorded labels; an actual instrument history gives one when its outcomes are recorded. Final joint probabilities then have the stated prefixes as their marginals. If later coherent acts erase or rewrite earlier labels, a final register reading need not represent the previous record history. In that case include preserved copies or formulate the target as the actual final-register law; do not silently combine incompatible equal-time readings into one persistent history.

An ordinary fixed instrument tree gives

\[
P_c(z_1,\ldots,z_N)
=\operatorname{tr}\!\left[
\mathcal J^{c,z_{<N}}_{z_N}\cdots
\mathcal J^c_{z_1}(\rho_c)\right],
\]

where the completely positive branch maps for each node sum to a trace-preserving map. This formula includes native unitary stages after the slopes relevant to their actual preparations have been evaluated. A state-recomputed procedure may instead require computing the whole joint realisation first. Its law need not depend linearly on the input, and must then be obtained from that complete calculation rather than from a single input-independent pulled-back effect.

A normalised instrument branch is the state of a selected outcome subensemble. It is the input to a subsequent native act only when the specified procedure actually uses that preparation. If a record remains represented in a coherent or unread joint state, the next native slope must instead be computed from that represented joint state. Merely conditioning a probability calculation does not replace the state on which the native action is evaluated. The whole-law formulation below covers either procedure, because it starts from complete realisations rather than imposing a branch-state update that the experiment did not perform.

For a prefix \(h\) of length at most \(N\), write

\[
P_c(h)=\sum_{w\text{ extending }h}P_c(w),\qquad
C_h=\{c\in C:P_c(h)>0\}.
\]

For \(c\in C_h\) and \(|h|<N\), define the next conditional law

\[
p_c(z\mid h)=P_c(hz)/P_c(h).
\]

The candidate index is retained when passing to a prefix. A shared hidden parameter is not resampled independently on each branch.

The available datum may be an exact prediction vector \(y\) as in Theorem \hyperref[res-1.5]{1.5}, or an actually observed finite history. These are not interchangeable. In the first case \(C=C(y)\) contains every complete realisation meeting those exact constraints. In the second case observing \(h_0\) removes candidates assigning it weight zero, and the remaining predictions are the conditional laws \(P_c(\cdot \mid h_0)\). This does not assign posterior weights to candidates; no prior over candidate realisations has been assumed. An empty compatible family diagnoses inconsistent constraints and does not give a vacuous uniqueness result.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.2}\textcolor{accent}{\textbf{Theorem 3.2 (Finite record-law closure).}} For the nonempty family \(C\) above, the following are equivalent:

\begin{enumerate}
\tightlist
\item
  Every candidate gives the same complete \(N\)-record law.
\item
  At every proper prefix \(h\) for which \(C_h\) is nonempty, all candidates in \(C_h\) give the same next conditional vector \(p_c(\cdot \mid h)\).
\end{enumerate}

When these conditions hold, every prefix has one common weight \(w(h)\). A prefix of positive common weight is possible under every candidate; a prefix of zero common weight is impossible under all of them. The common law is obtained recursively from

\[
w(\varnothing)=1,\qquad
w(hz)=w(h)\,p(z\mid h)
\]

on positive-weight prefixes. The same equivalence applies to future records after an observed prefix, using the nonempty family \(C_{h_0}\) and its normalised residual laws.

If closure first fails at depth \(k\), there are two candidates \(c,d\) and a prefix \(h\) of length \(k\) with common weight \(w(h)>0\) such that

\[
\operatorname{TV}(P_c,P_d)
\ge w(h)\operatorname{TV}
       \bigl(p_c(\cdot\mid h),p_d(\cdot\mid h)\bigr)>0.
\]

Here \(\operatorname{TV}(P,Q)=\tfrac12\sum|P-Q|\) on a finite alphabet. This is an explicit lower certificate for disagreement of the complete record laws.

\emph{Proof.} Equality of the complete laws gives equality of all prefix laws by summation. Every positive common prefix can therefore be divided out, proving the conditional equality.

Conversely, begin at the empty prefix, whose weight is one for every candidate. Suppose all length-\(k\) prefixes have common weights. If \(w(h)>0\), then \(C_h=C\), and the assumed conditional vector is common. Multiplication gives a common weight to each child. If \(w(h)=0\), every candidate gives zero to every child, regardless of any formal conditional value assigned there. Induction proves equality of all length-\(N\) word probabilities. This also proves the statements about zero and positive prefixes. Applying the same argument to the normalised residual laws proves the conditional version.

At the first failing depth, the induction already gives a common length-\(k\) prefix law. The total variation of the length-\(k+1\) marginals is

\[
\frac12\sum_{h',z}
 w(h')|p_c(z\mid h')-p_d(z\mid h')|.
\]

Its contribution from the displayed \(h\) is the claimed positive lower bound. Marginalisation cannot increase total variation, so the full laws have at least that separation. \(\square\)

This theorem does not require a Markov assumption, independence of successive records, faithfulness of the candidate density, or linearity of a state-recomputed native prescription. Its hypotheses concern the complete realisations actually being compared. It provides conditional predictive closure, not an assertion that any one realisation occurs.

\textbf{An unobserved part of a whole history.} The construction in Proposition \hyperref[res-2.5]{2.5} works even if we know the complete law of a finite protocol. Append a factor in state \(\tau\) and extend every branch map by the identity on it. For every outcome history \(h\) the backward effect becomes \(F_h\otimes I\). Consequently

\[
\operatorname{tr}[(\rho\otimes\tau)(F_h\otimes I)]=\operatorname{tr}(\rho F_h).
\]

A pure spectator of dimension \(k\) adds \(\log k\) to the parent cost without changing any of these probabilities. The argument depends on the operations leaving the spectator alone. An additional coupling would change the protocol.

\textbf{A sufficient summary.} A sufficient structural certificate can avoid checking every tree separately. Let \(x\) denote the complete current configuration used by a given class of procedures, let \(a\in A(x)\) be a permitted choice, and let \(p(z\mid x,a)\) and \(F(x,a,z)\) describe its outcome probabilities and its actual successor configuration for positive-weight outcomes. Consider a proposed summary \(y=\pi (x)\).

Let \(\bar p(\cdot\mid y)\) be a normalised probability vector on the common outcome alphabet for each attainable \(y\). Suppose that for every admissible \(x,a\),

\[
\begin{aligned}
p(z\mid x,a)&=\bar p(z\mid\pi(x)) &&\text{for every label }z,\\
\pi(F(x,a,z))&=\bar F(\pi(x),z) &&\text{when }p(z\mid x,a)>0.
\end{aligned}
\]

The first equality fixes the entire outcome law, including its zeros. The second fixes the next summary on each possible branch. Induction and Theorem \hyperref[res-3.2]{3.2} give the same law at every finite horizon for all procedures starting from a common summary. This certificate leaves the scheduler unspecified. Distinct successor summaries can also have identical future laws, so a coarser summary may suffice.

For an unread coherent procedure, \(x\) must retain the whole represented joint state and the prefix being queried. The successor computation evolves that global state while extending the queried prefix; it does not replace the state by a normalised selected branch. An ordinary selective instrument procedure may instead use its actual post-selection state. The same formal recursion can describe both only after this choice of configuration and update has been made explicit.

The important new proof obligation beyond one-step identification is closure of the retained data under continuation. Theorem \hyperref[res-1.9]{1.9} alone says that a specified later effect is identified by the present record. It does not say that all subsequent states remain in a class on which the next effect is identified.

\textbf{Equal marginals, different histories.} Let \(Z_1\) be a fair binary record. Candidate \(c=0\) has \(Z_2=Z_1\); candidate \(c=1\) has \(Z_2=1-Z_1\). Both records individually are fair under both candidates. Their joint laws are

\[
P_0(00)=P_0(11)=\tfrac12,
\qquad
P_1(01)=P_1(10)=\tfrac12.
\]

The complete laws have disjoint support and total variation one. Their first-step laws agree; the positive first-record prefixes have different conditional successors. These laws have finite diagonal joint-state and record realisations, so the failure is already present in the commutative part of the calculus. No native-law identification is needed for this counterexample.

\roomfor{100pt}
\subsection{3.3 Candidate classes and conditional predictions}\label{candidate-classes-and-conditional-predictions}

For a bounded payoff on a finite record word, the exact feasible range is the infimum and supremum over \emph{complete} compatible realisations. Its midpoint is a scalar minimax estimate, not a prior or an occurrence rule.

A recursive maximisation that separately chooses the best continuation after each outcome is justified by a property of the candidate class: those branch choices can be pasted together into an admissible complete realisation. Precisely: after any permitted root choice, every finite collection of feasible residual realisations on its positive-weight branches must be jointly realisable with that root. This is a property of the comparison class, often called rectangularity; it is not supplied by the existence of individual branches.

Under that property, the upper recursion is the supremum over root choices of the weighted sum of the branch suprema. For any complete realisation the weighted sum is bounded above by that expression. Conversely, at each of the finitely many positive branches choose a continuation within \(\eta\) of its supremum; pasting gives a complete realisation within \(\eta\) of the weighted sum. Taking root choices approaching the outer supremum proves equality without requiring attainment. Induction proves the finite-horizon recursion. Infima are analogous. Without such a justification, the same recursion still gives outer bounds but need not give the exact feasible extrema; a particular payoff may attain the outer bound accidentally.

The copy/reverse example proves the distinction. Both complete candidates make the second record fair, so the exact supremum of \(\Pr(Z_2=0)\) is \(1/2\). Branchwise maximisation chooses the copy candidate after \(Z_1=0\) and the reverse candidate after \(Z_1=1\), falsely reporting value one. That hybrid is absent from the candidate class: its one shared controller choice has been changed according to the branch. Convex mixtures of the two original candidates still give value \(1/2\), so probabilistic mixing does not justify the pasted result either. Retaining the shared controller variable in the candidate description prevents the error.

All range claims are monotone under enlargement of the compatible family: enlarging it can only lower an infimum, raise a supremum, or destroy uniqueness. A numerical survey of a finite subfamily therefore supplies counterexamples and lower bounds on ambiguity. It does not certify completeness of all native choices. A proof must justify that every permitted state, family, extent, auxiliary and controller realisation relevant to the target is covered, or explicitly retain the restricted scope.

\textbf{Uniform recovery.} With observed effects \(E_j\) and \(0\le A\le H\le I\), ask whether the report determines \(\rho(A)/\rho(H)\) wherever \(\rho(H)>0\). On one fibre, compress to its support join \(P\). If \(PHP=0\) the event is absent. Otherwise a common value \(\alpha\) exists precisely when \(P(A-\alpha H)P\) is in the span of \(P,PE_jP\) and evaluates to zero on the report \cite[Proposition 6.27(c)]{bib-2}.

On \textbf{all} fibres with \(H\ne0\), the criterion is \(A=cH\) or \(A,H\in\operatorname{span}_{\mathbb R}\{I,E_j\}\) \cite[Proposition 6.27(d)]{bib-2}. In the constant case equality on faithful states already gives \(A=cH\), since faithful densities span the Hermitian space. Indeed, adding a sufficiently large multiple of \(I\) to a Hermitian matrix makes it positive definite, and both positive terms can be normalised. For example, on three points the ratio \(p_1/(p_1+p_2)\) is zero wherever defined on the fibre \(p_1=0\). Knowing \(p_1\) alone does not recover it on every fibre.

Now allow the implementation to change. Can the success probability change while every conditional answer stays the same?

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.3}\textcolor{accent}{\textbf{Proposition 3.3 (Changing the success rate).}} For fixed positive pairs \(0\le A_i\le H_i\), \(H_i\ne0\), the ratios agree on every input with both denominators positive iff both are the same constant or \((A_2,H_2)=\lambda(A_1,H_1)\) for some \(\lambda>0\).

\emph{Proof.} Write \(a_i,h_i\) for the four linear functionals on the real Hermitian space. After rescaling faithful states, \(a_1h_2=a_2h_1\) on an open cone, hence everywhere as a polynomial identity. If \(a_1\) is proportional to \(h_1\), the common constant follows. Otherwise on the hyperplane \(\ker h_1\), \(a_1\) is nonzero on a dense subset, forcing \(h_2\) to vanish there. Thus \(h_2=\lambda h_1\) with positive factor. Cancel \(h_1\) to conclude. The converse follows by division. \(\square\)

The success rates themselves remain observable. To compare complete histories, keep the unnormalised branch weights and apply Theorem \hyperref[res-3.2]{3.2}.

When the denominator \(H\) is common, the sharp comparison of two numerators is

\[
\sup_{\rho(H)>0}\frac{|\rho(A_1-A_2)|}{\rho(H)}
=\|H^{-1/2}(A_1-A_2)H^{-1/2}\|_\infty .
\]

Normalise \(H^{1/2}\rho H^{1/2}\) on the support of \(H\). The inverse transformation attains every density there \cite[Proposition 6.28]{bib-2}. Different denominators bounded below by \(d>0\) give the weaker bound \((|n-n'|+|h-h'|)/d\) for probabilities \(n/h,n'/h'\) by subtraction.

\roomfor{100pt}
\subsection{3.4 Error bounds for record laws and native acts}\label{error-bounds-for-record-laws-and-native-acts}

A prediction tree is a specified collection of probability vectors \(q(\cdot \mid h)\) at every proper prefix. It defines a law \(Q\); this is a comparison or estimator, not an occurrence prescription. On prefixes of zero \(P_c\) weight, extend \(p_c\) arbitrarily when a formula requires a complete tree. Those choices do not change \(P_c\).

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.4}\textcolor{accent}{\textbf{Theorem 3.4 (Accumulation of record-law error).}} Put

\[
\delta_c(h)=\operatorname{TV}
   \bigl(p_c(\cdot\mid h),q(\cdot\mid h)\bigr)
\]

at positive \(P_c\) prefixes. Then

\[
\operatorname{TV}(P_c,Q)
\le\sum_{k=0}^{N-1}
   \sum_{|h|=k}P_c(h)\,\delta_c(h).
\tag{3.1}\label{eq-3.1}
\]

Let \(\delta_k\in[0,1]\) for every \(k=0,\ldots,N-1\). If \(\delta_c(h)\le\delta_k\) at every length-\(k\) prefix that can have positive weight under both laws, then the sharper uniform estimate is

\[
\operatorname{TV}(P_c,Q)
\le 1-\prod_{k=0}^{N-1}(1-\delta_k)
\le\sum_{k=0}^{N-1}\delta_k.
\tag{3.2}\label{eq-3.2}
\]

Bound \hyperref[eq-3.1]{(3.1)} remains valid when the reference tree assigns zero mass to some candidate prefix, provided its node probabilities are defined there. The product bound only needs the discrepancy bound while the two coupled histories still agree. Both bounds hold uniformly over candidates when their respective hypotheses do.

If \(P_c(h_0)>0\) and \(Q(h_0)>0\), then

\[
\operatorname{TV}\bigl(P_c(\cdot\mid h_0),Q(\cdot\mid h_0)\bigr)
\le\min\!\left\{1,
 \frac{\operatorname{TV}(P_c,Q)}
      {\max\{P_c(h_0),Q(h_0)\}}\right\}.
\tag{3.3}\label{eq-3.3}
\]

In particular, a common positive lower bound \(\alpha\) on the prefix probabilities gives conditional error at most \(\operatorname{TV}(P_c,Q)/\alpha\), clipped at one. No normalised prediction is attributed to a zero-probability branch.

\emph{Proof.} For \(0\le j\le N\), form the hybrid law using the candidate kernels for the first \(j\) positions and the reference kernels thereafter. The endpoints are \(Q\) and \(P_c\). In the difference between consecutive hybrids, sum over a common length-\(j\) prefix. The candidate prefix weight is \(P_c(h)\); the next signed vector is \(p_c(\cdot \mid h)-q(\cdot \mid h)\). The common reference suffix is a stochastic continuation and hence contracts its total-variation norm. Summing the resulting bounds and using the triangle inequality proves \hyperref[eq-3.1]{(3.1)}.

For \hyperref[eq-3.2]{(3.2)}, couple the two outcome laws maximally at each node while their histories agree. If \(a_k\) is the probability that their length-\(k\) histories agree, then \(a_0=1\) and \(a_{k+1}\ge(1-\delta_k)a_k\), including when \(a_k=0\). Since every \(1-\delta_k\) is nonnegative, the probability of agreement through \(N\) records is at least the displayed product. Total variation is no larger than the probability of disagreement in any coupling. The final inequality follows by induction using \(0\le\delta_k\le1\).

For \hyperref[eq-3.3]{(3.3)}, let \(A,B\) be the restrictions of the full laws to words beginning with \(h_0\), with masses \(p,q\). Collapsing the complement to one symbol contracts total variation, so

\[
\tfrac12\bigl(\|A-B\|_1+|p-q|\bigr)
\le\operatorname{TV}(P_c,Q).
\]

For positive \(p,q\), write \(A/p-B/q=(A-B)/p+(q-p)B/(pq)\) and apply the triangle inequality. This bounds the conditional total variation by \(\operatorname{TV}(P_c,Q)/p\). Reversing the roles gives the bound with denominator \(q\); take the smaller of the two bounds. \(\square\)

The product bound is sharp: let \(P\) put all mass on the all-zero word and let \(Q\) produce independent binary values with probability \(\delta _k\) of one at step \(k\). At every common prefix (an all-zero prefix), the conditional discrepancy is \(\delta _k\). The full total variation is exactly \(1-\prod(1-\delta_k)\).

The conditioning factor is sharp too. Take

\[
P(00)=Q(00)=1-\alpha,\qquad
P(10)=\alpha,\quad Q(11)=\alpha.
\]

The full discrepancy is \(\alpha\), but conditional on the first record being one the future laws are disjoint. Consequently a small unconditional error does not certify a rare branch. Bounds for one effect or one next marginal likewise do not substitute for bounds on the complete conditional probability vector.

A common subsequent readout also preserves these guarantees. If \(T(r|w)\) is one fixed stochastic map, including any rejection or no-detection symbol, then

\[
\begin{aligned}
\operatorname{TV}(TP,TQ)
&=\tfrac12\sum_r\left|\sum_w T(r\mid w)(P(w)-Q(w))\right|\\
&\le\tfrac12\sum_w|P(w)-Q(w)|\sum_rT(r\mid w)
=\operatorname{TV}(P,Q).
\end{aligned}
\]

Thus whole-law equality survives a common receiver selection or coarse reading. Conditioning on an accepted subset is a further normalisation and requires the positive-mass control in \hyperref[eq-3.3]{(3.3)}.

No averaging over candidate realisations is used in either theorem. Choosing a minimax prediction tree is permissible as an estimation task but does not make that tree the actual process. In more than two outcomes, a total-variation minimax centre also need not have radius half the candidate-law diameter.

\textbf{Stability on a common support.} The preceding bounds isolate the required local discrepancies. The following estimate controls one contribution: uncertainty in the state when the family and extent agree. It does not control selection of different families from the same state.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.5}\textcolor{accent}{\textbf{Theorem 3.5 (Supported native stability).}} Let \(\rho ,\sigma\) be densities on the same full matrix stage and let \(S\) be one fixed family. Suppose their own restrictions \(\rho_S ,\sigma_S\) have the same support \(p\) and satisfy

\[
\rho_S\ge\varepsilon p,\qquad \sigma_S\ge\varepsilon p,
\qquad\varepsilon>0.
\]

Use the exact zero extension of each own logarithm and define

\[
\Phi_{S,t}(\rho)=e^{itK_S(\rho)}\rho e^{-itK_S(\rho)}.
\]

With \(d(\rho,\sigma)=\tfrac12\|\rho-\sigma\|_1\),

\[
\begin{aligned}
d\bigl(\Phi_{S,t}(\rho),\Phi_{S,t}(\sigma)\bigr)
&\le \min\!\left\{1,d(\rho,\sigma)
 +\frac{|t|}{\varepsilon}\|\rho_S-\sigma_S\|_{\rm op}\right\}\\
&\le \min\!\left\{1,
  \left(1+\frac{|t|}{\varepsilon}\right)d(\rho,\sigma)\right\}.
\end{aligned}
\tag{3.4}\label{eq-3.4}
\]

Any one common subsequent instrument's outcome laws differ by at most the same trace-distance bound. If its branch map \(J_z\) has positive probabilities \(a,b\) on the two post-act states, the normalised branch states satisfy

\[
d\!\left(\frac{J_z(\rho')}{a},
          \frac{J_z(\sigma')}{b}\right)
\le\min\!\left\{1,
 \frac{d(\rho',\sigma')}{\max\{a,b\}}\right\}.
\tag{3.5}\label{eq-3.5}
\]

Here \(\rho '=\Phi _{S,t}(\rho )\) and \(\sigma '=\Phi _{S,t}(\sigma )\). The branch-state estimate applies to a later act only when those normalised branches are its actual stated preparations.

\emph{Proof.} The restriction map to the family's own density is the trace dual of its unital inclusion. It is completely positive and trace preserving for the respective traces. Equivalently, the variational characterisation of the trace norm gives

\[
\|\rho_S-\sigma_S\|_{1,S}
=\sup_{A=A^*,\ \|A\|\le1}
 \left|\operatorname{tr}_S[(\rho_S-\sigma_S)A]\right|
\le\|\rho-\sigma\|_1.
\]

The difference of the own densities has own trace zero. Its largest positive eigenvalue and the absolute value of its smallest negative eigenvalue are each no greater than the total positive eigenvalue mass, which is half its trace norm. Hence \(\|\rho_S-\sigma_S\|_{\rm op}\le d(\rho,\sigma)\).

On the common support, the resolvent formula gives

\[
\log \rho_S-\log \sigma_S
=\int_0^\infty
\bigl[(\sigma_S+s p)^{-1}-(\rho_S+s p)^{-1}\bigr]\,ds.
\]

The inverse here is in \(p\mathcal A_Sp\). The resolvent identity bounds the integrand norm by \(\|\rho_S-\sigma_S\|_{\rm op}/(\varepsilon+s)^2\). Integration gives

\[
\|K_S(\rho)-K_S(\sigma)\|_{\rm op}
\le\varepsilon^{-1}\|\rho_S-\sigma_S\|_{\rm op}.
\]

The exact extensions agree as zero off \(p\), so the same bound holds on the ambient representation. Duhamel's formula for the two unitary exponentials gives

\[
\|e^{itK_S(\rho)}-e^{itK_S(\sigma)}\|_{\rm op}
\le |t|\,\|K_S(\rho)-K_S(\sigma)\|_{\rm op}.
\]

Insert and subtract \(e^{itK_S(\rho )}\sigma e^{-itK_S(\rho )}\). Unitary invariance bounds the first trace-distance term by \(d(\rho ,\sigma )\); the two remaining products bound the second by the unitary operator-norm difference. This proves \hyperref[eq-3.4]{(3.4)}, with the universal trace-distance ceiling one.

The classical-output channel of the common instrument is CPTP, so outcome total variation contracts. For \hyperref[eq-3.5]{(3.5)}, append a one-dimensional failure flag to the trace-nonincreasing map \(J_z\). This gives the CPTP map

\[
X\longmapsto J_z(X)\oplus
\operatorname{tr}[(I-J_z^*(I))X]|\perp\rangle\langle\perp|.
\]

Its trace-norm contraction gives

\[
\tfrac12\bigl(\|J_z(\rho')-J_z(\sigma')\|_1+|a-b|\bigr)
\le d(\rho',\sigma').
\]

The normalisation argument in Theorem \hyperref[res-3.4]{3.4} now applies to these positive matrices and gives both denominator bounds, hence their maximum. \(\square\)

For a fixed native word with common families/extents and with the stated own-support/eigenvalue conditions at every pair of intermediate states, iteration yields

\[
d(\rho_N,\sigma_N)
\le\min\!\left\{1,
 d(\rho_0,\sigma_0)
 \prod_{j=1}^N\left(1+\frac{|t_j|}{\varepsilon_j}\right)\right\}.
\]

Common unread CPTP stages between native acts only contract the distance. For actual selective stages, use \hyperref[eq-3.5]{(3.5)} on matched positive branches, and use Theorem \hyperref[res-3.4]{3.4} to accumulate outcome-law error. If one branch has zero probability in one realisation, no normalised state is created there; its probability mismatch is already part of the record-law discrepancy.

The support and positive-floor hypotheses are local hypotheses of this estimate, not assumptions on every admissible input. When the floor is unknown or supports differ, the displayed bound is unavailable. This does not assert discontinuity of the native state map. Likewise the theorem recomputes each native slope at its own input; replacing both slopes by one frozen matrix generally computes a different comparison. Different selected families remain uncontrolled by a small state error: the same state can give different readings under two families, as the qubit example following~\textcolor{accent}{\mbox{\cite[Theorem 6.1]{bib-3}}} demonstrates.

The three results address separate dependencies. The finite-law criterion identifies the continuation questions that must agree; the error budget controls departures from that agreement; supported native stability supplies one local estimate when the family and extent agree. None selects a process from a family whose predictions differ.

Even when every candidate gives one common probability law, several outcomes may retain positive probability. Identifying the law therefore does not determine which outcome occurs. An already specified future joint record can establish a conditional prediction, but cannot by itself derive the procedure that produced that joint record.

\roomfor{100pt}
\subsection{3.5 Relabelling a procedure and distinguishing its outputs}\label{relabelling-a-procedure-and-distinguishing-its-outputs}

Microscopically different procedures can give one complete record law. A sufficient certificate transports the whole preparation and procedure. Include every relevant ready resource, controller and memory in a finite represented stage \(\mathcal M\). Its counterpart is \(\mathcal M'=V\mathcal M V^*\) for a unitary \(V\). Normalise the complete densities \(\rho_j,\rho'_j\) and evaluate the labelled effects using the respective own traces. The ambient trace counts representation multiplicities.

Each step is a native act or a specified complete unread CPTP recording or control map. A native implementation of such a map may be expanded into its constituent acts. Evaluate all slopes at the unconditioned densities.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.6}\textcolor{accent}{\textbf{Proposition 3.6 (Covariance of complete native record laws).}} Suppose \(V\) transports the two procedures as follows.

\begin{enumerate}
\tightlist
\item
  \(\rho'_0=V\rho_0V^*\), including all ready resources and correlations. The specified cuts, controllers and labelled registers are transported to their matches.
\item
  At every native stage, \(S'_j=VS_jV^*\) and \(t'_j=t_j\). For state-dependent prescriptions these equalities hold at corresponding complete configurations.
\item
  At every recording/control stage, \(\mathcal R'_j\circ\operatorname{Ad}_V=\operatorname{Ad}_V\circ\mathcal R_j\) on the relevant input domain.
\end{enumerate}

Then \(\rho'_j=V\rho_jV^*\) at every stage. If the labelled joint record effects satisfy \(E'_w=VE_wV^*\), then

\[
\operatorname{tr}_{\mathcal M'}(\rho'_N E'_w)=\operatorname{tr}_{\mathcal M}(\rho_N E_w)
\quad\text{for every word }w.
\]

For a common preparation and detector these hypotheses require \(V\rho_0V^*=\rho_0\) and \(VE_wV^*=E_w\) for every \(w\). The equality covers the complete history law when the labelled records are preserved. Otherwise it covers the specified final register.

\emph{Proof.} Conjugation takes minimal projections to minimal projections, preserving the own traces of the stages and their families. For \(A\in\mathcal A_S\), the trace pairing gives

\[
\operatorname{tr}_{VSV^*}\!\left[
(V\rho V^*)_{VSV^*}\,VAV^*\right]
=\operatorname{tr}_{\mathcal M'}\!\left[(V\rho V^*)VAV^*\right]
=\operatorname{tr}_{\mathcal M}(\rho A)
=\operatorname{tr}_S(\rho_S A).
\]

Uniqueness of restriction therefore gives

\[
(V\rho V^*)_{VSV^*}=V\rho_SV^*,\qquad
K_{VSV^*}(V\rho V^*)=VK_S(\rho)V^*.
\]

Conjugation transports the support, the logarithm there and its zero extension on the kernel. Exponentiation proves

\[
\Phi_{VSV^*,t}(V\rho V^*)
=V\Phi_{S,t}(\rho)V^*.
\]

Each slope is evaluated at its actual input. Combining this identity with the recording and control conditions proves the density relation by induction. Trace invariance gives the final probabilities and marginalisation recovers the preserved records. \(\square\)

Ready preparations are part of this certificate. If \(\mathcal E_\tau(X)=X\otimes\tau\), then

\[
\operatorname{Ad}_{V\otimes W}\circ\mathcal E_\tau
=\mathcal E_{W\tau W^*}\circ\operatorname{Ad}_V.
\]

For this certificate a common ready state must be invariant under its resource relabelling. Transporting a constituent cut preserves its own capacities and complete cost account; it does not remove its receiving resources.

The comparison may use a different witness \(V_j\) at each stage. Require its stage data and labelled effects to satisfy the same transport conditions, start with \(\rho'_0=V_1\rho_0V_1^*\), and require, after each stage \(j<N\),

\[
W_j\rho_jW_j^*=\rho_j,
\qquad W_j=V_{j+1}^*V_j.
\]

The stage proof gives \(\rho'_j=V_j\rho_jV_j^*\); the displayed stabiliser condition makes this also \(V_{j+1}\rho_jV_{j+1}^*\), so induction continues. The final witness transports the final joint effects. Changing a comparison witness is not an additional act on the state. In particular, a retained source--record relation can permit a new phase convention between stages while every labelled record effect stays fixed.

Detector invariance alone is insufficient even with an invariant preparation. On a qubit let \(V=Z\), \(\rho_0=Q=|0\rangle\langle0|\), \(g_\pm=(Z\pm X)/\sqrt2\), and \(t_*=\pi/\log(3+2\sqrt2)\). Compare native words \((g_+,g_+)\) and \((g_-,g_+)\), each act having extent \(t_*\) and its slope recomputed. Volume III~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-3}}} implements each displayed involution up to phase. The first outputs are \(|+\rangle\) and \(|-\rangle\), both with \(Q\)-weight \(1/2\); the second outputs have \(Q\)-weights one and zero. Although \(V\) fixes the initial density and detector and exchanges the first families, it does not transport the whole word: the second \(g_+\) would also have to become \(g_-\).

For a fixed selective instrument tree, the analogous sufficient condition is a branch intertwiner \(\mathcal J'_{h,z}\circ\operatorname{Ad}_{V_h}=\operatorname{Ad}_{V_{hz}}\circ\mathcal J_{h,z}\). It transports unnormalised branch states and hence their traces. Theorem \hyperref[res-3.1]{3.1} supplies the general finite linear comparison in that case. An unread native procedure cannot instead recompute its slopes from normalised selected branches unless those are its actual specified preparations.

When a symmetry group supplies the witnesses, one orbit of complete procedures has one labelled law. For candidates in distinct orbits, equality needs a separate argument. A symmetry fixing the detector algebra as a set may permute its labels. Pointwise preservation of the effects guarantees equality in fixed coordinates for every terminal state and is necessary for that universal guarantee by separation. For a particular state, invariance of its probability vector under the permutation suffices. For instance, \(X\) exchanges the two \(Z\) outcomes on a qubit and leaves their weights \((1/2,1/2)\) unchanged at \(I/2\).

Receiver histories likewise need not determine a transport route. Take source, buffer and receiver of the same finite dimension, with fixed identifications of their matrix factors, and start with \(\rho_S\otimes\beta_B\otimes\beta_R\). One protocol exchanges \(S,R\) at its final step. Another exchanges \(S,B\) earlier and \(B,R\) at that same final step. In both, the receiver is untouched until its state is replaced by the identified copy of \(\rho_S\). Every receiver-only instrument history agrees, including interventions before the final exchange: those act identically on \(R\) and their residual state is moved out at the exchange. The source and buffer histories differ and can be distinguished by additional tests. These are explicit finite unitary transactions, not selected propagation laws. Inferring a distance or lookback time from receiver data still needs a derived spatial interpretation, transport rule and clock comparison.

\textbf{A finite decision.} The response limit and a finite estimator's output are different objects. Insufficient data may prevent discrimination without making either actual state blank.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.7}\textcolor{accent}{\textbf{Proposition 3.7 (Finite decision limit).}} Let a finite observation have outcome laws \(P_0,P_1\) under two states. For any possibly randomised binary decision rule, its two error probabilities satisfy

\[
\alpha+\beta\ge1-\operatorname{TV}(P_0,P_1).
\]

For \(n\) independent repetitions, the right side can be bounded below by \(1-n\operatorname{TV}(P_0,P_1)\). For a fixed finite measurement on a state space with nonblank alternatives, no fixed finite sample size perfectly separates the blank from all sufficiently nearby states.

\emph{Proof.} Write \(h(x)\in[0,1]\) for the probability of choosing alternative 1. Then \(\alpha+\beta=P_0h+P_1(1-h)=1-(P_1-P_0)h\), and the last difference is at most total variation. The telescoping identity for \(P_1^{\otimes n}-P_0^{\otimes n}\), followed by the triangle inequality for its \(\ell^1\)-norm, gives the product bound. Finite measurement probabilities depend continuously and linearly on the state; alternatives approaching the blank have total variation tending to zero. \(\square\)

A fixed estimator cannot increase the total variation of complete record laws (Theorem \hyperref[res-3.4]{3.4}). Include rejection and non-detection among the outcomes. Restricting the sample to accepted records then requires the acceptance probabilities in \hyperref[eq-3.3]{(3.3)}. A sample budget is an additional constraint. If each observation costs at least \(p(r)\), acquiring \(m\) of them within budget \(B\) requires \(mp(r)\le B\).

\textbf{Selection in a finite sample.} On \(n\) independent binary trials select a fitted Bernoulli model over the blank when the gain \(n[\log 2-H_{\rm bin}(k/n)]\) exceeds a penalty \(L>0\), where \(k\) counts successes. At success probability \(p\), a set \(K\) of selected counts has probability \(\sum_{k\in K}\binom nk p^k(1-p)^{n-k}\).

At \(n=2\) and \(0<L<2\log 2\), only \(k=0,2\) qualify. Detection has probability \(p^2+(1-p)^2\). For \(p>1/2\) the wrong sign has probability \((1-p)^2\). Every selected estimate lies \(1/2\) from the blank, even when \(p\) is arbitrarily close to \(1/2\).

\clearpage

\roomfor{146pt}
\addtocontents{toc}{\protect\newpage\protect\section*{Contents continued}}
\section{4. Writing and transferring an unknown record}\label{writing-and-transferring-an-unknown-record}

The preceding calculation assumed branch maps. Can a register initially independent of the input acquire the required record? A restriction on an uninterrupted finite flow explains why the writing protocol has to specify how it ends.

Conservation is a statement about subsequent action on an observable. It does not show that the carrier first acquired an informative record. In a fixed finite flow this distinction has an exact analytic form.

The obstruction to gaining information while preserving every input is the exact case of the information--disturbance tradeoff~\textcolor{accent}{\mbox{\cite[Theorem 3]{bib-25}}}. If the source channel is the identity, its complementary channel is constant. We ask whether waiting for a fixed joint flow to settle can produce an exactly constant, informative record over an open interval.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.1}\textcolor{accent}{\textbf{Proposition 4.1 (Writing and an exact plateau).}} Let a common CPTP preparation \(\mathcal A:M_d\to M_d\otimes M_m\) preserve the source marginal for every pure input. Let \(T_t=e^{tL}\) be one fixed finite CPTP joint flow and \(R=I_d\otimes R_0\) a fixed record-carrier effect. If, for each input in a comparison class, \(\operatorname{Tr}[RT_t\mathcal A(\sigma)]\) is constant on a positive open interval after a finite writing extent, then those constant values are input independent.

\emph{Proof.} The source marginal of \(\mathcal A\) is the identity channel, since pure projectors span the matrix algebra. Its normalised Choi state has a pure source/reference marginal; the pure-marginal clause of~\textcolor{accent}{\mbox{\cite[Lemma 1.4]{bib-3}}} makes it a product with one fixed density \(\eta\) on the remaining factor. Hence \(\mathcal A(\sigma)=\sigma\otimes\eta\). Each record probability is an entire matrix-exponential function of \(t\). Constancy on an open interval implies constancy at zero, where the record-carrier effect has the common probability \(\operatorname{Tr}(R_0\eta)\). \(\square\)

Here \(R\) is an effect on the ready carrier, or any fixed effect whose initial law is input independent. The proof also includes any finite controller in the parent. It leaves possible changed interactions, event-conditioned continuation, noisy writing and approximate holding. The obstruction is specifically to informative writing followed by exact holding on the same initially fresh carrier under uninterrupted continuation of one fixed finite generator.

\roomfor{100pt}
\subsection{4.1 Native writing of a binary record}\label{native-writing-of-a-binary-record}

\textbf{From prediction to a register.} A decoder answers a question about the input. To give that answer to a second system, we must exhibit a joint act, check what survives on the source and pay for the ready register. We start with one bit.

The copying isometry of Proposition \hyperref[res-1.4]{1.4} can be realised by current-state native acts, with its disturbance and receiving resource retained. The construction also works when the recorded system is correlated with a bystander.

\Needspace{8\baselineskip}

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.2}\textcolor{accent}{\textbf{Proposition 4.2 (Native binary recording).}} Let \(E\) be a projection on a finite full matrix system \(S\), let \(\sigma\) be a density on \(A=S\otimes C\), and let a binary memory \(R\) start independently in \(|0\rangle\). The bystander \(C\) may be correlated with \(S\). Put \(\widetilde E=E\otimes I_C\), \(Q_0=I_A-\widetilde E\), \(p=\operatorname{tr}(\sigma\widetilde E)\), and define

\[
J_1=Q_0\otimes I_R+
\widetilde E\otimes\frac{Z_R+X_R}{\sqrt2},\qquad
J_2=Q_0\otimes I_R+
\widetilde E\otimes\frac{X_R-Z_R}{\sqrt2}.
\]

Both operators are self-adjoint involutions acting trivially on \(C\); when \(E\ne0\), they are distinctions. For \(p>0\), set

\[
\mu=1-p+\frac p{\sqrt2},\qquad
\tau(p)=\frac{\pi}{\log[(1+\mu)/(1-\mu)]}.
\]

Apply the native act of \(J_1\) for extent \(\tau(p)\), then recompute the own slope of \(J_2\) at that output and apply it for the same extent. The resulting density is \(V\sigma V^*\), where

\[
Vv=Q_0v\otimes|0\rangle+\widetilde Ev\otimes|1\rangle.
\]

For \(p=0\), the empty word gives this same output. These conclusions include \(p=1\) and \(E=0,I_S\).

The fixed abelian memory boundary \(\operatorname{alg}(I_R,Z_R)\) records probabilities \((1-p,p)\). Write

\[
\overline\sigma=Q_0\sigma Q_0+\widetilde E\sigma\widetilde E,
\qquad d=H(\overline\sigma)-H(\sigma)
=D(\sigma\Vert\overline\sigma).
\]

Its complete \(A:R\) account is

\[
\Delta c_A=-d,\qquad \Delta c_R=-H_{\mathrm{bin}}(p),\qquad
I(A:R)_{\rm out}=d+H_{\mathrm{bin}}(p).
\]

Thus \(\Delta c_A+\Delta c_R+\Delta I(A:R)=0\). For pure \(\sigma\), the output correlation is \(2H_{\mathrm{bin}}(p)\); for \([\sigma,\widetilde E]=0\), it is \(H_{\mathrm{bin}}(p)\).

\emph{Proof.} The controlled Pauli combinations square to the identity. The initial expectation of \(J_1\) is \(\mu\). For \(p>0\), \(1/\sqrt2\le\mu<1\), so~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-3}}} gives an own slope \(aI+bJ_1\), with \(2b=\log[(1+\mu)/(1-\mu)]\). At the displayed extent its unitary is a scalar multiple of \(J_1\). In that output, the expectation of \(J_2\) is again \(\mu\): the \(Q_0\) branch retains \(|0\rangle\), while the \(\widetilde E\) branch has \(|+\rangle\), whose expectation of \((X_R-Z_R)/\sqrt2\) is \(1/\sqrt2\). Cross terms vanish because \(Q_0\widetilde E=0\). This computation is linear in the full \(\sigma\), so correlations with \(C\) do not change it. The recomputed second act is therefore a scalar multiple of \(J_2\).

Their product is

\[
W=J_2J_1=Q_0\otimes I_R+\widetilde E\otimes X_RZ_R,
\]

and \(W(v\otimes|0\rangle)=Vv\). If \(p=0\),~\textcolor{accent}{\mbox{\cite[Lemma 1.4]{bib-3}}} gives \(\sigma=Q_0\sigma Q_0\), for which the empty word suffices. The case \(p=1\) has \(\mu=1/\sqrt2\) and needs no exception.

Proposition \hyperref[res-1.4]{1.4} gives the unread output \(\overline\sigma\) and the memory distribution. Volume III~\textcolor{accent}{\mbox{\cite[Theorem 1.10]{bib-3}}} applied to the pinching expectation gives the displayed relative-entropy identity. Since \(V\) is an isometry, \(H(V\sigma V^*)=H(\sigma)\);~\textcolor{accent}{\mbox{\cite[Theorem 1.23]{bib-3}}} then gives the cost and correlation account. For pure input the two orthogonal branches have weights \(1-p,p\); for commuting input the pinching leaves \(\sigma\) unchanged. \(\square\)

The output channel \(\sigma\mapsto V\sigma V^*\) is the same for every ready-memory input, although its compiled extents depend on \(p\). This is pointwise native realisability, not an input-independent native schedule available to a reader who does not know that probability. The unitary \(W\) also differs from controlled-NOT away from the ready-\(|0\rangle\) domain: \(X_RZ_R|1\rangle=-|0\rangle\). A one-act attempt using the controlled-NOT distinction fails at \(p=1\), where its own expectation is zero and its native act is stationary.

The preparation \(|0\rangle\) has cost \(\log2\); it is not the own blank \(I_R/2\). With that blank memory the same \(W\) leaves the receiving marginal blank for every source. The implemented recording is repeatable under another copy of the same projection into a fresh ready memory, but it generally disturbs noncommuting source readings. Protection of the stored bit, replenishment of ready memories and execution of this protocol remain separate questions. No irreversible outcome or unrepresented receiving resource is assumed.

\roomfor{100pt}
\subsection{4.2 Uniform native recording with a ready flag}\label{uniform-native-recording-with-a-ready-flag}

The dependence on the event probability in Proposition \hyperref[res-4.2]{4.2} belongs to that particular implementation. One additional pure flag permits a fixed native procedure for every unknown source input. The receiving resources and the ordered acts remain explicit.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.3}\textcolor{accent}{\textbf{Proposition 4.3 (Uniform native transfer and recording).}} Let \(U,V:\mathcal H\to\mathcal K\) be isometries between nonzero finite-dimensional spaces, with \(U^*V=0\). On the full matrix stage \(\mathcal K\), put

\[
P=UU^*,\qquad Q=VV^*,\qquad C=I-P-Q,
\qquad Z=P-Q,\qquad X=VU^*+UV^*,
\]

\[
G_1=C+\frac{Z+X}{\sqrt2},\qquad
G_2=C+\frac{X-Z}{\sqrt2},\qquad
\tau=\frac{\pi}{\log(3+2\sqrt2)}.
\]

The two \(G_j\) are distinctions. For every density \(\rho\) on \(\mathcal H\), the native act of \(\operatorname{alg}(I,G_1)\) for extent \(\tau\), followed by that of \(\operatorname{alg}(I,G_2)\) for the same extent with its slope recomputed, sends

\[
U\rho U^*\longmapsto V\rho V^*.
\]

The distinctions, order and extents are independent of \(\rho\). Tensoring all displayed operators by the identity gives the same assertion for every input correlated with a bystander.

In particular, for a projection \(E\) on \(S\), a record memory \(R\) and a flag \(F\) independently ready in \(|0_R0_F\rangle\), set

\[
U\psi=\psi\otimes|0_R0_F\rangle,
\qquad
V\psi=\big((I-E)\psi\otimes|0_R\rangle
+E\psi\otimes|1_R\rangle\big)\otimes|1_F\rangle.
\]

The fixed two-act word realises binary recording for every unknown source density, including the certain-record cases \(p=0,1\) and the projections \(E=0,I\). The final flag is pure and independent of the source, record and any bystander.

\emph{Proof.} Orthogonality of the ranges gives mutually orthogonal projections \(P,Q,C\), together with

\[
X^2=Z^2=P+Q,\qquad XZ+ZX=0,
\qquad CX=CZ=0.
\]

Thus \(G_1,G_2\) are self-adjoint and square to the identity. Put \(A=(U+V)/\sqrt2\). Direct multiplication gives

\[
U^*G_1U=I/\sqrt2,\qquad
G_1U=A,\qquad G_2A=V,
\qquad A^*G_2A=I/\sqrt2.
\]

For every initial density \(U\rho U^*\), the first expectation is therefore \(1/\sqrt2\). Its family's own weights are the fixed positive numbers

\[
w_\pm=\frac{1\pm1/\sqrt2}{2}.
\]

By~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-3}}} the native slope is \(aI+bG_1\), where \(2b=\log(w_+/w_-)=\log(3+2\sqrt2)\). At extent \(\tau\), its exponential is a scalar phase times \(G_1\), so the intermediate density is \(A\rho A^*\). The last displayed compression makes the recomputed second expectation again \(1/\sqrt2\). Its own weights and extent are the same, and its native unitary is a phase times \(G_2\). The output is consequently \(V\rho V^*\). These compression identities remain identities after tensoring a bystander, so the argument includes every correlated mixed input.

For the binary construction, \(U\) and \(V\) are isometries because \(E\) and \(I-E\) are orthogonal projections. Their ranges are orthogonal because their flag values differ. The general result applies, and the displayed form of \(V\) proves the final flag assertion. No event probability enters the construction of either distinction or extent. \(\square\)

After discarding the final independent flag, the output is exactly Proposition \hyperref[res-4.2]{4.2}'s copying isometry. Its record probabilities, unread source pinching and disturbance account therefore remain unchanged. In Proposition \hyperref[res-4.2]{4.2}'s notation, the complete endpoint balance is

\[
\Delta c_A=-d,\qquad \Delta c_R=-H_{\mathrm{bin}}(p),\qquad
\Delta c_F=0,\qquad I(A:R)_{\rm out}=d+H_{\mathrm{bin}}(p).
\]

The additional flag correlations vanish at both endpoints. Both ready bits initially have cost \(\log2\); the flag retains that cost at the end. Its intermediate correlations remain part of the full stage account. A pure flag is an additional represented resource, not a blank memory or a free source of records.

The flag can be reused in a specified sequence. For a known orientation \(f\in\{0,1\}\), use \(|f\rangle\) in the input isometry and \(|1-f\rangle\) in the output. The same proof gives fixed distinctions for that orientation and the same extent. The final flag is again pure and independent, so successive operations can alternate its orientation while adding fresh ready record memories. Previously written memories may remain correlated with the source as bystanders. This alternation is determined by the completed acts, not by an unknown measurement outcome; it does not reset or erase an unknown record.

Thus a binary recording channel has a native implementation independent of the unknown source probability on the stated ready-resource domain. The result does not select the projection, its calibration, the ready resources, execution of the act sequence, or a particular recorded outcome. Fixed-procedure implementation and actual-process selection remain different questions.

\roomfor{100pt}
\subsection{4.3 The shortest one-act copy and a reusable work cell}\label{the-shortest-one-act-copy-and-a-reusable-work-cell}

Ferraro, Galbiati and Paris copy the statistics of a qubit observable to both outputs~\textcolor{accent}{\mbox{\cite{bib-26}}}. Alvarez-Rodriguez and coauthors give a higher-dimensional construction~\textcolor{accent}{\mbox{\cite[Theorem 1]{bib-27}}}. We ask only that the pointer reproduce the two probabilities. The restriction lies in the dynamics. One involution and one extent must work for every preparation even though the slope is recomputed. Proposition \hyperref[res-4.5]{4.5} minimises extent within that class.

Let \(Q=Q^*=Q^{-1}\) be a nontrivial distinction on a finite full matrix source. The detector is a qubit prepared in \(P=|+\rangle_X\langle+|_X\) with labelled pointer \(Z\). An exact copy reproduces both probabilities of \(Q\) on that pointer for every source density \(\rho\). For a Hermitian involution \(A\) on source and detector write \(b(\rho)=\operatorname{Tr}[A(\rho\otimes P)]\).

First assume \(b(\rho)=c\in(0,1)\) for every \(\rho\). The sign convention \(c>0\) removes the redundancy \(A\mapsto-A\) of the binary family. The selected stopping condition is its first native reflection endpoint, at

\[
\tau_c=\frac\pi{\log[(1+c)/(1-c)]}.
\]

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.4}\textcolor{accent}{\textbf{Theorem 4.4 (Uniform native reflection writer).}} In the detector's \(X\) basis, every such involution has the form

\[
A=\begin{pmatrix}cI&rV\\rV^*&-cI\end{pmatrix},
\qquad r=\sqrt{1-c^2},\quad V^*V=VV^*=I.
\]

Its ready-input endpoint isometry and pulled-back pointer are

\[
J_A\psi=c\psi|+\rangle+rV^*\psi|-\rangle,
\qquad J_A^*(I\otimes Z)J_A=cr(V+V^*).
\]

Requiring the labelled pointer probabilities to equal those of \(Q\) for every source input uniquely forces

\[
c=r=\frac1{\sqrt2},\quad V=Q,\qquad
G_Q=\frac{I\otimes X+Q\otimes Z}{\sqrt2}.
\]

The corresponding complete isometry is

\[
J_Q\psi=P_+^Q\psi|0\rangle+P_-^Q\psi|1\rangle,
\qquad P_\pm^Q=(I\pm Q)/2,
\qquad \tau_F=\frac\pi{\log(3+2\sqrt2)}.
\]

\emph{Proof.} Uniform expectation makes the upper-left Hermitian block of \(A\) equal \(cI\). If its upper-right block is \(B\), the involution identity gives \(BB^*=(1-c^2)I\). Thus \(B=rV\) with \(V\) unitary; its off-diagonal equation forces the lower-right block to be \(-cI\). This also proves the converse. Volume III~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-3}}} gives \(A\), up to common phase, at the stated extent. Applying it to the ready subspace gives \(J_A\); the pointer exchanges \(|+\rangle,|-\rangle\), giving its displayed pullback. Its norm is at most \(2cr\le1\). A perfect labelled copy requires this operator to be \(Q\), whose norm is one, so \(c=r=1/\sqrt2\). The Hermitian part of \(V\) must then be the involution \(Q\). By the spectral theorem a unitary whose eigenphase cosines are all \(\pm1\) has zero imaginary part, so \(V=Q\). Expanding \(|\pm\rangle\) in the pointer basis proves the final isometry. \(\square\)

What if we choose the stopping extent freely and allow the mean to depend on the input?

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.5}\textcolor{accent}{\textbf{Proposition 4.5 (Shortest exact copy with one binary act).}} Fix a Hermitian involution \(A\) and one extent \(t>0\) for all inputs. With the source and detector above, apply the native act of \(\operatorname{alg}(I,A)\) to \(\rho\otimes P\), computing its slope at each input. Exact copying forces \(b(\rho)\) to be constant. Up to the sign of \(A\), the exact writers are precisely the block involutions of Theorem \hyperref[res-4.4]{4.4} satisfying

\[
\theta=t\operatorname{atanh}c,\qquad
f=\cos\theta+ic\sin\theta,\qquad d=i\sqrt{1-c^2}\sin\theta,
\]

\[
0<c\le1/\sqrt2,\qquad
\sin^2\theta=\frac1{2(1-c^2)},\qquad V=(d/f)Q.
\]

All these endpoints give the same complete ready-input copying isometry up to a global phase. Define

\[
\theta_0(c)=\arcsin\frac1{\sqrt{2(1-c^2)}},\qquad
t_+(c)=\frac{\theta_0(c)}{\operatorname{atanh}c}.
\]

Each feasible \(c\) gives a writer at \(t_+(c)\). The unique minimum over all such acts occurs on the first branch \(\theta=\theta_0(c)\), at the unique \(c_*\in(0,1/\sqrt2)\) satisfying

\[
\frac{c_*\operatorname{atanh}c_*}{\sqrt{1-2c_*^2}}=\theta_0(c_*).
\]

\emph{Proof.} Suppose \(b\) varies. Take a density \(\rho_0\) supported on the \(+1\) eigenspace of \(Q\) and another density \(\rho_1\) with \(b(\rho_1)\ne b(\rho_0)\). Parameterise their line by \(s=b(\rho)\), writing \(\rho(s)\) for the affine extension of the segment. On the open segment \(|s|<1\), and equality of the two binary laws gives

\[
\begin{aligned}
q(s)&=\operatorname{Tr}[Q\rho(s)]
=\operatorname{Tr}\!\left[(I\otimes Z)U_s(\rho(s)\otimes P)U_s^*\right],\\
U_s&=\cos(t\operatorname{atanh}s)I+i\sin(t\operatorname{atanh}s)A.
\end{aligned}
\]

Both sides are real analytic on \((-1,1)\), even where the affine extension is no longer positive. The identity theorem extends their equality to that interval. At \(s=0\) and \(s=\tanh(\pi/t)\) the unitary is scalar, so the ready pointer has mean zero at both points. The affine function \(q\) must vanish identically, contradicting \(q(b(\rho_0))=1\). This argument includes endpoints with \(|b|=1\) by affinity of \(q\).

Thus \(b\) is constant. At \(0\) or \(\pm1\) the act leaves the pointer in its ready state, excluding an exact copy. Choose the sign giving \(b=c>0\). Theorem \hyperref[res-4.4]{4.4} gives the block form and the binary exponential sends the ready input to \(f\psi|+\rangle+dV^*\psi|-\rangle\). The pulled-back pointer is \(\overline f dV^*+\overline d fV\), of norm at most \(2|f||d|\le1\). Equality with \(Q\) forces \(|f|=|d|=1/\sqrt2\). The Hermitian part of the unitary \((f/d)V\) must then be \(Q\), so \((f/d)V=Q\) by Theorem \hyperref[res-4.4]{4.4}'s argument. Conversely the displayed conditions give the copying isometry \(\sqrt2 fJ_Q\).

For each feasible \(c\), the first two positive angle branches are \(\theta_0(c)\) and \(\pi-\theta_0(c)\). All further solutions add positive multiples of \(\pi\). The second branch is slower except at their common endpoint \(c=1/\sqrt2\). It remains to minimise \(t_+\). Write \(a=\operatorname{atanh}c\), \(w=\sqrt{1-2c^2}\), and \(F=ca/w-\theta_0\). Differentiation gives

\[
t_+'(c)=\frac{F(c)}{(1-c^2)a^2},\qquad
F'(c)=\frac{a}{w^3}>0.
\]

The limits of \(F\) are \(-\pi/4\) at zero and \(+\infty\) at the upper endpoint. Thus \(t_+\) falls to a unique minimum and then rises. It diverges at zero and is continuous at \(1/\sqrt2\). The minimising \(c_*\) also fixes \(V\). \(\square\)

Numerically \(c_*\approx0.642707824494\) and \(t_+(c_*)\approx1.541423983382\), whereas the reflection writer uses \(\tau_F\approx1.782213978191\). The minimum refers to native extent with this ready qubit, pointer and single binary act. It assumes an optimisation objective and supplies no physical clock or stopping rule.

\textbf{Why mixtures matter.} Take \(A=(Q\otimes X+I\otimes Z)/\sqrt2\) at \(\tau_F\). For \(q=\operatorname{Tr}(\rho Q)\) its mean is \(q/\sqrt2\). In each \(Q\) sector the detector involution is \((\pm X+Z)/\sqrt2\). The sector matrices and ready vector are real, so the imaginary cross term cancels. The pointer mean is \(q\sin^2(\tau_F\operatorname{atanh}(q/\sqrt2))\). Both eigenlabels copy exactly, but at \(q=1/2\) the pointer mean is strictly smaller than \(1/2\).

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.6}\textcolor{accent}{\textbf{Proposition 4.6 (Native transfer restores a work cell).}} Let \(D,R\) be qubits, with \(R\) independently ready in \(|+\rangle\), and let \(\sigma_{DK}\) be any density, including mixed states entangled with a retained spectator \(K\). Apply, in order,

\[
W=\frac{X_R+Z_DZ_R}{\sqrt2},\qquad
T=\frac{X_D+Z_RZ_D}{\sqrt2},
\]

each as the generator distinction of its own binary family at extent \(\tau_F\). Both actual unread-state means are \(1/\sqrt2\), and the endpoint is

\[
\sigma_{DK}\otimes|+\rangle\langle+|_R
\longmapsto |+\rangle\langle+|_D\otimes\sigma_{RK},
\]

with the same matrix entries as the input after relabelling \(D\) as \(R\). The new historical pointer \(Z_R\) is preserved throughout the second act.

\emph{Proof.} The first mean follows from readiness, and Theorem \hyperref[res-4.4]{4.4} gives the coherent copy. For arbitrary spectator coefficient vectors \(a,b\), the two endpoint maps are

\[
(|0\rangle_Da+|1\rangle_Db)|+\rangle_R
\longmapsto |00\rangle_{DR}a+|11\rangle_{DR}b
\longmapsto |+\rangle_D(|0\rangle_Ra+|1\rangle_Rb).
\]

On the copied subspace, \(Z_DZ_R=I\) and the compression of \(X_D\) is zero. The second unread mean is therefore also \(1/\sqrt2\), so~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-3}}} realises \(T\) natively at the same extent. The vector identities give the map on all matrix units and hence on every mixed density. Finally \([T,Z_R]=0\); its logarithm and full native trajectory commute with that pointer. \(\square\)

This is transfer into a fresh included carrier. The original work information, including off-diagonal entries and spectator correlations, remains in \(R K\). It neither supplies the ready register nor renews an old archive while retaining its previous contents.

\bookfigure{%
% t_+(c) = asin(1/sqrt(2(1-c^2)))/atanh(c).
% x=16+144(c-0.24), y=12+22(t-1.4) in mm. Endpoints sampled densely.
\draw[gridline] (2,59.5)--(158,59.5);
\draw[gridline] (90,2)--(90,59.5);
\node[lead] at (45,64) {Extent of a single copy};
\node[lead] at (118,64) {Transfer in two acts};
\foreach \y/\t in {14.2/1.5,25.2/2,36.2/2.5,47.2/3}{
 \draw[gridline] (14.5,\y) node[left,text=ink] {\small $\t$} -- (84,\y);
}
\draw[wire,->] (14.5,12)--(14.5,57) node[left] {$t_+$};
\draw[wire,->] (14.5,12)--(85,12) node[right] {$c$};
\foreach \x/\c in {24.64/0.3,39.04/0.4,53.44/0.5,67.84/0.6,82.24/0.7}{
 \draw[wire] (\x,12)--(\x,10.8) node[below] {\small $\c$};
}
\draw[brick,dashed,line width=.65pt] (16,20.40871)--(83.264,20.40871);
\draw[curve] plot coordinates {
(16.00000,54.53907)
(17.67107,51.29325)
(19.32113,48.37727)
(20.95016,45.74514)
(22.55818,43.35911)
(24.14517,41.18787)
(25.71115,39.20525)
(27.25611,37.38923)
(28.78004,35.72109)
(30.28296,34.18488)
(31.76485,32.76690)
(33.22573,31.45531)
(34.66559,30.23984)
(36.08442,29.11153)
(37.48224,28.06256)
(38.85904,27.08603)
(40.21482,26.17585)
(41.54957,25.32663)
(42.86331,24.53359)
(44.15603,23.79245)
(45.42773,23.09941)
(46.67841,22.45105)
(47.90806,21.84429)
(49.11670,21.27636)
(50.30432,20.74477)
(51.47092,20.24726)
(52.61650,19.78177)
(53.74106,19.34647)
(54.84460,18.93964)
(55.92712,18.55976)
(56.98862,18.20543)
(58.02910,17.87535)
(59.04856,17.56838)
(60.04700,17.28342)
(61.02442,17.01952)
(61.98082,16.77576)
(62.91621,16.55133)
(63.83057,16.34548)
(64.72391,16.15751)
(65.59623,15.98679)
(66.44753,15.83274)
(67.27781,15.69484)
(68.08708,15.57259)
(68.87532,15.46554)
(69.64254,15.37329)
(70.38875,15.29547)
(71.11393,15.23174)
(71.81809,15.18178)
(72.50124,15.14532)
(73.16336,15.12210)
(73.80446,15.11189)
(74.42455,15.11448)
(75.02361,15.12969)
(75.60166,15.15736)
(76.15868,15.19733)
(76.69469,15.24948)
(77.20967,15.31369)
(77.70364,15.38988)
(78.17658,15.47796)
(78.62851,15.57785)
(79.05942,15.68952)
(79.46930,15.81292)
(79.85817,15.94801)
(80.22601,16.09479)
(80.57284,16.25324)
(80.89865,16.42337)
(81.20344,16.60520)
(81.48720,16.79874)
(81.74995,17.00404)
(81.99168,17.22114)
(82.21239,17.45008)
(82.41207,17.69093)
(82.59074,17.94376)
(82.74839,18.20865)
(82.88502,18.48567)
(83.00063,18.77493)
(83.09522,19.07654)
(83.16879,19.39059)
(83.22134,19.71721)
(83.25287,20.05654)
(83.26338,20.40871)
};
\fill[brick] (83.2634,20.4087) circle (1.05mm);
\fill[accent] (73.990,15.1113) circle (1.05mm);
\draw[wire,brick] (83.26,22) -- (83.26,45) -- (79,45);
\node[note,text=brick,fill=white,anchor=east] at (79,45) {$\tau_F\simeq1.782$};
\draw[wire,accent] (73.99,16.6) -- (67,32) -- (63,32);
\node[note,text=accent,fill=white,anchor=east] at (63,32) {$t_+(c_*)\simeq1.541$};
\node[note] at (50,55) {$t_+(c)\to\infty$ as $c\to0^+$};
\node[note] at (118,53) {$|\psi\rangle_D|+\rangle_R$};
\draw[wire,->] (118,48)--(118,36) node[midway,right] {$W$};
\node[note,text=accent] at (118,31) {$a|00\rangle+b|11\rangle$};
\draw[wire,->] (118,26)--(118,14) node[midway,right] {$T$};
\node[note] at (118,9) {$|+\rangle_D|\psi\rangle_R$};
}{\emph{\phantomsection\label{fig-IV.3}Figure IV.3. The shortest copy occurs at \(c_*\simeq0.643\) (left). The reflection writer uses \(c=1/\sqrt2\). On the right, \(W\) copies the basis labels of \(|\psi\rangle=a|0\rangle+b|1\rangle\) coherently. Then \(T\) completes the transfer to \(R\) and restores \(D\) to \(|+\rangle\), preserving correlations with any spectator.}}

\roomfor{100pt}
\subsection{4.4 A fixed apparatus and an unknown preparation}\label{a-fixed-apparatus-and-an-unknown-preparation}

A fixed family and a fixed extent in \cite[Definition 1.24]{bib-3} specify a rule on every state. Who supplies the slope in a realisation of that rule? The distinction matters even for one binary reading. Consider a comparison class in which an apparatus receives \(k\) independently prepared copies of an unknown density \(h\). Each unconditioned output event has one fixed input effect \(E\) and hence probability

\[
p(h)=\operatorname{tr}_{\mathcal M^{\otimes k}}(E h^{\otimes k}).
\]

This class includes fixed channels with independent ready resources and recorded feedback, by pulling the final effect back through the complete procedure. On every affine segment of inputs the probability is a polynomial of degree at most \(k\). Brun constructs observables whose expectations realise polynomial functions of the state~\textcolor{accent}{\mbox{\cite{bib-6}}}. We use the converse degree bound for a fixed event. It follows directly by expanding the tensor power along the segment. The displayed hypothesis defines the apparatus being compared. A1 and A2 concern states and impose no such condition on the dependence of the next state on the present one.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.7}\textcolor{accent}{\textbf{Theorem 4.7 (Exact implementation on finitely many copies).}} Fix a family \(S\) on a finite stage and an extent \(t\ne0\). If \(S\) is active at any state, there is a binary projection test after its native act whose probability on all input states cannot be obtained in the displayed class for any fixed finite \(k\). If \(S\) is everywhere inactive, passing through one copy suffices.

\emph{Proof.} Write \(h\) for a stage density exhibiting activity. By~\textcolor{accent}{\mbox{\cite[Theorem 1.27]{bib-3}}} the stage density fails to commute with the restricted density \(h_S\). Decomposing its spectral projections into minimal ones gives projections \(P,Q\) of the family under distinct eigenvalues \(\lambda,\mu\) of \(h_S\) with \(PhQ\ne0\). Both weights are positive, since a null projection of the restriction annihilates \(h\) by positivity. The stage density \(\eta=P/\operatorname{tr}_{\mathcal M}P\) restricts to \(P\) in the family's own trace. Indeed \(PAP\) is a scalar multiple of \(P\) for every family element \(A\).

Put \(h(u)=(1-u)h+u\eta\), \(0\le u<1\). Restriction is linear and the indicated projections remain eigenprojections. For the output \(F_t\) of \cite[Definition 1.24]{bib-3},

\[
P F_t(h(u))Q=(1-u)
\exp\!\left(it\log\frac{(1-u)\lambda+u}{(1-u)\mu}\right)PhQ .
\]

If every projection probability were polynomial on this segment, so would be every matrix coordinate, since projections span the finite stage. Take a nonzero coordinate of \(PhQ\) and divide by its constant value. The resulting polynomial must vanish at \(u=1\) by continuity. Dividing by \(1-u\) would give a polynomial of constant modulus one on an interval. Its squared modulus has a nonzero leading term in twice its degree, so it must be constant. The displayed phase varies for every \(t\ne0\). This contradiction gives one test for which no finite degree suffices. Inactivity gives the identity on densities by definition. \(\square\)

The quantifiers concern the whole input domain. On a class with fixed restriction the unitary is known. In Proposition \hyperref[res-4.3]{4.3} the two relevant biases are fixed by the receiving subspaces. Even selection on a success flag cannot implement all tests exactly throughout the segment when success has positive probability there. Each conditional answer would be a ratio of two polynomials. The phase in the proof would then be rational in \(u\). A bounded rational function has a limit at \(1\) from the left after cancelling common factors, whereas this phase winds indefinitely. A procedure that never succeeds on part of the proposed domain makes a narrower claim.

\roomfor{100pt}
\subsection{4.5 A finite approximation with explicit resources}\label{a-finite-approximation-with-explicit-resources}

Density matrix exponentiation uses independent copies to simulate evolution generated by the density itself~\textcolor{accent}{\mbox{\cite{bib-28}}}. Kimmel and coauthors determine the sample complexity for that task~\textcolor{accent}{\mbox{\cite{bib-29}}}. Our target uses the logarithm on the support. The construction below estimates the input before choosing an endpoint unitary, so the copy counts answer a different simulation question.

The obstruction leaves a constructive question. Independent preparations can carry information about the slope while one data cell retains its correlations with other cells.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.8}\textcolor{accent}{\textbf{Proposition 4.8 (Approximation from independent preparations).}} On \(M_n(\mathbb C)\), \(n\ge2\), fix a native word or a joint flow of~\textcolor{accent}{\mbox{\cite[Theorem 2.2]{bib-3}}}. Write \(B_a\) for the final amplitude starting from \(\sqrt a\). Take \(T\ge0\) such that \(\|B_a-B_b\|_2\le e^T\|\sqrt a-\sqrt b\|_2\) for all inputs, as in \cite[Proposition 2.3]{bib-3}. Let the data cell have unknown density \(h\), possibly correlated with a bystander. Supply \(k\ge1\) independent preparations of \(h\) for each of \(r=n^2-1\) settings, independent also of the data and bystander. With ready registers and a flag, one fixed two-act procedure of Proposition \hyperref[res-4.3]{4.3} gives an unread output on data and bystander within trace distance

\[
\min\!\left\{1,(1+e^T)(nr/k)^{1/4}\right\}
\]

of the target acting on the data cell with every family tensored by the bystander identity. No lower bound on the nonzero weights is required.

\emph{Proof.} Take a Hilbert--Schmidt orthonormal basis \(H_j\) of the traceless Hermitian subspace. Each has operator norm at most one. For setting \(j\) use the effects \((I\pm H_j)/2\) and average the \(k\) signs to obtain \(y_j\). Project \(I/n+\sum_j y_j H_j\) onto the convex set of densities in Hilbert--Schmidt distance, calling the result \(\hat h\). Projection cannot increase distance to \(h\). The means of the signs are \(\operatorname{Tr}(hH_j)\) and their variances are at most one, whence

\[
\mathbb E\|\hat h-h\|_2^2\le r/k.
\]

For input \(a\) the endpoint is \(B_a=U_a\sqrt a\) for a unitary \(U_a\), since the equation gives \(B^*B=a\) throughout. Extend the polar isometry arbitrarily on the unused subspace. This choice gives the correct action on correlations as well. Write the input extension as \((\sqrt a\otimes I)R(\sqrt a\otimes I)\) by supported inversion. Then \(\operatorname{Tr}_{\rm bystander}R\) is the support projection of \(a\). Substituting \(B\) for \(\sqrt a\) on the left and \(B^*\) on the right gives marginal \(BB^*\), hence exactly the required local slopes. Differentiation and uniqueness in~\textcolor{accent}{\mbox{\cite[Theorem 2.2]{bib-3}}} identify the lifted evolution, also successively for a word.

For a given estimate apply \(U_{\hat h}\) to the data cell. On a purification of the true joint input the norm of the vector error is \(\|(U_h-U_{\hat h})\sqrt h\|_2\). This bounds the trace distance after restriction. By the amplitude estimate of \cite[Proposition 2.3]{bib-3},

\[
\begin{aligned}
\|(U_h-U_{\hat h})\sqrt h\|_2
&\le \|B_h-B_{\hat h}\|_2+\|\sqrt h-\sqrt{\hat h}\|_2\\
&\le (1+e^T)\sqrt{\|h-\hat h\|_1}\\
&\le (1+e^T)n^{1/4}\|h-\hat h\|_2^{1/2}.
\end{aligned}
\]

Convexity of trace distance for the unread mixture and the fourth-root bound on the mean give the assertion.

\Needspace{8\baselineskip}

Finally, let \(E_z\) be the product effect on the calibration cells for the full string \(z\) of signs. Fix one unitary for each string in advance. The map

\[
W=\sum_z |z\rangle\otimes\sqrt{E_z}\otimes U_{\hat h(z)}
\]

is an isometry because \(\sum_z E_z=I\). Embed the input with a ready string register and flag zero, and the output of \(W\) with flag one. Proposition \hyperref[res-4.3]{4.3} applies to these orthogonal embeddings. Tracing out the string, calibration cells and flag gives the claimed mixture. \(\square\)

The bound concerns an ideal finite procedure. Replacing each tabulated unitary by one within operator norm \(\epsilon\) adds at most \(\epsilon\) to the error by the same purification argument. There can be \(2^{kr}\) strings. Two native acts count neither this control specification nor the preparation of \(kr\) extra cells. A second specimen drawn from a correlated source need not meet the independence condition. A claim that the unassisted system itself follows \cite[Definition 1.24]{bib-3} has a different experimental consequence when the family is recomputed on the actual state.

\textbf{A qubit with a bystander.} Prepare \(\sqrt p\,|00\rangle+\sqrt{1-p}\,|11\rangle\) with \(p=3/4\). Apply the \(Z\) family on the first qubit at \(t=0.2\). Its marginal stays diagonal, so the change is visible in the joint coherence. Put \(a=2p-1\). For an estimated \(Z\) mean \(u\) the multiplier is

\[
\phi(u)=\exp\!\left(it\log\frac{1+u}{1-u}\right)\quad (|u|<1),
\qquad \phi(\pm1)=1
\]

using the supported logarithm. Use \(X/\sqrt2,Y/\sqrt2,Z/\sqrt2\) for the three settings. Project the estimated Bloch vector onto the unit ball and call its last component \(\hat a\). The unread estimate and the target differ only in two conjugate off-diagonal entries. Their trace distance is

\[
d_k=\sqrt{p(1-p)}\,\left|\mathbb E\,\phi(\hat a)-\phi(a)\right|.
\]

Here \(T=|t|\) suffices. The amplitude map multiplies each nonzero row \(v\) by \(\exp(it\log\|v\|^2)\). Up to rotation, its real derivative is a shear with off-diagonal entry \(2t\) on the plane of \(v,iv\) and the identity on the orthogonal complement. Its norm is \(\sqrt{1+t^2}+|t|\le e^{|t|}\). Integration on a segment, splitting at zero by continuity if necessary, gives the stated bound.

The companion averages over three independent binomial counts, grouping \(X,Y\) pairs with the same squared radius. Since \(6(1+e^{0.2})^4\) lies between \(146\) and \(147\), the bound first drops below one at \(k=147\).

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3400}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3000}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3600}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Preparations per setting
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Joint trace distance
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Bound from Proposition \hyperref[res-4.8]{4.8}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
4 & 0.02407245 & 1 \\
16 & 0.01584304 & 1 \\
64 & 0.00557464 & 1 \\
256 & 0.00118064 & 0.86917080 \\
\end{longtable}
}

\clearpage

\roomfor{146pt}
\section{5. Locality, conditioning and frequency}\label{locality-conditioning-and-frequency}

Which state is available for the next act? A remote label can define a conditional distribution for an analyst. A local generator can use that label only if the physical protocol makes it available. The distinction matters again when interpreting a string of outcomes.

\roomfor{100pt}
\subsection{5.1 Local actions and joint tests}\label{local-actions-and-joint-tests}

For a native act the unitary can depend on the input. The backward support still answers a question about two different inputs, provided the support includes everything from which the act is determined.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.1}\textcolor{accent}{\textbf{Theorem 5.1 (Locality with recomputed slopes).}} On a finite tensor product of full matrix factors, declare the support of each step in advance. On that support choose a family and extent by a fixed function of its current unread restriction, allowing a constant choice. Apply the resulting native unitary there, tensored with the identity elsewhere. For a final set \(R\), its entire restriction is determined by the initial restriction on the backward support of Definition \hyperref[res-2.1]{2.1} and the rules at the steps encountered there. Disjoint adjacent steps commute as maps on states.

\emph{Proof.} Write \(D\) for the factors needed after a step, \(S\) for its support and \(h\) for the input. The family restriction is computed from \(h_S\) by transitivity of restriction. Thus the unitary \(U\) is determined by \(h_S\) alone, including at singular weights. When \(D\cap S=\varnothing\) cyclicity leaves \(h_D\) unchanged for each input separately. Otherwise the required restriction is

\[
\operatorname{Tr}_{S\setminus D}
\big[(U\otimes I_{D\setminus S})h_{D\cup S}(U^*\otimes I_{D\setminus S})\big].
\]

Equality on \(D\cup S\) suffices for equality of this expression. Iterating backwards proves the first assertion. Disjoint steps leave each other's determining restrictions unchanged, so either order uses the same two commuting unitaries. \(\square\)

The same induction permits fixed local unread instruments by taking their trace-preserving sum. For simultaneous terms of~\textcolor{accent}{\mbox{\cite[Theorem 2.2]{bib-3}}} confined to either of two disjoint regions, trace out one region. Its commutators disappear and the remaining slopes are computed from the retained marginal. Uniqueness gives an autonomous marginal on each side. Overlapping simultaneous terms require a separate propagation estimate.

A remote choice outside this backward support cannot affect the local distribution when the initial restriction is held fixed. A controller using a distant label must include its access to that label. Postselecting a joint record also changes the question. In particular the two local ensembles in Example \hyperref[res-5.4]{5.4} have the same unread input. This proof uses neither affinity of the native map nor a spacetime assumption.

For a spatial application one could supply a metric, a maximum support diameter \(a\) and a minimum duration \(\Delta>0\) for each successive layer of disjoint steps. A path through \(N\) layers then covers at most \(Na\) in time at least \(N\Delta\). Without these assignments Theorem \hyperref[res-5.1]{5.1} gives no speed in metres per second. Neither this layered bound nor Proposition \hyperref[res-3.6]{3.6}'s change of representation implies Lorentz symmetry.

An observer can agree with another on every local reading and differ on a joint test. Proposition \hyperref[res-1.3]{1.3} separates the joint output, the unread restriction and the conditional state. Proposition \hyperref[res-1.4]{1.4} accounts for the correlations created by copying.

\textbf{A friend and a joint observer.} Let the source be \(\sqrt p\,|0\rangle+e^{i\phi}\sqrt{1-p}\,|1\rangle\), with \(0<p<1\), and let a ready friend register undergo controlled copying of the \(Z\)-label. The resulting state is

\[
|\Psi\rangle=
\sqrt p\,|0\rangle_S|0\rangle_F+
e^{i\phi}\sqrt{1-p}\,|1\rangle_S|1\rangle_F.
\]

On the friend's record algebra \(\mathcal J_F=\operatorname{span}\{|0\rangle\langle0|,|1\rangle\langle1|\}\), the alternatives have weights \(p,1-p\). Conditioning on its first value gives the source state \(|0\rangle\langle0|\); conditioning on the second gives \(|1\rangle\langle1|\).

A reader with an encounter registering the relevant joint \(SF\) tests can compare

\[
\Omega_{\mathrm{coh}}=|\Psi\rangle\langle\Psi|,\qquad
\Omega_{\mathrm{unread}}
=p|00\rangle\langle00|+(1-p)|11\rangle\langle11|.
\]

Both give the same state on either individual factor and on the joint classical label algebra. They differ on a joint phase test:

\[
Q_\phi=e^{-i\phi}|00\rangle\langle11|
+e^{i\phi}|11\rangle\langle00|,\qquad
\omega_{\mathrm{coh}}(Q_\phi)=2\sqrt{p(1-p)},\quad
\omega_{\mathrm{unread}}(Q_\phi)=0.
\]

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.2}\textcolor{accent}{\textbf{Proposition 5.2 (Nested agreement and joint distinction).}} The friend's conditional record statistics and the joint coherent account are restrictions of the same finite joint state. Replacing that state by its unread restriction preserves every test factoring through the corresponding pinching. Tests fixed by pinching are exactly those whose expectations it preserves for all input states. A joint phase test does not belong to that classical algebra and fails to commute with its record projections.

\emph{Proof.} Proposition \hyperref[res-1.4]{1.4} gives the agreement of both individual marginals and the pinching criterion. The displayed matrices also agree on all diagonal correlated-label operators; their difference consists of the two joint terms detected by \(Q_\phi\). Direct multiplication gives \([Q_\phi,I\otimes|0\rangle\langle0|]\ne0\). \(\square\)

The joint test can be registered through an encounter with another component of an enlarged finite stage; it does not require an observer outside that entire stage. That reader cannot combine the coherent test with an unchanged perfect classical record as though both were one commuting readout. Each proposed experiment must include its transaction and the algebra it preserves. If another register \(E\) receives the same label, tracing \(E\) makes the \(SF\) state unread; recovery of the phase then requires a test on the larger \(SFE\) algebra or an operation undoing that encoding. This is the same joint-privacy mechanism as Proposition \hyperref[res-1.4]{1.4}.

The copying ledger of Proposition \hyperref[res-1.4]{1.4} specialises to local cost \(2\log2-2H_{\mathrm{bin}}(p)\) and correlation cost \(2H_{\mathrm{bin}}(p)\), with preserved full cost \(2\log2\). A further record redistributes the same account; it does not introduce another conserved quantity.

A many-register version gives

\[
\alpha|0\rangle^{\otimes(m+1)}
+\beta|1\rangle^{\otimes(m+1)}.
\]

Every register can carry the same classical label. Removing any one register destroys the off-diagonal term in the remaining restriction. The full product \(X^{\otimes(m+1)}\), with a phase-adjusted version when needed, still detects coherence. Redundant classical records and private joint quantum information coexist in one state; copying the former does not clone an arbitrary input state.

\roomfor{100pt}
\subsection{5.2 Bell correlations, steering and remote choices}\label{bell-correlations-steering-and-remote-choices}

For \(|\Phi^+\rangle=(|00\rangle+|11\rangle)/\sqrt2\), each individual state is \(I/2\). Conditioning the first cell on a rank-one projection \(|a\rangle\langle a|\) gives the second cell the normalised state \(|\bar a\rangle\langle\bar a|\), where conjugation is in the displayed Schmidt basis. Different conditioning frames produce different ensembles of the same marginal. This is the pure pair's copositive transpose comparison; it is not a signalling channel implementing transpose on arbitrary inputs.

The same reduced density can arise from different ensembles~\textcolor{accent}{\mbox{\cite{bib-30}}}. The correlation test is the Clauser--Horne--Shimony--Holt test~\textcolor{accent}{\mbox{\cite{bib-31}}}, with Tsirelson's quantum bound~\textcolor{accent}{\mbox{\cite{bib-32}}}. The steering calculation then asks how accurately one fixed event can imitate a rule evaluated separately on the conditional preparations.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.3}\textcolor{accent}{\textbf{Theorem 5.3 (Local operations and joint correlations).}} For every trace-preserving channel \(\Lambda_A\),

\[
\operatorname{tr}_A[(\Lambda_A\otimes\mathrm{id})(\rho_{AB})]
=\rho_B.
\]

Conditional operations can change the receiving conditional state, but their weighted sum leaves the receiving marginal unchanged. For self-adjoint observables \(A_0,A_1\in\mathcal A_A\) and \(B_0,B_1\in\mathcal A_B\) with \(A_i^2=B_j^2=I\), define

\[
Q=A_0\otimes(B_0+B_1)+A_1\otimes(B_0-B_1).
\]

Then \(\|Q\|\le2\sqrt2\), so its expectation in every joint state has magnitude at most \(2\sqrt2\). These normalised binary observables have values \(\pm1\); a binary projection \(P\) gives the observable \(2P-I\).

\emph{Proof.} For each \(B\),

\[
\operatorname{tr}[(\Lambda_A\otimes\mathrm{id})(\rho)(I\otimes B)]
=\operatorname{tr}[\rho(\Lambda_A^*(I)\otimes B)]
=\operatorname{tr}[\rho(I\otimes B)].
\]

The conditional statement follows by summing an instrument. Expanding the displayed operator using \(A_i^2=B_j^2=I\) gives \(Q^2=4I-[A_0,A_1]\otimes[B_0,B_1]\). Each commutator has norm at most \(2\), so \(\|Q\|\le2\sqrt2\). \(\square\)

The bound is attained in the displayed Bell state with

\[
A_0=Z,\quad A_1=X,\qquad
B_0=(Z+X)/\sqrt2,\quad B_1=(Z-X)/\sqrt2.
\]

The calculation uses finite joint correlations and noncommuting alternative tests. An assumption assigning all four outcomes a common predetermined classical joint distribution would instead give the classical bound \(2\); that distribution is not supplied by the four separate quantum contexts.

The example also separates Bell correlation from coordinate transport. Pairwise transpose charts can compose consistently while the state remains maximally entangled. A chart-composition defect must be defined and computed from actual maps; entanglement alone is not such a defect. All matrices in this particular CHSH construction are real, so its saturation cannot by itself distinguish complex from real scalar fields.

\textbf{When a remote label enters a local act.} The distinction between a conditional ensemble and a locally supplied preparation is consequential for nonlinear dynamics \mbox{\cite{bib-7,bib-8}}. Theorem \hyperref[res-5.3]{5.3} deals with fixed channels. Theorem \hyperref[res-5.1]{5.1} gives a separate reason for independence under the specified native rules. The next calculation shows what changes if the slope is evaluated on an unreported conditional state.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.4}\textcolor{accent}{\textbf{Example 5.4 (A steering test and a sharp one-copy error).}} On the first half of \(|\Phi^+\rangle\), choose \(s=\pm1\) and measure the real Bloch axis \((s\sqrt3/2,0,1/2)\). The result \(r=\pm1\) has equal weights. Transposition fixes these real projections, so the conditional Bloch vector of the second cell is

\[
(rs\sqrt3/2,0,r/2).
\]

For either \(s\) the unread second cell is \(I/2\). Use its \(Z\) family at extent \(\pi/(2\log3)\) and read \(Y=+1\). The unread slope is scalar and the probability is \(1/2\).

Consider instead a rule that recomputes on each conditional state before averaging, even when the remote record is unavailable. The diagonal weights are \((2+r)/4,(2-r)/4\). The upper off-diagonal entry \(rs\sqrt3/4\) acquires the factor \(\exp(ir\pi/2)\). Hence the \(Y\) mean is \(-s\sqrt3/2\) for both \(r\), and

\[
p_s=(2-s\sqrt3)/4,\qquad p_{-}-p_{+}=\sqrt3/2.
\]

Under this extension an observer could distinguish the distant choices on the local statistics alone. Treating an uncommunicated conditional decomposition as a physical input would change the theory. A delivered record controlling the apparatus is a different procedure, with its own dependency in Definition \hyperref[res-2.1]{2.1}.

One can test the implementation question with four locally prepared states alone. Every fixed one-copy effect has equal averages for the two ensembles. To reproduce the four separate recomputed probabilities its maximum absolute error must therefore be at least half the gap, \(\sqrt3/4\). The effect \(I/2\) attains this error on all four inputs. This gives a numerical witness for the one-copy case of Theorem \hyperref[res-4.7]{4.7}.

In Construction \hyperref[res-6.4]{6.4} and Construction \hyperref[res-6.5]{6.5} the retained joint record can matter to a subsequent act. Theorem \hyperref[res-5.1]{5.1} tells us when it can matter. An observer computing a conditional probability from a record does not thereby supply it to the next acting family.

\textbf{What the observations test.} Hensen and colleagues~\textcolor{accent}{\mbox{\cite{bib-9}}} reported \(S=2.42\pm0.20\) in 245 trials. Their Bell comparison tests a local explanation under the stated setting and sampling conditions. A finite deterministic history of the kind used to study observability in Volume I need supply no assignment of outcomes to the four alternative settings. Theorem \hyperref[res-5.3]{5.3} gives a ceiling for its displayed operator class. The value of that ceiling alone neither predicts the measured correlation nor tests the difference between the two prescriptions in Example \hyperref[res-5.4]{5.4}. For the latter comparison one needs local counts sorted by remote setting, retaining both remote outcomes and accounting for losses.

A second example illustrates a prediction shared with ordinary two-qubit kinematics. For aligned Pauli readings on equivalent preparations put \(p=P(ZZ=-1)\) and \(q=P(XX=+1)\), with \(ZZ=Z\otimes Z\) and similarly for the other parities. They commute and \((ZZ)(XX)=-YY\). If \(h\) is the intersection weight of the two specified events, positivity gives

\[
\max(0,p+q-1)\le h\le\min(p,q),\qquad P(YY=+1)=1-p-q+2h .
\]

Every allowed \(h\) is realised by a mixture in the common Bell basis. The corrected counts in Fig. 7(b) of the authors' manuscript~\textcolor{accent}{\mbox{\cite[p.~30]{bib-10}}} give \(p=370/79694\) and \(q=773/78702\). The sharp interval for circular agreement is \([0.985535,0.994821]\) to six decimals. The reported rate \(78099/78983\) lies inside. This retrospective calculation treats the two input rates as exact. Assigning sampling coverage requires an error model for all three settings and their calibration. Agreement here tests compatibility of the readings with a common state and aligned axes. It cannot distinguish dynamics having those same readings.

\roomfor{100pt}
\subsection{5.3 Interference, erasure and delayed choice}\label{interference-erasure-and-delayed-choice}

Let a path degree of freedom and marker be in

\[
|\Psi_\theta\rangle=
\frac{|0\rangle|m_0\rangle+e^{i\theta}|1\rangle|m_1\rangle}{\sqrt2}.
\]

The path's off-diagonal entry is \(e^{-i\theta}\langle m_1,m_0\rangle/2\). Reading \(X\) on the path therefore has a sinusoidal contrast controlled by the marker overlap.

For equally weighted paths and pure markers the following equality saturates Englert's visibility--distinguishability inequality~\textcolor{accent}{\mbox{\cite{bib-33}}}. The discrimination step is the equal-prior test of~\textcolor{accent}{\mbox{\cite[Theorem 3.4]{bib-11}}}.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.5}\textcolor{accent}{\textbf{Proposition 5.5 (Marker complementarity).}} For pure normalised marker states, path visibility \(V=|\langle m_0,m_1\rangle|\) and optimal equal-prior marker distinguishability

\[
D_{\mathrm{mark}}
=\tfrac12\big\||m_0\rangle\langle m_0|-|m_1\rangle\langle m_1|\big\|_1
\]

satisfy \(V^2+D_{\mathrm{mark}}^2=1\).

\emph{Proof.} Restrict the difference of the two marker projections to their at-most-two-dimensional span. Its nonzero eigenvalues are \(\pm\sqrt{1-|\langle m_0,m_1\rangle|^2}\). The trace-norm formula and visibility from the reduced path matrix give the identity. \(\square\)

The quantum eraser~\textcolor{accent}{\mbox{\cite{bib-34}}} illustrates the role of conditioning. For orthogonal markers \(|0\rangle,|1\rangle\), the unread path is \(I/2\) and has no fringe. Reading the marker in the \(|\pm\rangle\) frame instead gives, with weights \(1/2\), path states

\[
|\psi_\pm\rangle=\frac{|0\rangle\pm e^{i\theta}|1\rangle}{\sqrt2}.
\]

The conditional \(X=+1\) weights are \((1\pm\cos\theta)/2\). Their average is \(1/2\): the two complementary fringes cancel.

If path and marker readings act on separate factors, their projectors commute. Their joint weights are unchanged by exchanging the order of those readings. Choosing a marker frame after a path record has been written changes which conditional subensembles are compared; it does not alter the already computed path marginal. The delayed-choice protocol is therefore an equality of finite joint statistics, with no retrospective change in the common state required.

\roomfor{100pt}
\subsection{5.4 State weights, refinement and scalar fields}\label{state-weights-refinement-and-scalar-fields}

Theorem \hyperref[res-1.1]{1.1} supplies the trace pairing and its quadratic amplitude weights. The question here is what a sequence of actual records does with those weights: repeated trials require their own joint correlation account.

The quadratic pairing gives the vanishing third-order interference term of Sorkin's hierarchy~\textcolor{accent}{\mbox{\cite{bib-35}}}. For fixed amplitudes \(a_1,a_2,a_3\) contributing to the same final effect, define \(w(J)=|\sum_{j\in J}a_j|^2\), without separately renormalising each context. Then

\[
w(123)-w(12)-w(13)-w(23)+w(1)+w(2)+w(3)=0.
\]

Expansion cancels each diagonal and pairwise cross term. Blocking alternatives can change an actual apparatus, so applying this identity to different devices requires identifying their amplitudes with one common protocol.

Global phase leaves every state unchanged; relative phase is measurable when the interface retains a suitable off-diagonal test. The friend and eraser calculations exhibit the latter directly. Phase information can be absent from every individual marginal while remaining in joint correlations.

There is also a purely mathematical refinement argument for the same weight function. Its extra hypotheses describe a class of assignments; they are not needed to derive Theorem \hyperref[res-1.1]{1.1}.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.6}\textcolor{accent}{\textbf{Proposition 5.6 (Additive refinement characterisation).}} Let \(f:[0,1]\to[0,1]\) satisfy \(f(0)=0\), \(f(1)=1\), and

\[
f(x+y)=f(x)+f(y)\qquad(x,y\ge0,\ x+y\le1).
\]

Then \(f(x)=x\). Consequently an assignment depending only on squared amplitude and adding under every orthogonal refinement must equal the squared amplitude.

\emph{Proof.} Additivity gives \(f(1/n)=1/n\), then \(f(m/n)=m/n\). Nonnegativity gives monotonicity: \(y\ge x\) implies \(f(y)-f(x)=f(y-x)\ge0\). Squeeze an arbitrary \(x\) between rational numbers to obtain \(f(x)=x\). \(\square\)

Zurek uses equal-amplitude refinements and continuity to pass to general weights~\textcolor{accent}{\mbox{\cite{bib-36}}}. Here we explicitly assume that the indicated joint splittings preserve the coarse events' weights. Keeping the small remainder branches gives finite bounds that close without a continuity assumption.

The finite-ancilla version retains explicit branch dependence. In a chosen Schmidt expansion \(\Psi=\sum_i\sqrt{w_i}\,|i\rangle_A|i\rangle_B\), with \(w_i>0\), let \(P_i=|i,i\rangle\langle i,i|\) denote the rank-one joint branch projection. These are individual Schmidt terms, including when several weights coincide; a grouped branch is their sum. Let an assignment \(f(\Psi;P_i)\) be defined for every such occupied branch of every finite pure bipartite stage. Assume nonnegative normalised weights; equality of weights for equal Schmidt amplitudes in the same stage; and preservation of each coarse branch's total weight under every joint branch-preserving isometry

\[
|i,i\rangle\longmapsto
\sum_\alpha\sqrt{q_{i,\alpha}}\,|i,\alpha\rangle|i,\alpha\rangle,
\qquad \sum_\alpha q_{i,\alpha}=1.
\]

In particular, branches left untouched retain their weights. These assumptions imply \(f(\Psi;P_i)=w_i\) for every positive Schmidt weight \(w_i\), including irrational weights.

To prove this, fix \(N>k\), where \(k\) is the number of occupied original branches. Put \(m_i=\lfloor Nw_i\rfloor\), \(r_i=w_i-m_i/N\), and \(M=\sum_i m_i>N-k>0\). A finite joint isometry replaces branch \(i\) by \(m_i\) branches of squared amplitude \(1/N\), together with one of squared amplitude \(r_i\) if \(r_i>0\). Explicit coefficients within branch \(i\) are \(1/\sqrt{Nw_i}\) and \(\sqrt{r_i/w_i}\); their squares sum to one. Zero remainder branches are omitted.

All \(M\) equal branches receive one common weight \(u_N\). Each positive remainder receives a weight \(v_i\le u_N\): split one equal branch into squared amplitudes \(r_i\) and \(1/N-r_i\), preserving the original remainder untouched. Equal-amplitude symmetry identifies one new weight with \(v_i\); nonnegativity and coarse-branch preservation bound it by the old \(u_N\). Normalisation and the coarse branch rule now give

\[
\frac1{M+k}\le u_N\le\frac1M,\qquad
\frac{m_i}{M+k}\le f(\Psi;P_i)\le\frac{m_i+1}{M}.
\]

For an omitted remainder its contribution is simply absent. Since \(m_i/N\to w_i\) and \(M/N\to1\), these inequalities for every finite \(N\) squeeze \(f(\Psi;P_i)\) to \(w_i\). No continuity hypothesis or actual infinite stage is used. The joint isometry can increase Schmidt rank across the cut; its consistency rule is therefore stronger than invariance under products of local isometries.

To obtain these hypotheses from a proposed allocation or selection dynamics, that dynamics would have to preserve the weights of all stated coarse events under the relevant refinements. Equal-amplitude symmetry on one chosen split alone does not prove that compatibility. Here compatibility is already provided by the native linear state; the proposition gives an alternative characterisation, not a new actual-frequency derivation or a branch-selection mechanism.

\textbf{Comparing scalar fields.} The domain is complex from its foundational stage algebra. Comparisons with other scalar fields can test reasons for that choice, but cannot re-derive it from results whose premises already use complex matrices.

Hardy and Wootters identify the failure of local tomography in real quantum theory~\textcolor{accent}{\mbox{\cite{bib-37}}}. The dimension count below isolates the missing products of antisymmetric directions.

One exact comparison is local tomography. The real vector space of self-adjoint complex \(n\times n\) matrices has dimension \(n^2\). A composite of sizes \(m,n\) therefore has dimension \(m^2n^2\), the product of its local observable dimensions; tensor products of Hermitian bases span its observables.

For real symmetric matrices the local dimension is \(d_{\mathbb R}(n)=n(n+1)/2\). On a real tensor product,

\[
d_{\mathbb R}(mn)-d_{\mathbb R}(m)d_{\mathbb R}(n)
=\frac{mn(m-1)(n-1)}4.
\]

This is positive for nontrivial factors. Antisymmetric local matrices can have a symmetric tensor product, producing joint observable directions not spanned by products of local symmetric tests. The comparison identifies missing locally tomographic information; it is not a contradiction in real quantum theory. As Theorem \hyperref[res-5.3]{5.3} shows, real systems can also attain the CHSH value \(2\sqrt2\).

Quaternionic scalars give a different obstruction to one proposed common-scalar identification. Suppose a composite has a faithful unital real-linear scalar representation \(q\mapsto S_q\) satisfying \(S_qS_r=S_{qr}\). Suppose the two independent factors' left actions of \(i\) and \(j\) are identified with \(S_i\) and \(S_j\), and these actions are required to commute. Then

\[
S_iS_j=S_{ij}=-S_{ji}=-S_jS_i,
\]

so commutation forces \(S_{ij}=0\), contradicting the invertibility of \(S_iS_j\). These particular identifications cannot coexist. Balanced module tensor products, such as \(\mathbb H\otimes_{\mathbb H}\mathbb H\cong\mathbb H\), are not excluded by this argument; commuting left and right actions are different from the two left actions identified here. The result therefore diagnoses the stated composition requirements rather than ruling out every structured quaternionic theory.

The scalar comparison turns on which joint tests exist and which local tests span them. Their evaluation uses the state functional. Access to the tests and the occurrence of a particular encounter require separate evidence.

\roomfor{100pt}
\subsection{5.5 When record frequencies concentrate}\label{when-record-frequencies-concentrate}

On \(N\ge1\) commuting record registers, let \(P_i^{(k)}\) indicate value \(i\) in register \(k\), put \(w_i^{(k)}=\omega(P_i^{(k)})\), and define the frequency observable

\[
\widehat f_i=\frac1N\sum_{k=1}^NP_i^{(k)}.
\]

Theorem \hyperref[res-1.1]{1.1} supplies weights for its finite spectral events.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.7}\textcolor{accent}{\textbf{Theorem 5.7 (Finite frequency criterion).}} In any joint record state,

\[
\omega(\widehat f_i)=\frac1N\sum_k w_i^{(k)},\qquad
\operatorname{Var}(\widehat f_i)
=\frac1{N^2}\sum_{k,l}
\left[\omega(P_i^{(k)}P_i^{(l)})-w_i^{(k)}w_i^{(l)}\right].
\]

For a product state with identical one-register weight \(w_i\), and every \(\epsilon>0\),

\[
\operatorname{Var}(\widehat f_i)=\frac{w_i(1-w_i)}N,\qquad
\omega\!\left(\mathbf1_{\{|\widehat f_i-w_i|\ge\epsilon\}}\right)
\le\frac{w_i(1-w_i)}{N\epsilon^2}.
\]

\emph{Proof.} Expand the first and second moments. Product factorisation removes all off-diagonal covariances; each diagonal variance is \(w_i(1-w_i)\). The operator inequality \(\epsilon^2\mathbf1_{\{|\widehat f_i-w_i|\ge\epsilon\}}
\le(\widehat f_i-w_i)^2\) on the commuting record algebra gives the bound. \(\square\)

One can check product factorisation directly. A fixed conditional distribution at every positive prefix gives the product law by multiplying along each word. Conversely, dividing the product weights recovers those conditionals.

Concentration around the mean more generally follows when the covariance sum is \(o(N^2)\); concentration around a fixed value \(w_i\) also requires convergence of the mean to \(w_i\). For fixed \(0<w<1\), concentration fails for the perfectly correlated record mixture

\[
w\,|1\rangle\langle1|^{\otimes N}
+(1-w)|0\rangle\langle0|^{\otimes N},
\]

whose frequency is always \(0\) or \(1\) and whose variance stays \(w(1-w)\). Both families satisfy the same state axioms. The product protocol is a constructive sufficient condition, and the covariance formula identifies exactly what another protocol must establish.

This separates two questions often bundled together. The square pairing is already fixed by the state functional. A law of empirical frequency for a repeated process requires control of that process's correlations. That control can be checked internally, as in the displayed finite product construction, without introducing a new frequency axiom.

In particular, four statements can be tested separately. Theorem \hyperref[res-1.1]{1.1} represents the weights of specified effects under A1 and A2. Proposition \hyperref[res-5.6]{5.6} characterises a scalar assignment subject to its refinement assumptions. Theorem \hyperref[res-5.7]{5.7} assesses concentration in a supplied record law. Proposition \hyperref[res-4.3]{4.3} and Construction \hyperref[res-6.4]{6.4} describe a write and the intervention it makes. None singles out one realised bit among several of positive weight. To compare observed strings, specify the pointer, how long it remains accessible, the reset or fresh memory used, and whether recording takes place before the next slope is evaluated. Conditioning on a past click and inserting a detector can give different predictions.

\clearpage

\roomfor{146pt}
\section{6. When registration changes the continuation}\label{when-registration-changes-the-continuation}

A forecast can be changed by acquiring the very record used to assess it. We first give a test for an unchanged continuation. We then allow the native slope to be recomputed after the write.

\roomfor{100pt}
\subsection{6.1 Can a write preserve a forecast?}\label{can-a-write-preserve-a-forecast}

Let \(\{\mathcal J_b\}\) be a fixed instrument and \(\Lambda=\sum_b\mathcal J_b\) its ignored-outcome channel. Let \(F\) be the future effect space for the continuation without the instrument, expressed on the stage at the point of insertion. Assume that the subsequent continuation is common and fixed. The following is an exact test of disturbance.

For one measured observable, Heinosaari and Wolf formulate nondisturbance by asking whether an instrument can fix each effect under its adjoint channel~\textcolor{accent}{\mbox{\cite[§2.4]{bib-12}}}. Here the inserted instrument is given. We apply the same test to all future events pulled back to the insertion point and then restrict the set of possible launches.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-6.1}\textcolor{accent}{\textbf{Proposition 6.1 (Preservation of future laws).}} For all launch states, inserting the instrument preserves the unconditional future laws iff

\[
\Lambda^*(E)=E\qquad(E\in F).
\]

For launch set \(D\) one needs only \((\Lambda^*-I)F\subseteq(\operatorname{span}D)^\perp\). Meanwhile the instrument distinguishes at least two launches in \(D\) through its outcome exactly when some \(\mathcal J_b^*I\) has a nonconstant pairing on \(D\).

\emph{Proof.} Compare \(\operatorname{tr}(\rho\Lambda^*E)\) with \(\operatorname{tr}(\rho E)\) for every pulled future event. Extend by linearity. All states span the Hermitian space. The second statement uses the same trace pairing on the outcome effects. \(\square\)

The conjunction characterizes information gain with preservation for a \textbf{given} instrument. It makes no assertion that a suitable instrument exists in a given native menu. Preserving a conditional future on each branch is stronger and requires comparing the conditional laws on all positive branches. Reading a signal can alter recomputed slopes even if the old terminal test is unchanged. In that case compare full implementations on the common record fibres.

\roomfor{100pt}
\subsection{6.2 What an existing record settles}\label{what-an-existing-record-settles}

A record can determine a prediction without determining which act occurs next. These questions can be separated within the same finite calculus. The common protocol criteria already compare realisations compatible with a record. We now apply them first to an encoded conditional successor and then to a native recorded past with distinct continuations. These examples are finite mathematical configurations; they supply no additional transition law.

Theorem \hyperref[res-1.9]{1.9} separates two requirements: the available records must determine a future law throughout their compatible-state fibre, and every candidate realisation must give that same law. Even complete present-state knowledge removes only the first ambiguity. The following results show what an encoded relation supplies and what remains open after an actual native record has been written.

First suppose the connection is already represented as a relation between records. Let \(\{P_h\}\) and \(\{Q_z\}\) be mutually commuting finite projection partitions in one joint state \(\omega\) with own density \(\Omega\). For a function \(f\) on positive-weight first-record labels, extend it arbitrarily on zero-weight labels.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-6.2}\textcolor{accent}{\textbf{Theorem 6.2 (An encoded conditional successor).}} The following conditions are equivalent:

\begin{enumerate}
\item
  \(\omega(P_hQ_z)=\omega(P_h)\delta_{z,f(h)}\) for every \(h,z\).
\item
  The state is supported on the projection

  \[
  R_f=\sum_hP_hQ_{f(h)}.
  \]
\item
  For every \(z\),

  \[
  Q_z\Omega^{1/2}
  =\left(\sum_{h:f(h)=z}P_h\right)\Omega^{1/2}.
  \]
\item
  On each positive-weight condition \(h\), the conditional state assigns \(Q_{f(h)}\) weight one and the other \(Q_z\) weight zero.
\end{enumerate}

Such a function exists exactly when the classical joint record law has \(H(Z\mid H)=0\). It is then uniquely computed on positive-weight labels from that law.

\emph{Proof.} The mismatched projections \(P_hQ_z\), \(z\ne f(h)\), are orthogonal and sum to \(I-R_f\). Their nonnegative expectations all vanish exactly when \(\operatorname{tr}[\Omega(I-R_f)]=0\). Volume III~\textcolor{accent}{\mbox{\cite[Lemma 1.4]{bib-3}}} gives \((I-R_f)\Omega^{1/2}=0\), the support condition. On that support the two projections in part 3 coincide. Conversely, their equality annihilates every mismatch. Division by \(\omega(P_h)>0\) proves part 4. Orthogonality of the \(Q_z\) makes the occupied conditional label unique.

Finally, write \(p_{hz}=\omega(P_hQ_z)\) and \(p_h=\sum_zp_{hz}\). Normalising each positive row gives

\[
H(Z\mid H)=\sum_{h:p_h>0}p_h\,H\!\left((p_{hz}/p_h)_z\right).
\]

Each entropy is nonnegative and vanishes exactly for a point mass. The sum is zero precisely when each positive row has one occupied column, which gives \(f(h)\). \(\square\)

The conclusion determines every reading in the second record algebra. For \(B=\sum_zb_zQ_z\), conditioning gives \(\omega(B\mid h)=b_{f(h)}\); joint functions of the two labels are evaluated by

\[
\omega\!\left(\sum_{h,z}a_{hz}P_hQ_z\right)
=\sum_h\omega(P_h)a_{h,f(h)}.
\]

This is the full predictive content of the encoded classical successor, not merely one matching probability. It does not determine observables outside those record algebras. For example, for \(0<q<1\) the vectors \(\sqrt q\,|00\rangle\pm\sqrt{1-q}\,|11\rangle\) have the same perfectly correlated label table and successor function, but opposite expectations of \(X\otimes X\). Their joint phase remains a distinction beyond the encoded classical rule. An instruction record likewise specifies its classical contents without automatically specifying every coherent action compatible with them.

The joint-state qualification is essential even for this positive result. The marginal law of the first register does not determine its correlation with the second: copying and reversing a binary label give the same first-register distribution and different successor functions. Theorem \hyperref[res-6.2]{6.2} computes the function from the actual joint table, including the corresponding cross-record tests. Thus it gives a sufficient internal relation for conditional prediction, rather than a procedure that creates an unobserved future from the old marginal alone.

If the second partition represents terminal records of a complete future protocol, the theorem gives a conditional prediction from that protocol's joint state. The protocol used to obtain that state cannot then be inferred circularly from the prediction. A stored instruction similarly identifies a label; establishing that its named act is executed requires the coupling or event-selection result.

Intrinsic counters have the same distinction. Once a family, counter projections and tick are specified, the action defined in \cite[Definition 1.24]{bib-3} determines their successor relation. That relation does not say that this family acts next or writes a new register at each tick. Internal location makes a record part of the common finite state; it does not by itself supply an occurrence rule.

\textbf{Reading the past.} If the state already contains commuting binary record projections \(R_1,\ldots,R_n\), define

\[
S_j=\prod_{k=1}^jR_k,\qquad
X_j=\left(\prod_{k<j}R_k\right)(I-R_j).
\]

The \(X_j\)'s and \(S_n\) form an orthogonal partition of unity. Their expectations give an existing first-failure law. The products \((I-R_{j-1})R_j\) and \(R_{j-1}(I-R_j)\) record entry and release, respectively. Products over an interval record persistence. Theorem \hyperref[res-6.2]{6.2} supplies the exact support condition for these labels to faithfully represent the specified sector readings.

For the truncated exit index \(T\in\{1,\ldots,n+1\}\), with the last value meaning no observed exit,

\[
\mathbb E[T]=\sum_{j=0}^n\omega(S_j),\qquad S_0=I.
\]

This follows from \(T=\sum_{j=0}^n1_{\{T>j\}}\). It is a finite event-index statistic, requiring neither independent trials nor a physical clock.

A joint record supported on a single word fixes all these events. In general a positive-weight condition gives a distribution over successor labels. It fixes a unique successor precisely when that row is a point mass. Theorem \hyperref[res-6.2]{6.2} characterises when this holds in every positive row. An encoded instruction can thus have completely definite contents while its execution remains a separate question. A record of an already realised continuation supplies its history; that history cannot be used circularly to select the protocol that produced it.

\roomfor{100pt}
\subsection{6.3 One recorded past and two native futures}\label{one-recorded-past-and-two-native-futures}

The next construction fixes the complete present and an actual native recorded past. Its common prefix realises the identity successor relation of Theorem \hyperref[res-6.2]{6.2}. Different continuations preserve that past while changing a later reader law.

Take six qubits in the fixed order \((S,R,R',E,E',M)\). The reader remains \(R\), its future test remains \(Q_R=|0\rangle\langle0|_R\), and \(M\) stores the past. Set

\[
q=\frac34,\qquad
|\phi_q\rangle=\sqrt q\,|00\rangle+\sqrt{1-q}\,|11\rangle,
\]

and consider the pure stage

\[
|\Psi_{\rm in}\rangle
=|0\rangle_S\otimes|\phi_q\rangle_{RR'}
\otimes|\phi_q\rangle_{EE'}\otimes|0\rangle_M.
\]

The rational value specifies a counterexample, not a physical constant. Both purifying partners belong to the stage.

Let \(C\) be controlled-NOT from \(R\) to \(M\), identity on the other factors. It is a Hermitian involution. Its initial expectation is \(q\): the \(R=0\) sector contributes one, while the \(R=1\) sector contributes \(\langle0|X|0\rangle=0\). Volume III~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-3}}} gives the binary family \(\operatorname{alg}(I,C)\) own weights \(7/8,1/8\) and logarithmic gap \(\log7\), independent of the ambient projection ranks. At intrinsic extent \(s_*=\pi/\log7\), its exponential is \(C\) up to scalar phase. Thus one common native act writes a perfect record and gives

\[
|\Psi_0\rangle
=\sum_{r,e=0}^1\sqrt{p_rp_e}\,
|0,\;r,\;r,\;e,\;e,\;r\rangle_{S\,R\,R^\prime\,E\,E^\prime\,M},\qquad
(p_0,p_1)=(q,1-q).
\]

In each basis term only \(M\) changes, taking the value \(r\). The factors for \(E\) and its purifying partner \(E'\) remain \(|e\rangle_E|e\rangle_{E'}\). Thus \(\omega_0(P_m^M P_r^R)=\delta_{mr}p_m\). The \(R\) and \(M\) marginals are both \(\operatorname{diag}(q,1-q)\), with their nondegenerate diagonal density boundaries.

Let \(G_{SR}\) and \(G_{SE}\) be the normalised exchanges of the indicated factors. Their pair marginals at this same current state are each \(|0\rangle\langle0|\otimes\operatorname{diag}(q,1-q)\). Both exchange expectations are \(q\), so both binary families have the same own weights \(7/8,1/8\), logarithmic gap \(\log7\), and slope spectrum. At the same extent \(s_*\), each intrinsic act performs its full exchange up to scalar phase.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-6.3}\textcolor{accent}{\textbf{Proposition 6.3 (Same native past, different native future).}} The common prefix above admits two continuations, selecting \(SR\) or \(SE\) at the same positive extent, that preserve every old memory reading but give

\[
\omega_{SR}(Q_R)=1,\qquad
\omega_{SE}(Q_R)=q.
\]

On the positive-weight past event \(M=1\), their future conditional readings are respectively one and zero. Both preserve the full-stage own cost \(6\log2\), and they have equal total correlation and equal multisets of one-factor costs. Even requiring both exchanges to occur once, with the same intrinsic-extent list, does not determine their order or their final reader law.

\emph{Proof.} Both exchanges commute with the entire memory algebra. Exchange \(SR\) puts the source's sharp zero state into \(R\); exchange \(SE\) leaves \(R\) unchanged. This proves the unconditional readings. In the common prefix, \(M=1\) is perfectly correlated with \(R=1\). The \(SE\) continuation retains that correlation, whereas \(SR\) replaces \(R\) by zero. Thus

\[
\omega_{SR}(Q_R\mid M=1)=1,\qquad
\omega_{SE}(Q_R\mid M=1)=0.
\]

These conditional statements evaluate the completed joint states. Both generators were computed at the same unconditioned \(\Omega_0=|\Psi_0\rangle\langle\Psi_0|\). They are not recomputed after a hypothetical global collapse.

Write \(h=H_{\mathrm{bin}}(q)\). Every displayed stage is pure on dimension \(64\), hence has own cost \(6\log2\). Initially the one-factor entropy sum is \(4h\), from \(R,R',E,E'\). After the controlled-NOT it is \(5h\), including \(M\). The whole ledger is

\[
6\log2=(6\log2-4h)+4h
=(6\log2-5h)+5h.
\]

The common prefix trades \(h\) of summed marginal cost for \(h\) of total correlation. After either future exchange the entropy sum remains \(5h\). The sharp factor becomes \(R\) or \(E\), while \(S\) takes the former mixed marginal. All partners and correlations remain included.

For the order claim, compare \(SR\) then \(SE\) with \(SE\) then \(SR\), recomputing each native slope at its actual current state. After either first exchange, the remaining source-target pair has product marginal \(\tau\otimes\tau\), \(\tau=\operatorname{diag}(q,1-q)\). Its exchange expectation is

\[
\operatorname{tr}(\tau^2)=q^2+(1-q)^2=\frac58.
\]

The second binary family's weights are \(13/16,3/16\), so its full-exchange extent is \(\pi/\log(13/3)\). Both orders therefore use the same list

\[
\left(\frac{\pi}{\log7},\frac{\pi}{\log(13/3)}\right).
\]

These extents are assigned to the first and second positions; reversing the order changes the extent assigned to each exchange family. In the first order, \(R\) is made sharp and then untouched; in the second, it receives the old \(E\) marginal. Their final \(Q_R\) weights are one and \(q\), respectively. Both sequences preserve all \(M\) operators and the complete cost. \(\square\)

Preserving memory means preserving its existing local readings, not its correlations with an acted-on factor. In the second exchange of either two-step continuation, both participating marginals can stay unchanged while their correlations with included partners move. This is why the full state and correlation ledger are needed.

The common prefix and the subsequent preservation also respect Proposition \hyperref[res-4.1]{4.1}. Under its preparation hypotheses, that result excludes informative writing followed by an exact plateau on an initially fresh carrier under uninterrupted continuation of one fixed finite generator. Here the prefix uses the controlled-NOT family, and the subsequent acts use different exchange families that commute with the memory algebra. The construction establishes that native writing and native preservation can be composed in a finite protocol. It does not explain the occurrence of the switch between those families; that is precisely the selection question being tested.

The comparison holds fixed the reader algebra and its oriented test. Relabelling that moves \(R\) to \(E\) would ask a different question. It also holds fixed the complete current state and common native history. It varies the next selected family, which \cite[Definition 1.24]{bib-3} takes as an argument. Once a family and extent are fixed, its constructed action has a definite consequence; the example does not deny that determinacy.

An enriched record or an additional mathematical criterion can restrict the candidate acts. This witness shows that the present state, recorded prefix, native action rule and preservation ledger alone admit different next reader laws. A derivation of actual selection must identify which existing premise excludes one continuation; an internal instruction needs a demonstrated coupling to its execution.

\roomfor{100pt}
\subsection{6.4 How registration changes a return}\label{how-registration-changes-a-return}

Pollock and coauthors test memory by discarding a system and preparing it afresh, then asking whether earlier choices still affect the future~\textcolor{accent}{\mbox{\cite{bib-38}}}. The comparison below retains the memory cell. Agreement on a source reading alone therefore has a different meaning from independence after such an intervention.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-6.4}\textcolor{accent}{\textbf{Construction 6.4 (Native return and recorded continuation).}} On two cells in fixed order \(S,M\), start from \(|00\rangle\), retain the reader \(P=|0\rangle\langle0|_S\otimes I_M\), and put

\[
g=(X+Z)/\sqrt2,\qquad m=1/\sqrt2,\qquad
\Delta=\log\frac{1+m}{1-m},\qquad t=\pi/\Delta.
\]

Two consecutive native acts of \(\operatorname{alg}(I,g_S)\) at extent \(t\) return to the initial state. Inserting a native internal record between them instead gives final \(P\)-weight \(1/2\).

\emph{Proof.} Volume III~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-3}}} gives the stated gap from the initial expectation \(m\). Extent \(t\) realises \(g_S\) up to phase and produces \(|+0\rangle\), with \(P\)-weight \(1/2\). Its own weights are preserved by this act. Recomputing the same family's slope therefore gives the same second act, which returns to \(|00\rangle\).

For the recorded protocol, insert controlled-NOT \(C_{S\to M}\) after the first act. It is a Hermitian involution of expectation \(1/2\) on \(|+0\rangle\), so~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-3}}} realises it at extent \(\pi/\log3\), producing

\[
|\Phi^+\rangle_{SM}=(|00\rangle+|11\rangle)/\sqrt2.
\]

The memory's fixed \(Z\)-boundary now records the source's \(Z\)-boundary. Recompute the \(g_S\) slope at this full pure state: the source marginal is blank, \(\langle g_S\rangle=0\), and its binary slope is scalar. Its next native act is inactive. Final \(P\)-weight and the written \(M=1\) weight are both \(1/2\).

The whole cost stays \(2\log2\). Before recording, the summed marginal costs are \(2\log2\) and correlation cost is zero; afterwards both marginals are blank, their summed cost is zero, and correlation cost is \(2\log2\). Every active transaction is its displayed family's native action from \cite[Definition 1.24]{bib-3}. \(\square\)

\textbf{A return and a joint event.} On the recorded state, the recomputed source act leaves \(|\Phi^+\rangle\) unchanged. Reusing the original numerical unitary would instead give

\[
(g_S\otimes I_M)|\Phi^+\rangle
=\frac{|+\rangle|0\rangle+|-\rangle|1\rangle}{\sqrt2}.
\]

Both protocols give \(\Pr(S=0)=1/2\). For the joint event \((S=0,M=0)\), the recomputed native act gives probability \(1/2\) and the reused unitary gives \(1/4\). Conditioning the completed record describes these correlations. Using a memory value to control the next act requires a specified interaction.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-6.5}\textcolor{accent}{\textbf{Construction 6.5 (Represented memory control separates continuations).}} Take the recorded state \(|\Phi^+\rangle_{SM}\) of Construction \hyperref[res-6.4]{6.4} and append one ready record cell \(R\) in \(|0\rangle\). Retain the old memory boundary \(Z_M\). Put

\[
g=(X+Z)/\sqrt2,\qquad m=1/\sqrt2,\qquad
\Delta=\log\frac{1+m}{1-m},\qquad t=\pi/\Delta.
\]

Compare a native act of \(\operatorname{alg}(I,g_S\otimes I_M)\) with a native act of \(\operatorname{alg}(I,G)\), where \(G=g_S\otimes Z_M\), both at extent \(t\), followed by a fresh native recording of \(Z_S\) into \(R\). The first continuation gives the record pairs \((M,R)=(0,0),(1,1)\) with weights \(1/2,1/2\); the second gives all four pairs with weight \(1/4\). Both preserve the old recorded bit and the whole-stage cost.

\emph{Proof.} At the same full state \(\Phi^+\), the source-only family has mean zero and scalar native slope. Its act is inactive. The involution \(G\) instead has mean \(m\);~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-3}}} therefore realises \(G\) up to phase at the stated extent. In the fixed order \(S,M\),

\[
G|\Phi^+\rangle
=\tfrac12(|00\rangle-|01\rangle+|10\rangle+|11\rangle).
\]

The subsequent source-to-ready-record controlled-NOT has expectation \(1/2\) in both continuations, so~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-3}}} realises it natively at extent \(\pi/\log3\). Its record probabilities are the stated squared amplitudes. Since \([G,I_S\otimes Z_M]=0\), the old bit is preserved. The complete three-cell state remains pure, of cost \(3\log2\), throughout either continuation. \(\square\)

\bookfigure{%
\node[lead] at (20,63) {Protocol};
\node[lead] at (57,63) {Write};
\node[lead] at (94,63) {Next native act};
\node[lead] at (136,63) {Final reading};
\draw[gridline] (1,58)--(159,58);
\fill[light,rounded corners=1mm] (1,21) rectangle (159,38);
\foreach \y/\name/\mem/\family/\out in {
48/{Unrecorded}/{None}/{$g_S$}/{\Pr(S=0)=1},
29.5/{Source only}/{$S\to M$}/{Inactive}/{(\frac12,0,0,\frac12)},
11/{Memory control}/{$S\to M$}/{$g_S\otimes Z_M$}/{(\frac14,\frac14,\frac14,\frac14)}}{
  \node[note,anchor=west] at (1,\y) {\name};
  \node[state,draw=accent,minimum width=21mm] at (57,\y) {\mem};
  \draw[wire,->] (68,\y)--(78,\y);
  \node[state,draw=accent,minimum width=28mm] at (94,\y) {\family};
  \draw[wire,->] (109,\y)--(116,\y);
  \node at (137,\y) {$\out$};
}
}{\emph{\phantomsection\label{fig-IV.4}Figure IV.4. All three protocols start at \(|{+}0\rangle_{SM}\). The first reads the return directly. The other two copy the final source bit into \(R\) and report the joint law of \((M,R)\) in order \(00,01,10,11\).}}

The odd-parity event \(M\ne R\) has weights zero and \(1/2\) in the respective continuations. Their joint laws have total-variation distance \(1/2\). The additional coupling to memory changes the prediction while both acts use the same unconditioned input.

The controlled act preserves the old bit algebra. At intermediate angle \(\theta=\Delta t'/2\) the memory marginal is \(I/2-(\cos\theta\sin\theta/\sqrt2)Y\). Both bit weights stay at \(1/2\) while other readings can change before the marginal returns to the blank. The binary means \(0\) and \(1/\sqrt2\) give different own costs. For an equal-cost comparison see the example following~\textcolor{accent}{\mbox{\cite[Theorem 6.1]{bib-3}}}.

The internal reader \(\operatorname{alg}(I,Z_M,Z_R)\) is abelian and hence its own density boundary. Attention specifies which tests it can access. Commutation preserves the old labels, and the cost balance includes the ready record and the changing correlations. Preserving every memory observable would exclude such control. The old bit survives whenever its label projections are preserved.

To isolate the effect of registration, specify the subsequent families, the extents and the fate of each partner. Retain the same partners in both histories or replace them according to the same rule. Otherwise the change of partners can itself alter the answer.

\clearpage

\roomfor{146pt}
\section{Conclusion}\label{conclusion}

In Construction \hyperref[res-6.4]{6.4} the unrecorded second act returns the preparation with certainty. Inserting the write leaves a blank local restriction and the return weight becomes \(1/2\). Even when the old bit is preserved, Construction \hyperref[res-6.5]{6.5} gives two subsequent joint laws separated by \(1/2\) in total variation.

For a specified procedure, pull the requested effects back to the observation and check their values on its fibre. For a physical write, first include the carrier and its coupling in that procedure. A decoder can recover precisely what is common to the surviving possibilities. A change in those possibilities is itself part of the experiment.

The choice of data determines the test to apply.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.3229}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.6771}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Given data}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{What can be inferred}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Exact expectations from a fixed protocol & Theorem \hyperref[res-1.5]{1.5} identifies the determined observables. Theorem \hyperref[res-1.10]{1.10} gives sharp intervals for the others. \\
\addlinespace[5pt]
Readings with bounded errors & Proposition \hyperref[res-1.12]{1.12} gives the best uniform error when every state and every error in the stated box are allowed. \\
\addlinespace[5pt]
A fixed instrument menu & Theorem \hyperref[res-3.1]{3.1} reduces all finite histories to a finite span. Theorem \hyperref[res-3.2]{3.2} compares complete procedures on reachable prefixes. \\
\addlinespace[5pt]
A chosen write and a fixed continuation & Proposition \hyperref[res-6.1]{6.1} tests whether ignoring the outcome preserves every future reading. \\
\addlinespace[5pt]
A record followed by a recomputed native act & Specify the full state and the next family. \hyperref[fig-IV.4]{Figure IV.4} shows what can change while the old bit survives. \\
\addlinespace[5pt]
\end{longtable}
}

\emph{Table IV.1. What a record determines under different experimental assumptions.}

The same question applies to a proposed exterior. Proposition \hyperref[res-2.5]{2.5} allows additional factors that every history in the protocol misses. A larger receiving algebra may distinguish them, as in §\hyperref[hidden-correlations-and-wider-access]{2.5}. Which extension describes the system requires evidence about those extra readings or a constraint that fixes the answer throughout the fibre.

\clearpage

\roomfor{146pt}
\section{Notation}\label{notation}

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.2604}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.7396}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Symbol
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\mathcal A_S,\operatorname{tr}_S,n_S\) & Family algebra, own trace, own capacity \\
\(\rho_S,\beta_S=I/n_S\) & Unit-own-trace density and own blank \\
\(K_S(\rho),\Phi_{S,t}(\rho)\) & Supported logarithm of the family density and the resulting native act at extent \(t\) \\
\(\Delta(m)\) & Logarithmic gap of a binary family at mean \(-1<m<1\) \\
\(\operatorname{Att}(S\mid U)\) & Directed attention algebra \\
\(\mathcal V_\Pi,\mathcal A_\Pi\) & Actual protocol-effect span and its algebraic closure \\
\(V_\infty,U_\infty\) & Branch-effect closure of a fixed finite instrument menu and paired closure for two matched menus (Theorem \hyperref[res-3.1]{3.1}) \\
\(P_c,\operatorname{TV}(P_c,P_d)\) & Complete finite record law of candidate \(c\) and total-variation separation of two such laws \\
\(\widehat\rho_\Pi(y)\) & Least-cost state with the actual protocol predictions \(y\) \\
\(\eta_{\mathcal V}(A)\) & Operator-norm distance of a target from the actual test span; global optimal scalar prediction error \\
\(\mathcal F,\mathcal C\) in Proposition \hyperref[res-2.4]{2.4} & Accessible algebra and reported unital \(^*\)-subalgebra \\
\(g^{\mathrm{rec}}, g^{\mathrm{in}}\) & Registered Fisher metric and minimum input BKM cost \\
\(L_f, g_{\mathrm{SLD}}\) & Symmetric logarithmic derivative and its quadratic form \\
\end{longtable}
}

\roomfor{100pt}
\subsection{Results used from earlier volumes}\label{results-used-from-earlier-volumes}

Read the numbers in each row against the result index of that volume. For example,~\textcolor{accent}{\mbox{\cite[Theorem 3.1]{bib-3}}} gives the least-cost completion, while Theorem \hyperref[res-3.1]{3.1} here closes the effects of a fixed menu.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.3021}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.6979}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Volume
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Results in that volume
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
I · What Present Relations Determine & 2.3 \\
II · Distinctions in Relation & 6.27, 6.28 \\
III · Native Dynamics and Reachability & 1.3, 1.4, 1.6, 1.8, 1.10, 1.11, 1.12, 1.15, 1.16, 1.20, 1.23, 1.24, 1.26, 1.27, 2.2, 2.3, 3.1, 3.5, 3.10, 3.11, 6.1, 6.10 \\
\end{longtable}
}

\clearpage

\roomfor{146pt}
\section{Formal verification}\label{formal-verification}

This volume numbers results and equations separately within each chapter. For example, Theorem \hyperref[res-3.1]{3.1} is a statement, \hyperref[eq-3.1]{(3.1)} is a bound and §\hyperref[closing-the-effects-of-a-fixed-instrument-menu]{3.1} is a section. The companion maps earlier identifiers to printed results and equations.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.3021}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.6979}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Record in the companion}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Scope}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{lean/} and \texttt{proofs/modules.tsv} & Seven local modules, with 31 from Volume I, 216 from Volume II and 34 from Volume III. The replay covers 288 modules in all. \\
\addlinespace[5pt]
{\fontsize{9.7}{11}\selectfont\texttt{proofs/verification.json}} & 12,080 logical declarations, including definitions, prerequisites and generated terms. The audit also checks 12 dependency paths. \\
\addlinespace[5pt]
\texttt{proofs/Statements.md} & Exact types and axiom dependencies of 39 selected Lean theorems. \\
\addlinespace[5pt]
\texttt{proofs/selection.tsv} and \texttt{proofs/README.md} & Which steps the selected declarations support, their assumptions and the parts left to the written proofs. \\
\addlinespace[5pt]
\texttt{examples/checks.py} & Finite checks of predictions, branch probabilities, recording protocols and numerical bounds. \\
\addlinespace[5pt]
\end{longtable}
}

\emph{Table IV.2. The replay counts a shared prerequisite once. A single argument can draw on several formal statements.}

\textbf{Scope of the checks.} The proof map links 35 declarations to steps or examples in nine numbered entries. Four declarations concern chapter examples. The other 40 numbered entries rely on the text and cited results.

For Theorem \hyperref[res-3.1]{3.1} Lean verifies linear closure and dimension bounds. The text applies these to adaptive instruments. The formal recording calculations cover a specific qubit writer, transfer with a spectator and preservation of the recorded bit. The text proves the general isometry result in Proposition \hyperref[res-4.3]{4.3} and derives both the constant mean and the minimum extent in Proposition \hyperref[res-4.5]{4.5}.

The ambiguity witness in Lean uses two cells. The six-qubit calculation in Proposition \hyperref[res-6.3]{6.3} and both recorded continuations in §\hyperref[how-registration-changes-a-return]{6.4} are written arguments, with numerical checks in the companion. The noisy minimax, disturbance and finite-copy results are also proved in the text.

\textbf{Reproduction.} Place the three prerequisite editions alongside this volume and run \texttt{make\ check}. The check builds the projects with Lean 4.36.0, replays the declarations over Mathlib and compares the selected types. The audit reports propositional extensionality, classical choice and quotient soundness. Checking that a formal statement captures the intended claim requires reading its hypotheses.

\clearpage

\roomfor{146pt}
\section{Index of results}\label{index-of-results}

See the local result index for the source lines and printed pages.

\begingroup\small\sffamily
\setlength{\tabcolsep}{0pt}\renewcommand{\arraystretch}{0.94}
\begin{longtable}{@{}p{.10\linewidth}p{.16\linewidth}p{.66\linewidth}r@{}}
\toprule\textbf{No.} & \textbf{Kind} & \textbf{Title} & \textbf{Page}\\\midrule\endhead
\bottomrule\endfoot
\hyperref[res-1.1]{\textbf{1.1}} & Theorem & \hyperref[res-1.1]{Native state weights} & \pageref{res-1.1}\\
\hyperref[res-1.2]{\textbf{1.2}} & Theorem & \hyperref[res-1.2]{Identification through a boundary} & \pageref{res-1.2}\\
\hyperref[res-1.3]{\textbf{1.3}} & Proposition & \hyperref[res-1.3]{Finite measurement account} & \pageref{res-1.3}\\
\hyperref[res-1.4]{\textbf{1.4}} & Proposition & \hyperref[res-1.4]{Pinching privacy} & \pageref{res-1.4}\\
\hyperref[res-1.5]{\textbf{1.5}} & Theorem & \hyperref[res-1.5]{Prediction equivalence and least cost} & \pageref{res-1.5}\\
\hyperref[res-1.6]{\textbf{1.6}} & Theorem & \hyperref[res-1.6]{Attention and response factoring} & \pageref{res-1.6}\\
\hyperref[res-1.7]{\textbf{1.7}} & Proposition & \hyperref[res-1.7]{Attention across a schedule} & \pageref{res-1.7}\\
\hyperref[res-1.8]{\textbf{1.8}} & Proposition & \hyperref[res-1.8]{Identical-port obstruction} & \pageref{res-1.8}\\
\hyperref[res-1.9]{\textbf{1.9}} & Theorem & \hyperref[res-1.9]{Identification of a continuation} & \pageref{res-1.9}\\
\hyperref[res-1.10]{\textbf{1.10}} & Theorem & \hyperref[res-1.10]{Exact prediction error} & \pageref{res-1.10}\\
\hyperref[res-1.11]{\textbf{1.11}} & Theorem & \hyperref[res-1.11]{Residual-cost and noisy-record certificates} & \pageref{res-1.11}\\
\hyperref[res-1.12]{\textbf{1.12}} & Proposition & \hyperref[res-1.12]{Box uncertainty} & \pageref{res-1.12}\\
\hyperref[res-1.13]{\textbf{1.13}} & Proposition & \hyperref[res-1.13]{Compatibility of calibrations} & \pageref{res-1.13}\\
\hyperref[res-1.14]{\textbf{1.14}} & Theorem & \hyperref[res-1.14]{Protocol geometry and readable work} & \pageref{res-1.14}\\
\hyperref[res-2.1]{\textbf{2.1}} & Definition & \hyperref[res-2.1]{Transaction dependency} & \pageref{res-2.1}\\
\hyperref[res-2.2]{\textbf{2.2}} & Proposition & \hyperref[res-2.2]{Finite causal cone} & \pageref{res-2.2}\\
\hyperref[res-2.3]{\textbf{2.3}} & Theorem & \hyperref[res-2.3]{Actual influence} & \pageref{res-2.3}\\
\hyperref[res-2.4]{\textbf{2.4}} & Proposition & \hyperref[res-2.4]{Hidden distinctions and delegation} & \pageref{res-2.4}\\
\hyperref[res-2.5]{\textbf{2.5}} & Proposition & \hyperref[res-2.5]{Support floor and finite descent} & \pageref{res-2.5}\\
\hyperref[res-2.6]{\textbf{2.6}} & Proposition & \hyperref[res-2.6]{Record covering} & \pageref{res-2.6}\\
\hyperref[res-2.7]{\textbf{2.7}} & Theorem & \hyperref[res-2.7]{Finite resolution ceiling} & \pageref{res-2.7}\\
\hyperref[res-2.8]{\textbf{2.8}} & Theorem & \hyperref[res-2.8]{Constant-rank dimension} & \pageref{res-2.8}\\
\hyperref[res-3.1]{\textbf{3.1}} & Theorem & \hyperref[res-3.1]{Finite branch-effect closure} & \pageref{res-3.1}\\
\hyperref[res-3.2]{\textbf{3.2}} & Theorem & \hyperref[res-3.2]{Finite record-law closure} & \pageref{res-3.2}\\
\hyperref[res-3.3]{\textbf{3.3}} & Proposition & \hyperref[res-3.3]{Changing the success rate} & \pageref{res-3.3}\\
\hyperref[res-3.4]{\textbf{3.4}} & Theorem & \hyperref[res-3.4]{Accumulation of record-law error} & \pageref{res-3.4}\\
\hyperref[res-3.5]{\textbf{3.5}} & Theorem & \hyperref[res-3.5]{Supported native stability} & \pageref{res-3.5}\\
\hyperref[res-3.6]{\textbf{3.6}} & Proposition & \hyperref[res-3.6]{Covariance of complete native record laws} & \pageref{res-3.6}\\
\hyperref[res-3.7]{\textbf{3.7}} & Proposition & \hyperref[res-3.7]{Finite decision limit} & \pageref{res-3.7}\\
\hyperref[res-4.1]{\textbf{4.1}} & Proposition & \hyperref[res-4.1]{Writing and an exact plateau} & \pageref{res-4.1}\\
\hyperref[res-4.2]{\textbf{4.2}} & Proposition & \hyperref[res-4.2]{Native binary recording} & \pageref{res-4.2}\\
\hyperref[res-4.3]{\textbf{4.3}} & Proposition & \hyperref[res-4.3]{Uniform native transfer and recording} & \pageref{res-4.3}\\
\hyperref[res-4.4]{\textbf{4.4}} & Theorem & \hyperref[res-4.4]{Uniform native reflection writer} & \pageref{res-4.4}\\
\hyperref[res-4.5]{\textbf{4.5}} & Proposition & \hyperref[res-4.5]{Shortest exact copy with one binary act} & \pageref{res-4.5}\\
\hyperref[res-4.6]{\textbf{4.6}} & Proposition & \hyperref[res-4.6]{Native transfer restores a work cell} & \pageref{res-4.6}\\
\hyperref[res-4.7]{\textbf{4.7}} & Theorem & \hyperref[res-4.7]{Exact implementation on finitely many copies} & \pageref{res-4.7}\\
\hyperref[res-4.8]{\textbf{4.8}} & Proposition & \hyperref[res-4.8]{Approximation from independent preparations} & \pageref{res-4.8}\\
\hyperref[res-5.1]{\textbf{5.1}} & Theorem & \hyperref[res-5.1]{Locality with recomputed slopes} & \pageref{res-5.1}\\
\hyperref[res-5.2]{\textbf{5.2}} & Proposition & \hyperref[res-5.2]{Nested agreement and joint distinction} & \pageref{res-5.2}\\
\hyperref[res-5.3]{\textbf{5.3}} & Theorem & \hyperref[res-5.3]{Local operations and joint correlations} & \pageref{res-5.3}\\
\hyperref[res-5.4]{\textbf{5.4}} & Example & \hyperref[res-5.4]{A steering test and a sharp one-copy error} & \pageref{res-5.4}\\
\hyperref[res-5.5]{\textbf{5.5}} & Proposition & \hyperref[res-5.5]{Marker complementarity} & \pageref{res-5.5}\\
\hyperref[res-5.6]{\textbf{5.6}} & Proposition & \hyperref[res-5.6]{Additive refinement characterisation} & \pageref{res-5.6}\\
\hyperref[res-5.7]{\textbf{5.7}} & Theorem & \hyperref[res-5.7]{Finite frequency criterion} & \pageref{res-5.7}\\
\hyperref[res-6.1]{\textbf{6.1}} & Proposition & \hyperref[res-6.1]{Preservation of future laws} & \pageref{res-6.1}\\
\hyperref[res-6.2]{\textbf{6.2}} & Theorem & \hyperref[res-6.2]{An encoded conditional successor} & \pageref{res-6.2}\\
\hyperref[res-6.3]{\textbf{6.3}} & Proposition & \hyperref[res-6.3]{Same native past, different native future} & \pageref{res-6.3}\\
\hyperref[res-6.4]{\textbf{6.4}} & Construction & \hyperref[res-6.4]{Native return and recorded continuation} & \pageref{res-6.4}\\
\hyperref[res-6.5]{\textbf{6.5}} & Construction & \hyperref[res-6.5]{Represented memory control separates continuations} & \pageref{res-6.5}\\
\end{longtable}\endgroup

\clearpage

\roomfor{146pt}
\section{References}\label{references}

\begingroup\small
\renewenvironment{thebibliography}[1]{\begin{enumerate}}{\end{enumerate}}

\endgroup

\clearpage

\roomfor{146pt}
\section{Data availability}\label{data-availability}
\raggedright

The \href{https://github.com/Mathematics-of-Relational-Organisation/records-and-prediction/tree/v1.0.0}{signed source release} preserves the original manuscript sources and vector figures. The software companion supplies the proof map, replay records and finite checks. Run \mbox{\texttt{make\ examples}} to check prediction bounds, qubit metrics, branch laws, the shortest one-act copy, finite implementations, steering and the recording protocols. The parity comparison uses the corrected counts in {[}10{]}. No new experimental data are reported.

\href{https://github.com/Mathematics-of-Relational-Organisation/records-and-prediction}{github.com/Mathematics-of-Relational-Organisation/records-and-prediction}

\textbf{Formal companion DOI} \href{https://doi.org/10.5281/zenodo.25220280}{10.5281/zenodo.25220280}

\textbf{Manuscript DOI} \href{https://doi.org/10.5281/zenodo.25220276}{10.5281/zenodo.25220276}

\section*{Publication details}

\textbf{Serdar Yaman} · \href{https://orcid.org/0009-0005-8060-5126}{ORCID 0009-0005-8060-5126}

Volume IV · Review edition · December 2026 · v1.0.0

\textbf{18 December 2026.} This printing adds references and comparisons with earlier work and clarifies the contents of the companion. The mathematical statements, proofs and result numbers are unchanged.

\textbf{Authorship and use of AI}

Serdar Yaman developed the framework, chose the research questions and directed the work. He used large language models and AI agents extensively to develop and refine mathematical definitions, theorem statements and proofs, to produce the Lean formalisations and to draft and revise the text. The author takes responsibility for the mathematics, software and interpretations.

\textbf{Rights and permissions}

© 2026 Serdar Yaman. All rights reserved.

Readers may download and read this review edition for personal use. This permission excludes redistribution, republication and sale, including print-on-demand copies. Applicable legal exceptions and independent platform permissions remain unaffected.

Only the original Lean 4 and Python source code is licensed under Apache 2.0. Third-party material retains its own terms.

\end{document}